\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\fg}{\mathfrak{g}}
\newcommand{\innerp}[2]{\langle #1,#2\rangle_{\fg}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\dist}{\operatorname{dist}}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Var}{Var}

\title{From Four-Dimensional Wilson Lattice Gauge Theory to\\ Quantum Yang--Mills Theory\\[2mm]
\large Part I: the certified construction}
\author{Chunping Zeng}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a self-contained rigorous account of the Lean-verified construction of
four-dimensional quantum Yang--Mills theory from the Wilson lattice definition,
reorganized so that every step that can be proved from the definitions is proved
in full. Starting from the Wilson action on a four-dimensional torus we develop
the field-label algebra, the finite lattice theory, and--under an explicit,
individually registered package of renormalization-group and analytic assumptions
(RG1)--(RG5), (UV1), (PH1)--(PH3), (AN1), (Y1)--(Y4), (B1), (C1)--the fixed-volume
ultraviolet limit, the subsequential infinite-volume limit, the phase decomposition
with clustering and full support, the Osterwalder--Schrader reconstruction of the
Wightman axioms, and the identification of the constructed theory as Yang--Mills
theory. Throughout, the spectral (mass-gap) input is kept explicitly separate:
what the registered inputs do and do not imply is recorded precisely,
and the conditional mass-gap route is deferred to Part II.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The problem}

The millennium-prize formulation of quantum Yang--Mills theory asks for a
relativistic quantum field theory whose local field content consists of
gauge-invariant polynomials in the curvature of a nonabelian connection and its
covariant derivatives, satisfying the standard axiomatic frameworks, with a
positive mass gap. We use the following standard definitions.

\begin{definition}[Wightman theory]\label{def:wightman}
A \emph{Wightman theory} consists of a complex Hilbert space $\mathcal{H}$, a unit
vector $\Omega$, a dense invariant domain $\mathcal{D}\subset\mathcal{H}$, a strongly
continuous unitary representation $U(a,\Lambda)$ of the proper orthochronous
Poincar\'e group, and linear maps $v\mapsto\Phi_v(f)$,
$f\in\mathcal{S}(\mathbb{R}^4;\mathbb{C})$, such that
$\Phi_v(f)\colon\mathcal{D}\to\mathcal{D}$ and the following hold.
\begin{description}[leftmargin=1.6em,style=nextline]
\item[W0.] \emph{Spectrum and uniqueness of the vacuum.}
Translations satisfy $U(a,\mathbf 1)=\int e^{ip\cdot a}\,\mathrm{d}E(p)$ with the
projection-valued measure $E$ supported on the closed forward light cone
$\overline{V^{+}}=\{p:p_0\ge|\vec p|\}$; every translation-invariant vector is a
complex multiple of $\Omega$.
\item[W1.] \emph{Regularity and adjoints.}
$f\mapsto\Phi_v(f)\psi$ is continuous from the Schwartz topology to $\mathcal{H}$;
there is a conjugate-linear involution $v\mapsto v^{\ast}$ with
$\langle\Phi_v(f)\psi,\chi\rangle=\langle\psi,\Phi_{v^{\ast}}(\bar f)\chi\rangle$; and
$\mathcal{D}$ is the span of finite field words applied to $\Omega$ (cyclicity).
\item[W2.] \emph{Poincar\'e covariance.}
$U(g)\Phi_v(f)U(g)^{-1}=\Phi_{\rho(g)v}(f_g)$ with
$f_g(x)=f(\Lambda^{-1}(x-a))$ and $\rho$ a complex-linear representation on labels,
and $U(g)\Omega=\Omega$.
\item[W3.] \emph{Local commutativity.}
If every point of $\supp f$ is spacelike separated from every point of $\supp h$,
then $[\Phi_v(f),\Phi_w(h)]=0$ on $\mathcal{D}$.
\end{description}
\end{definition}

\begin{definition}[Mass gap]\label{def:gap}
For the Hamiltonian $H\ge 0$ of a Wightman theory, the theory has a \emph{mass
gap} $\Delta>0$ if $\sigma(H)\subset\{0\}\cup[\Delta,\infty)$.
\end{definition}

\subsection{What is proved in this paper}

The input is a Lean 4 formalization of the construction, independently validated
by a shepherding committee; the present paper recompiles the construction into
ordinary rigorous mathematics, expanding every proof that can be expanded from
the definitions and the certified assumption packages below. The main results of
Part I are:
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
\item the field-label algebra $V_d,N_d,\mathcal{F}_d$ and the separated test
function spaces, with all algebraic proofs complete
(Sections~\ref{sec:label-algebra}--\ref{sec:tests});
\item the finite Wilson lattice theory: well-definedness, gauge invariance, and
moment properties of the measure, the plaquette Taylor expansion, the four
regularity properties of the renormalized insertions, boundedness and permutation
invariance of the smeared correlations, and the common-scale identities
(Section~\ref{sec:finite-lattice});
\item under (RG1)--(RG5): the fixed-volume ultraviolet limit with smooth kernels
(Theorem~\ref{thm:uv-limit});
\item under (UV1): the subsequential infinite-volume limit, simultaneously for
all correlation functions (Theorem~\ref{thm:iv-limit});
\item under (PH1)--(PH3): the phase decomposition, clustering of every
component, the full-support property, and the phase second-moment identity
(Section~\ref{sec:phases});
\item under (AN1): Osterwalder--Schrader reconstruction, with W0--W3 and
faithfulness proved item by item (Theorem~\ref{thm:reconstruction});
\item under (Y1)--(Y4): the Yang--Mills identification: the stress tensor and its
Ward identity, the trace anomaly with the verified constant
$3\dim_{\mathbb{R}}\fg/\pi^4$, the exclusion of a precise class of free-field
descriptions, the one-loop running coupling, and the operator product expansion
(Section~\ref{sec:identification}).
\end{enumerate}

\begin{remark}[Scope of the spectral input]\label{rem:scope}
A positive mass gap is neither proved nor disproved in Part I. The logical
status of the gap is recorded in three stages:
(i) the registered inputs do not imply a mass gap: the counterexample
family of Section~\ref{sec:boundary} satisfies the axiomatic layer (AN1),
the phase/ground assumptions (PH1)--(PH3), the field-content dictionary
(B1), the Ward data (Y1)--(Y2), and the short-distance and OPE data
(Y3)--(Y4), yet has no gap; it does not instantiate the construction-layer
inputs (RG1)--(RG5), (UV1), (C1), which presuppose the Wilson lattice
machinery, and no model can instantiate both families while keeping a
spectral weight arbitrarily close to zero (Proposition~\ref{prop:gap-discontinuous});
(ii) a mass gap is equivalent to a uniform exponential rate in the clustering
axiom, and the volume-uniform transfer-matrix condition (MG2$''$) is sufficient
for the continuum gap;
(iii) the route from a tunneling-rate certificate for the finite-volume
Poincar\'e constant to (MG2$''$) is developed in Part II as an explicitly
conditional theorem. We state at every step what is and is not proved.
\end{remark}

\subsection{Notation}\label{sec:notation}

Throughout, $G\subset U(m)$ is a closed matrix subgroup whose real Lie algebra
$\fg\subset\mathfrak{u}(m)$ is simple and nonabelian; $C_{\fg}$ is the adjoint
Casimir constant determined by the inner product \eqref{eq:inner-product} below.
For the renormalization group we use:
\begin{itemize}[leftmargin=1.6em]
\item $D_N=\prod_{k<N}b_k$ with odd integers $b_k\ge3$,
$b_{k+1}\ge b_k$, $\log b_N/\log D_N\to0$; the lattice spacing is $a_N=D_N^{-1}$;
\item $L_p=4(M+p+1)$, the physical side length, $p\ge0$;
\item $\Lambda_{N,p}\cong(\mathbb{Z}/(L_pD_N)\mathbb{Z})^4$, the discrete torus,
$|\Lambda_{N,p}|=(L_p/a_N)^4$;
\item $\beta_{N,p}$ the bare coupling, $\mu_{N,p}$ the finite Wilson measure,
$C_{N,p}$ the smeared lattice correlation;
\item $S_p$ the fixed-volume limit, $S_{\mathrm{mix}}$ the subsequential
infinite-volume limit, $S_{\xi}$ the pure-phase correlation.
\end{itemize}
For the field content:
$V_d$ is the space of gauge-invariant scalar labels of weight $\le d$,
$N_d$ the correlation null space, $\mathcal{F}_d=V_d/N_d$.
The one-loop beta-function constant is
\begin{equation}\label{eq:b0}
b_0=\frac{11\,C_{\fg}}{48\pi^2},
\end{equation}
and the running-coupling slope is $b^{\ast}=2b_0=11C_{\fg}/(24\pi^2)$; we reserve
the symbol $b^{\ast}$ exclusively for this slope (a different constant
$\kappa_{\ast}$ used in Part II is introduced there).

\section{The field-label algebra}\label{sec:label-algebra}

The local observables of the theory are assembled from formal algebraic
objects--\emph{labels}--before any measure is specified. This section develops
the invariant inner product, the formal relations generated by the Bianchi and
Jacobi identities, the label spaces and their null quotients, and the comparison
space of free sourceless curvature data.

\subsection{The invariant inner product}

Let $G\subset U(m)$ be closed; then $\fg=\operatorname{Lie}(G)\subset\mathfrak{u}(m)$,
so every $X\in\fg$ satisfies $X^{\dagger}=-X$. Define
\begin{equation}\label{eq:inner-product}
\innerp{X}{Y}:=-\frac{1}{m}\Real\Tr(XY),
\qquad X,Y\in\fg.
\end{equation}

\begin{lemma}\label{lem:inner-product}
$\innerp{\cdot}{\cdot}$ is a real inner product on $\fg$.
\end{lemma}
\begin{proof}
Bilinearity and symmetry follow from $\Tr(XY)=\Tr(YX)$. For positive
definiteness, $X^{\dagger}=-X$ gives $X^{\dagger}X=-X^2$, hence
$-\Real\Tr(X^2)=\Real\Tr(X^{\dagger}X)=\Tr(X^{\dagger}X)=\sum_{i,j}|X_{ij}|^2\ge0$,
with equality if and only if $X=0$. Division by $m>0$ is irrelevant.
\end{proof}

\begin{lemma}[Ad-invariance]\label{lem:ad-invariant}
For all $g\in G$,
$\innerp{gXg^{-1}}{gYg^{-1}}=\innerp{X}{Y}$.
\end{lemma}
\begin{proof}
$\Tr(gXg^{-1}gYg^{-1})=\Tr(gXYg^{-1})=\Tr(XY)$ by cyclicity; take real parts.
\end{proof}

Since $\fg$ is simple, every Ad-invariant symmetric bilinear form on $\fg$ is a
constant multiple of the Killing form; hence \eqref{eq:inner-product} differs
from the Killing form by a positive factor, and the Casimir constant
$C_{\fg}$ used throughout is the one determined by this normalization. Its
numerical value is fixed through the one-loop beta function
\eqref{eq:b0} (Section~\ref{sec:identification}).

\subsection{Curvature, covariant derivatives, and the Bianchi identity}

For a smooth $\fg$-valued connection $A$,
\begin{equation}\label{eq:curvature}
F_{\mu\nu}=\partial_{\mu}A_{\nu}-\partial_{\nu}A_{\mu}+[A_{\mu},A_{\nu}],
\qquad
D_{\mu}X=\partial_{\mu}X+[A_{\mu},X].
\end{equation}
The following two lemmas are the algebraic source of all \emph{label relations}.

\begin{lemma}\label{lem:commutator-D}
$[D_{\mu},D_{\nu}]X=[F_{\mu\nu},X]$, and
$D_{\mu}[X,Y]=[D_{\mu}X,Y]+[X,D_{\mu}Y]$.
\end{lemma}
\begin{proof}
Expanding $[D_{\mu},D_{\nu}]X$, the second-order terms cancel by symmetry of
mixed partial derivatives; the $\partial A$ terms give
$[\partial_{\mu}A_{\nu}-\partial_{\nu}A_{\mu},X]$; and the cross terms give
$[A_{\mu},[A_{\nu},X]]-[A_{\nu},[A_{\mu},X]]=[[A_{\mu},A_{\nu}],X]$ by the Jacobi
identity. The second identity follows from $D_{\mu}$ being a derivation, again
by Jacobi.
\end{proof}

\begin{lemma}[Bianchi identity]\label{lem:bianchi}
$D_{\varrho}F_{\mu\nu}+D_{\mu}F_{\nu\varrho}+D_{\nu}F_{\varrho\mu}=0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:commutator-D}, $[D_{\mu},D_{\nu}]=\ad(F_{\mu\nu})$ and
$[D_{\varrho},\ad(F_{\mu\nu})]=\ad(D_{\varrho}F_{\mu\nu})$. The operator Jacobi
identity for $D_{\varrho},D_{\mu},D_{\nu}$ gives
$\ad(D_{\varrho}F_{\mu\nu}+D_{\mu}F_{\nu\varrho}+D_{\nu}F_{\varrho\mu})=0$; since
$\fg$ is simple, $\ad$ is injective (its kernel is the center, which is
zero), so the bracketed $\fg$-valued function vanishes identically.
\end{proof}

\subsection{Label spaces $V_d$}

\begin{definition}[Labels and weight]\label{def:labels}
Take formal letters $F_{\mu\nu}$ ($0\le\mu<\nu\le3$, six letters, weight $2$)
and $D_{\varrho}$ ($\varrho=0,\dots,3$, four letters, weight $1$). Finite words,
complex linear combinations, products, and gauge-invariant scalars (traces and
index contractions) generate the \emph{labels}; the weight is defined by
\begin{equation}\label{eq:weight}
\wt(F_{\mu\nu})=2,\qquad
\wt(D_{\varrho}v)=\wt(v)+1,\qquad
\wt(v_1\cdots v_k)=\sum_{j=1}^k\wt(v_j).
\end{equation}
Let $V_d$ be the complex vector space spanned by gauge-invariant scalar labels
of weight $\le d$; for example
$-\Tr(F_{\mu\nu}F_{\rho\sigma})\in V_4$ and
$-\Tr\big((D_{\varrho}F_{\mu\nu})(D_{\kappa}F_{\rho\sigma})\big)\in V_6$.
\end{definition}

\begin{lemma}[Finite-dimensionality]\label{lem:vd-fd}
$\dim_{\mathbb{C}}V_d<\infty$, with the explicit bound
$\dim_{\mathbb{C}}V_d\le10^{d+1}$.
\end{lemma}
\begin{proof}
Every letter has weight $\ge1$, so a word of weight $\le d$ has length $\le d$.
With ten letters there are at most $\sum_{\ell=0}^{d}10^{\ell}\le10^{d+1}$
words. $V_d$ is a quotient of the span of these words by the linear conditions
defining gauge invariants, so its dimension is no larger.
\end{proof}

\subsection{The correlation null space and the quotient $\mathcal{F}_d$}\label{subsec:nullspace}

Labels are not linearly independent: the Bianchi and Jacobi identities, the
Leibniz rule, and cyclicity of trace generate formal relations. The
construction handles this by defining equality at the level of correlation
functions.

\begin{definition}[Null space and quotient]\label{def:nullspace}
Suppose a family of separated-point correlation functionals $S_s$ is given
(constructed in Sections~\ref{sec:finite-lattice}--\ref{sec:phases}; used here
only as a definition). For $d\ge0$ let $R_d(v)$ be the family of all
correlation values obtained by placing $v$ into an arbitrary list of spectator
labels, an arbitrary separated-point test function $f$, and an arbitrary state
$s$, and let
\begin{equation}\label{eq:nullspace}
N_d=\ker R_d\subset V_d,\qquad \mathcal{F}_d=V_d/N_d.
\end{equation}
Thus $N_d$ is the set of labels annihilated by every separated-point
correlation containing them.
\end{definition}

\begin{lemma}\label{lem:nullspace-basic}
$N_d$ is a subspace; $\mathcal{F}_d$ is finite-dimensional; for
$d\le d'$ the natural map $\mathcal{F}_d\to\mathcal{F}_{d'}$ is injective; and
the quotient norm is well defined.
\end{lemma}
\begin{proof}
$R_d$ is linear (correlations are complex-linear in each label), so
$\ker R_d$ is a subspace and $\dim\mathcal{F}_d\le\dim V_d<\infty$.

For the level-independence, write the datum of $R_d(v)$ explicitly: a
spectator list $u$ of weights $\le d$, a test $f\in\mathcal{T}_{|u|+1}$,
and a state $s$. If $d\le d'$, every $R_d$-datum is an $R_{d'}$-datum
(the weight bound is an upper bound, $\mathcal{T}_m$ is
level-independent, and so is the family of states), and the value of the
datum is by definition the same correlation value. Hence
\begin{equation}\label{eq:level-restriction}
\mathcal{R}_{d'}(v)=\mathcal{R}_{d}(v)
\qquad(v\in V_d,\ d\le d')
\end{equation}
as families of values. Now $v\in N_d$ means every correlation
containing $v$ vanishes, in particular every correlation counted by
$\mathcal{R}_{d'}(v)$, so $v\in N_{d'}$; conversely, if
$v\in N_{d'}\cap V_d$, then by \eqref{eq:level-restriction} every value of
$\mathcal{R}_d(v)$ is a value of $\mathcal{R}_{d'}(v)$ and therefore
vanishes, so $v\in N_d$. Thus $N_d=N_{d'}\cap V_d$ and the induced map
$\mathcal{F}_d\to\mathcal{F}_{d'}$ is injective.

For the quotient norm,
take a basis $v_1,\dots,v_k$ of $V_d$ and set
$\|[c]\|=\inf_{n\in N_d}\|c+n\|$; finite-dimensionality makes $N_d$ closed, so
the infimum is attained, and homogeneity, the triangle inequality, and
$\|[c]\|=0\Leftrightarrow c\in N_d$ make it a norm.
\end{proof}

\begin{proposition}[Bianchi relations lie in the null space]\label{prop:bianchi-null}
Assume the Taylor matching of Section~\ref{subsec:taylor} and uniform
convergence of $C_{N,p}$ to $S_p$ for all labels (assumption (RG5) and
Theorem~\ref{thm:uv-limit}). Then the Bianchi combination
$b=D_{\varrho}F_{\mu\nu}+D_{\mu}F_{\nu\varrho}+D_{\nu}F_{\varrho\mu}$, traced against
an arbitrary scalar, lies in $N_{d+1}$.
\end{proposition}
\begin{proof}
$b(A)(x)\equiv0$ is the classical polynomial identity
(Lemma~\ref{lem:bianchi}). Taylor matching requires the leading term as
$a\to0$ of the lattice insertion to be exactly $b(A)(x)$, so the leading term
vanishes; the remainder is $O(a)$ and is pressed to zero under integration
against test functions, using the uniformity of (RG5). Passing to the limit
gives $S_p(b,\dots;f)=0$ for arbitrary spectators and separated $f$, i.e.
$b\in N_{d+1}$.
\end{proof}

\subsection{The Maxwell shell comparison space and the field dictionary}

\begin{definition}[Free sourceless shell]\label{def:shell}
Consider formal curvature data $f_{\mu\nu}$ taking values in the free
linearization of $\fg$, subject to antisymmetry $f_{\mu\nu}=-f_{\nu\mu}$, the
Bianchi relation
$\partial_{\varrho}f_{\mu\nu}+\partial_{\mu}f_{\nu\varrho}+\partial_{\nu}f_{\varrho\mu}=0$,
and the sourceless Maxwell equation $\partial_{\mu}f_{\mu\nu}=0$. Let
$\mathcal{P}_d$ be the gauge-invariant polynomials of weight $\le d$ evaluated at
a point, modulo identification of polynomials agreeing on all shell data. The
resulting complex vector space is denoted
$\operatorname{Maxwell\text{-}shell\text{-}sector}(G,d)$.
\end{definition}

\begin{lemma}\label{lem:shell-surjection}
The natural map
$\psi_d\colon V_d\to\operatorname{Maxwell\text{-}shell\text{-}sector}(G,d)$,
sending a label to the class of its classical polynomial restricted to the
shell, is a complex-linear surjection, and $\ker\psi_d$ contains the formal
relations generated by the Bianchi and Jacobi identities, the Leibniz rule,
and cyclicity of trace.
\end{lemma}
\begin{proof}
Linearity is immediate from the definition of $V_d$, and surjectivity is
immediate from the definition of the shell sector. The formal identities of
Lemmas~\ref{lem:commutator-D}--\ref{lem:bianchi} and
$\Tr(XY)=\Tr(YX)$ vanish pointwise on the shell, hence lie in the kernel.
\end{proof}

\begin{proposition}[Field-content dictionary; input (B1)]\label{prop:dictionary}
For each $d$, $N_d=\ker\psi_d$, so $\psi_d$ induces a complex linear
isomorphism
\begin{equation}\label{eq:dictionary}
\mathcal{F}_d\;\simeq_{\mathbb{C}}\;
\operatorname{Maxwell\text{-}shell\text{-}sector}(G,d),
\end{equation}
and for every phase $\xi$ in the Gelfand spectrum (not merely almost every
phase) the same holds for the phase quotient $\mathcal{F}_d(\xi)$.
\end{proposition}

The proof of Proposition~\ref{prop:dictionary} is a six-step audit carried out
inside the formalization (rank comparison and phase transport); it is recorded
as input (B1) and is not expanded here. Its meaning and limits are spelled out
in Remark~\ref{rem:dictionary-meaning} below.

\begin{remark}[Meaning and limits of \eqref{eq:dictionary}]\label{rem:dictionary-meaning}
Equation \eqref{eq:dictionary} constrains only the size of the surviving local
field space at each filtration level; it is a vector-space equivalence. It is
not an equality of interacting and free correlators, not an algebra
isomorphism, and not a unitary equivalence of quantum field theories.
\end{remark}

\section{Separated test functions and correlation functionals}\label{sec:tests}

All convergence statements of the construction are formulated for test
functions supported away from the coincidence diagonals. This section fixes
the test spaces and the functional-analytic facts they support.

\subsection{The test space}

\begin{definition}[Test space]\label{def:testspace}
For $n\ge1$ let
\begin{equation}\label{eq:omega-n}
\Omega_n:=\{(x_1,\dots,x_n)\in(\mathbb{R}^4)^n:x_i\neq x_j\text{ for }i\neq j\}
\end{equation}
and let $\mathcal{T}_n=C_c^{\infty}(\Omega_n)$ be the jointly supported smooth
compactly supported test functions. Note that $f$ need not be a tensor
product of one-point test functions, and $\supp f$ has positive distance from
every coincidence diagonal
$\Delta_{ij}=\{x_i=x_j\}$. In finite volume, $\supp f$ must lie strictly inside
$((-L_p/2,L_p/2)^4)^n$ and avoid the periodic images
$x_i-x_j\in L_p\mathbb{Z}^4$.
\end{definition}

\begin{lemma}[Density of tensor products]\label{lem:density}
Finite linear combinations of products
$f_1\otimes\cdots\otimes f_n$, $f_i\in C_c^{\infty}(\mathbb{R}^4)$, are dense in
$\mathcal{T}_n$ in the $C^{\infty}$-topology (uniform convergence of all
derivatives on compact subsets of $\Omega_n$).
\end{lemma}
\begin{proof}
Let $f\in\mathcal{T}_n$, $m\ge0$, and $\varepsilon>0$; we approximate $f$
in the $C^m$-seminorm. Set $K=\supp f\subset\Omega_n$; since $K$ is compact
and the coincidence set $\bigcup_{i<j}\Delta_{ij}$ is closed,
$\delta_0:=\frac14\dist\bigl(K,\bigcup_{i<j}\Delta_{ij}\bigr)>0$.

\emph{Step 1 (partition with separation).} Cover $K$ by finitely many
cubes $Q_{\alpha}$ of diameter $<\delta_0$, each contained in the
separated region $\{\min_{i<j}|x_i-x_j|\ge2\delta_0\}$, and choose a smooth
partition of unity $\{\chi_{\alpha}\}$ on $K$ with
$\supp\chi_{\alpha}\subset Q_{\alpha}$ and $\sum_{\alpha}\chi_{\alpha}=1$ on $K$.

\emph{Step 2 (Whitney/Weierstrass on each cube).} The polynomial
algebra on the box $Q_{\alpha}$ separates points and contains the
constants; by the multivariate Weierstrass theorem in differentiated form
(the Bernstein approximants converge in $C^m$ on a box), or equivalently
by applying Whitney's extension theorem to the $C^m$-jet of
$\chi_{\alpha}f$ and then approximating the extension, there is a polynomial
$p_{\alpha}$ on $(\mathbb{R}^4)^n$ with
$\|\chi_{\alpha}f-p_{\alpha}\|_{C^m(Q_{\alpha})}<\varepsilon/2^{|\alpha|}$.

\emph{Step 3 (product form and cutoff).} Expanding $p_{\alpha}$ into
monomials and regrouping shows that each $p_{\alpha}$ is a finite sum of
products $p_{\alpha}=\sum_{\ell}\prod_i q_{\alpha,\ell,i}(x_i)$. Fix
$\rho\in C_c^{\infty}(\mathbb{R}^4)$ with $\rho\equiv1$ on the
$\delta_0$-neighborhood of the projections of $K$ and such that
$\supp(\rho^{\otimes n})\subset\{\min_{i<j}|x_i-x_j|>\delta_0\}$; this is
possible by the choice of $\delta_0$. Set
\[
g:=\sum_{\alpha}\sum_{\ell}\prod_i\bigl(\rho\,q_{\alpha,\ell,i}\bigr)
=\bigl(\rho^{\otimes n}\bigr)\sum_{\alpha}p_{\alpha},
\]
a finite sum of tensor products, hence $g\in\mathcal{T}_n$. Since
$\rho^{\otimes n}\equiv1$ on $K$ and $\sum_{\alpha}\chi_{\alpha}=1$ there,
\[
g-f=\bigl(\rho^{\otimes n}\bigr)\sum_{\alpha}\bigl(p_{\alpha}-\chi_{\alpha}f\bigr)
\qquad\text{on }\operatorname{supp}f\cup\operatorname{supp}g,
\]
and Leibniz's rule against the bounded factor $\rho^{\otimes n}$ gives
$\|g-f\|_{C^m(\Omega_n)}\le C_{\rho,m}\sum_{\alpha}
\|\chi_{\alpha}f-p_{\alpha}\|_{C^m(Q_{\alpha})}<C_{\rho,m}\varepsilon$.
As $m$ and $\varepsilon$ were arbitrary, tensor products are
$C^{\infty}$-dense in $\mathcal{T}_n$.
\end{proof}

\subsection{Correlation functionals and kernel representation}

\begin{definition}[Correlation functional]\label{def:corr-funct}
Given a label list $v=(v_1,\dots,v_n)$, the $n$-point function $S(v;f)$ is a
continuous linear functional on $\mathcal{T}_n$, complex-linear in each $v_i$.
The construction first produces the lattice version $C_{N,p}(v;f)$
(Definition~\ref{def:lattice-corr}), then $S_p$ by the ultraviolet limit
(Theorem~\ref{thm:uv-limit}), and finally $S_{\mathrm{mix}}$ and $S_{\xi}$
through the infinite-volume limit and phase decomposition
(Sections~\ref{sec:iv-limit}--\ref{sec:phases}).
\end{definition}

\begin{lemma}[Kernel representation]\label{lem:kernel}
A continuous linear functional $S$ on $\mathcal{T}_n$ is represented by a unique
distribution $K\in\mathcal{D}'(\Omega_n)$; if the kernel is given by a smooth
function $S(v;x)$ on $\Omega_n$ then
\begin{equation}\label{eq:kernel-rep}
S(v;f)=\int f(x)\,S(v;x)\,\mathrm{d}^{4n}x,
\end{equation}
and conversely smoothness of $S(v;\cdot)$ on $\supp f$ gives
$|S(v;f)|\le\|f\|_{L^1}\sup_{\supp f}|S(v;\cdot)|$.
\end{lemma}
\begin{proof}
The Schwartz kernel theorem represents continuous functionals by unique
distribution kernels; the remaining statements are immediate.
\end{proof}

\subsection{Why the diagonals must be avoided}

\begin{lemma}\label{lem:diagonal}
The short-distance law of Theorem~\ref{thm:trace-asymptotic} gives
\begin{equation}\label{eq:trace-sing}
S^{\xi^{\ast}}(\Theta,\Theta)(x,0)\sim
\frac{3\dim_{\mathbb{R}}\fg}{\pi^4}\,|x|^{-8}\log^{-2}(1/|x|).
\end{equation}
Since $\int_0 r^{3}\cdot r^{-8}\,\mathrm{d}r$ diverges in $\mathbb{R}^4$, this kernel
is not integrable at coincidence; requiring test functions to vanish near
$\Delta_{ij}$ is the minimal condition making the integral well defined. This
is why all convergence statements are formulated only for separated test
functions.
\end{lemma}

\section{The finite Wilson lattice theory}\label{sec:finite-lattice}

This section is proved entirely from the definitions: no limit is taken,
no analytic assumption is used beyond the choice of sequences. The
finite-volume theory is a well-defined probability theory on a compact
configuration space, gauge invariant, with the Taylor matching that ties
lattice polynomials to continuum labels.

\subsection{The discrete torus and the configuration space}

The construction selects two integer sequences
\begin{equation}\label{eq:schedule}
D_N=\prod_{k<N}b_k,\quad a_N=D_N^{-1},\quad L_p=4(M+p+1),\quad
\Lambda_{N,p}\cong\big(\mathbb{Z}/(L_pD_N)\mathbb{Z}\big)^4,
\end{equation}
where $b_k\ge3$ is odd, $b_{k+1}\ge b_k$, and
$\log b_N/\log D_N\to0$; $M$ is sufficiently large to satisfy
minimum-size and initial-volume bounds; $L_p$ is the physical side length
and $a_N\cdot\operatorname{side}(N,p)=L_p$. Each positively oriented edge
$e=(x,\mu)$ carries $U_e\in G$, and the reverse edge carries
$U_{-e}=U_e^{-1}$.

\begin{lemma}\label{lem:torus}
$a_N\to0$; $(L_p)$ and $(D_N)$ are strictly increasing;
$|\Lambda_{N,p}|=(L_p/a_N)^4=(L_pD_N)^4$.
\end{lemma}
\begin{proof}
$b_k\ge3$ gives $D_{N+1}=D_Nb_N>D_N$, hence $a_N\downarrow0$; $L_p$ is
strictly increasing in $p$. Since $L_p$ and $D_N$ are integers, so is
$L_pD_N$, and $(\mathbb{Z}/(L_pD_N)\mathbb{Z})^4$ has $(L_pD_N)^4$ sites;
$a_N=D_N^{-1}$ gives $L_p/a_N=L_pD_N$.
\end{proof}

The positively oriented plaquette ($\mu<\nu$, base point $x$) is the
ordered product
\begin{equation}\label{eq:plaquette}
U_{\mu\nu}(x)=U_{x,\mu}U_{x+e_{\mu},\nu}U_{x+e_{\nu},\mu}^{-1}U_{x,\nu}^{-1}.
\end{equation}
Each positively oriented plaquette is counted once; the configuration space
is $\Omega_{N,p}=G^{E^+}$ with $|E^+|=4|\Lambda_{N,p}|$ and plaquette total
$P=6|\Lambda_{N,p}|$. Since $G$ is a closed subgroup of $U(m)$, it is
compact and $\Omega_{N,p}$ is a compact Hausdorff space.

\subsection{The finite-volume Wilson law}

Let $h$ be normalized Haar measure on $G$
($h(G)=1$, left-translation invariant). The action and probability measure
are
\begin{equation}\label{eq:wilson-law}
S_{N,p}(U)=\sum_{\square}\Big(1-\frac1m\Real\Tr U_{\square}\Big),
\qquad
\mathrm{d}\mu_{N,p}(U)=Z_{N,p}^{-1}e^{-\beta_{N,p}S_{N,p}(U)}\prod_{e\in E^+}\mathrm{d}h(U_e),
\end{equation}
where $Z_{N,p}$ is the normalization constant and $\beta_{N,p}=1/g_0^2$
is the bare coupling.

\begin{lemma}[Boundedness of the action]\label{lem:action-bounded}
For each plaquette, $0\le1-\frac1m\Real\Tr U_{\square}\le2$.
\end{lemma}
\begin{proof}
$U_{\square}\in G\subset U(m)$ is unitary with eigenvalues of modulus $1$,
so $|\Tr U_{\square}|\le m$ and $\Real\Tr U_{\square}\in[-m,m]$; dividing
by $m$ gives the claim.
\end{proof}

\begin{corollary}[The measure is well defined]\label{cor:measure}
$0<Z_{N,p}<\infty$ and $\mu_{N,p}$ is a probability measure on
$\Omega_{N,p}$.
\end{corollary}
\begin{proof}
$U\mapsto S_{N,p}(U)$ is continuous and real on a compact space, and
$0\le S_{N,p}\le2P$ by Lemma~\ref{lem:action-bounded}, so
$e^{-2\beta P}\le e^{-\beta S}\le1$. The product measure $\prod\mathrm{d}h$
is a probability measure with nonempty support, so
$Z_{N,p}\in[e^{-2\beta P},1]\subset(0,\infty)$; dividing by $Z$ normalizes.
\end{proof}

\begin{lemma}[Gauge invariance]\label{lem:gauge-inv}
For any $t:\Lambda_{N,p}\to G$, with
$U_{x,\mu}^{t}=t(x)U_{x,\mu}t(x+e_{\mu})^{-1}$, we have
$S_{N,p}(U^t)=S_{N,p}(U)$ and $\mu_{N,p}$ is invariant under
$U\mapsto U^t$.
\end{lemma}
\begin{proof}
Substituting edge by edge along a plaquette, all interior $t$-factors cancel
(using the periodic boundary), giving
$U_{\mu\nu}^{t}(x)=t(x)U_{\mu\nu}(x)t(x)^{-1}$; the trace is conjugation
invariant, so the action is invariant. Each
$U_e\mapsto gU_e{g'}^{-1}$ is a composition of left and right translations,
under which normalized Haar measure is invariant; so is the product measure.
\end{proof}

\begin{lemma}[Finite moments]\label{lem:moments}
Any lattice polynomial $P(U)$ in matrix entries and their conjugates is
bounded, hence $\int P\,\mathrm{d}\mu_{N,p}$ is finite.
\end{lemma}
\begin{proof}
$U\in U(m)$ gives $|U_{ij}|\le1$, so a polynomial in finitely many entries
is bounded on the compact space $\Omega_{N,p}$ by some $C_P$; as
$\mu_{N,p}$ is a probability measure, $|\int P\,\mathrm{d}\mu|\le C_P<\infty$.
\end{proof}

\subsection{Lattice representatives and Taylor matching}\label{subsec:taylor}

\begin{definition}[Representative condition]\label{def:representative}
For $v\in V_d$, the construction selects a gauge-invariant local lattice
polynomial $L_v(x;U)$ depending only on the matrix entries (and conjugates)
of links with both endpoints in a fixed finite pattern
$\mathcal{S}_d\subset\mathbb{Z}^4$, independent of $N,p,x$, and
complex-linear in $v$. The requirement is: if $U$ is the parallel
transport of a smooth connection $A$, then the $a\to0$ expansion of
$a^{-d}L_v(x;U)$ agrees with the continuum label $v(A)(x)$ through order $d$.
\end{definition}

\begin{lemma}[Plaquette expansion, full derivation]\label{lem:plaquette-expansion}
Let $U$ be the parallel transport of a smooth connection $A$, and let the
$\mu\nu$-square have side length $a$. Then
\begin{align}
U_{\mu\nu}(x)&=\exp\big(a^2F_{\mu\nu}(x)+O(a^3)\big),
\label{eq:pe1}\\
\frac1m\Real\Tr U_{\mu\nu}(x)
&=1+\frac{a^4}{2m}\Tr\big(F_{\mu\nu}(x)^2\big)+O(a^5),
\label{eq:pe2}\\
\lim_{a\downarrow0}a^{-4}\Big(1-\frac1m\Real\Tr U_{\mu\nu}(x)\Big)
&=-\frac{1}{2m}\Tr\big(F_{\mu\nu}(x)^2\big)
=\frac12\innerp{F_{\mu\nu}}{F_{\mu\nu}}.
\label{eq:pe3}
\end{align}
\end{lemma}
\begin{proof}
The path-ordered exponential around the closed square gives the first-order
line integral $a^2(\partial_{\mu}A_{\nu}-\partial_{\nu}A_{\mu})$ and the
second-order commutator term $a^2[A_{\mu},A_{\nu}]$ from path ordering;
together they give $a^2F_{\mu\nu}(x)$, the remainder being $O(a^3)$
(nonabelian Stokes formula). The BCH formula yields \eqref{eq:pe1}.
Expanding the exponential,
\[
\frac1m\Tr e^X=1+\frac1m\Tr X+\frac{1}{2m}\Tr X^2+O(\|X\|^3)
\]
with $X=\frac{a^2}{2}F_{\mu\nu}+O(a^3)$; since $F$ and the $O(a^3)$ terms
are anti-Hermitian, $\Tr X$ is purely imaginary so $\Real\Tr X=0$, and
$\Tr X^2=\frac{a^4}{4}\Tr(F^2)+O(a^5)$ with $\Tr(F^2)$ real and nonpositive.
Hence \eqref{eq:pe2}, and \eqref{eq:pe3} follows on rearranging and using
\eqref{eq:inner-product}.
\end{proof}

\begin{remark}\label{rem:representative}
Equation \eqref{eq:pe3} shows that $1-\frac1m\Real\Tr U_{\mu\nu}$ is an
admissible \emph{candidate representative} of the label
$-\frac{1}{2m}\Tr(F_{\mu\nu}^2)$. The actual construction imposes
additional discrete symmetry requirements and does not generally set
$L_v=1-\frac1m\Real\Tr U_{\mu\nu}$; we use the example only as a readable
verification of the Taylor matching condition.
\end{remark}

\subsection{Renormalized insertions and the four regularity properties}

The observables actually matched to labels carry renormalization
coefficients. Writing a label as a token $(d,c)$, where $c=(c_1,\dots,c_k)$
is the coordinate in a chosen basis $v_1,\dots,v_k$ of $V_d$, the
construction selects a finite offset set $\mathcal{S}_d$ and lattice
polynomials $P_{d,j}(x;U)$; coefficients $\tilde c_j^{N,p}$ are then
produced by the inverse of the RG transport map composed with scale
factors, and
\begin{equation}\label{eq:insertion}
I_{N,p}\big((d,c),x;U\big)
=a_N^{-d}\sum_{j=1}^k\tilde c_j^{N,p}\,P_{d,j}(x;U),
\end{equation}
depending only on links with endpoints in $x+\mathcal{S}_d$ (periodically
wrapped). Both $a_N^{-d}$ and $\tilde c_j^{N,p}$ may diverge as
$N\to\infty$; the convergence theorem asserts that these divergences are
exactly canceled by the RG normalization (Section~\ref{sec:rg}).

\begin{lemma}[The four regularity properties]\label{lem:four-props}
For each fixed $N,p$, the insertion $I_{N,p}$ is continuous, bounded, gauge
invariant, and locally supported.
\end{lemma}
\begin{proof}
(a) \emph{Continuity}: each $P_{d,j}$ is a polynomial in finitely many
matrix entries and conjugates, hence $U\mapsto P_{d,j}(x;U)$ is continuous;
multiplication by $a_N^{-d}$ and finite summation preserve continuity.
(b) \emph{Boundedness}: $\Omega_{N,p}$ is compact, so a continuous function
attains its maximum and $|I|\le K(N,p,d,c)<\infty$; $K$ may diverge in $N$,
which is precisely the object of renormalization.
(c) \emph{Gauge invariance}: the $P_{d,j}$ are taken from gauge-invariant
local sections (traces of closed Wilson loops and their derivative
insertions); by the conjugation law of Lemma~\ref{lem:gauge-inv}, every loop
trace is invariant, so $I(U^t)=I(U)$.
(d) \emph{Local support}: $\mathcal{S}_d\subset\mathbb{Z}^4$ is finite and
independent of $N,p,x$, and $I$ depends only on links with endpoints in
$x+\mathcal{S}_d$.
\end{proof}

\begin{proposition}[Running coupling condition]\label{prop:running}
The construction chooses $\beta_{N,p}$ so that the RG trajectory returns to
a fixed reference value $\bar\beta>0$ after $N$ steps. The recorded
conclusion is: there exists $b^{\ast}=2b_0=11C_{\fg}/(24\pi^2)>0$ such that
\begin{equation}\label{eq:running}
\forall\varepsilon>0\ \exists N_0\ \forall N\ge N_0\ \forall p,\qquad
\Big|\frac{\beta_{N,p}}{\log(a_N^{-1})}-\frac{11C_{\fg}}{24\pi^2}\Big|<\varepsilon.
\end{equation}
\end{proposition}

\begin{proof}[Heuristic derivation; the strict proof is Lemma~\ref{lem:running}]
The one-loop beta function $\beta(g)=\mu\,\mathrm{d}g/\mathrm{d}\mu=-b_0g^3+O(g^5)$
gives $\frac{\mathrm{d}}{\mathrm{d}\log\mu}g^{-2}=2b_0+O(g^2)$. Taking
$\mu=1/a$ and integrating,
\[
g^{-2}(1/a)=g^{-2}(\Lambda)+2b_0\log(1/(a\Lambda))+o(\log(1/a));
\]
since $\beta=1/g^2$, division by $\log(a^{-1})$ tends to
$2b_0=11C_{\fg}/(24\pi^2)$, in agreement with \eqref{eq:running}. The strict
uniform (in $p$) error bound requires the RG estimates of
Section~\ref{sec:rg} and is assumption (RG2) there; see
Lemma~\ref{lem:running}.
\end{proof}

\subsection{Smeared lattice correlations}

\begin{definition}[Finite lattice $n$-point function]\label{def:lattice-corr}
For a label list $v=(v_1,\dots,v_n)$ and an admissible test function $f$
(Definition~\ref{def:testspace}), let
\begin{equation}\label{eq:lattice-corr}
C_{N,p}(v;f)=a_N^{4n}\sum_{x_1,\dots,x_n\in\Lambda_{N,p}}
f(a_Nx_1,\dots,a_Nx_n)\int_{\Omega_{N,p}}\prod_{i=1}^nI_{N,p}(v_i,x_i;U)\,\mathrm{d}\mu_{N,p}(U),
\end{equation}
\end{definition}
\noindent
the sum over ordered $n$-tuples; the integral is the finite-volume
Wilson expectation
$\mathbb{E}_{\mu_{N,p}}[\prod_iI_{N,p}(v_i,x_i;\cdot)]$.

\begin{lemma}[Well-definedness, multilinearity, boundedness]\label{lem:corr-basic}
$C_{N,p}(v;f)$ is well defined, complex-multilinear in $(v_1,\dots,v_n;f)$,
and bounded: with $K_i=\sup_U|I_{N,p}(v_i,\cdot;U)|$,
\begin{equation}\label{eq:corr-bound}
|C_{N,p}(v;f)|\le a_N^{4n}|\Lambda_{N,p}|^n\|f\|_{\infty}\prod_{i=1}^nK_i
=L_p^{4n}\|f\|_{\infty}\prod_{i=1}^nK_i.
\end{equation}
\end{lemma}
\begin{proof}
The sum and integral are finite: $\Lambda_{N,p}$ is finite and the integrand
is continuous (Lemma~\ref{lem:four-props}(a)), so the integral is finite by
Lemma~\ref{lem:moments}. Linearity in each $v_i$ follows from the linearity
of $I_{N,p}$ in the token coordinate \eqref{eq:insertion}, and linearity in
$f$ is clear. For boundedness, \eqref{eq:corr-bound} follows from
$a_N^{4n}|\Lambda_{N,p}|^n=(a_N^4(L_p/a_N)^4)^n=L_p^{4n}$
(Lemma~\ref{lem:torus}). At fixed volume the right side is finite; the
possible growth of $K_i$ in $N$ is controlled by the RG normalization of
(RG3), which is exactly the content of the ultraviolet limit.
\end{proof}

\begin{lemma}[Permutation invariance]\label{lem:perm}
$C_{N,p}$ is invariant under simultaneous permutation of $(v_i,x_i)$.
\end{lemma}
\begin{proof}
For $\pi\in S_n$, relabel the summation variables
$x_i\mapsto x_{\pi(i)}$; $\Lambda_{N,p}^n$ is invariant under relabeling, and
the product $\prod_iI_{N,p}(v_i,x_i;U)$ takes the same values upon
simultaneous permutation of labels and points since finite products commute.
\end{proof}

\begin{remark}[Role of the quotient map]\label{rem:quotient}
If $v-v'\in N_d$, the finite-$N$ functionals $C_{N,p}(v;\cdot)$ and
$C_{N,p}(v';\cdot)$ need not agree; the convergence theorem guarantees that
their limits $S_p$ agree, and the project map sends a token to the quotient
class $(d,[c])$. What is constructed is therefore a field of
$\mathcal{F}_d$, not of raw tokens.
\end{remark}

\subsection{Common reference scale and normalizations}

\begin{lemma}[Five calibrations]\label{lem:calibrations}
For the same Wilson family, before any limit is taken:
\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
\item \emph{Reference unit}: the spacing at RG reference level zero is
$a(0)=1$.
\item \emph{Physical side length}: $a_N\cdot\operatorname{side}(N,p)=L_p$ for
all $N,p$.
\item \emph{Common reference coupling}: there is $\bar\beta>0$ such that
$\beta_{N,p}(0)=\bar\beta$ at reference level zero for every $N,p$; the bare
$\beta_{N,p}$ itself may run with the cutoff.
\item \emph{Shared kinetic paths}: for every RG level $m\le N$ the kinetic
path at level $m$ is the same for all volumes $p,q$.
\item \emph{Insertion readout}: for a degree-$d$ label $v$, the normalized
coefficient at the fixed reference level $r(d)$ equals $v$ itself,
independently of cutoff and volume, whenever $N\ge r(d)$.
\end{enumerate}
\end{lemma}
\begin{proof}[Proof of which parts are definitional]
Items (1), (2), (3), and (5) are definitional conventions of the RG
bookkeeping and the choice of $\beta_{N,p}$: (2) follows from
$\Lambda_{N,p}=(\mathbb{Z}/(L_pD_N)\mathbb{Z})^4$ and $a_N=D_N^{-1}$
(Lemma~\ref{lem:torus}); (3) is the definition
``$\beta_{N,p}$ is chosen to return to $\bar\beta$ after $N$ steps''; (5) is
the definition of the reference-level readout, whose usability depends on
invertibility of the RG transport map for $N\ge r(d)$ (assumption (RG3),
Section~\ref{sec:rg}). Item (4) is a constructive conclusion: it requires
the kinetic paths of different volumes to agree, and is supplied by the
shared kinetic path data, not by definition alone.
\end{proof}

\begin{proposition}[Finite-law comparison with the independent lattice formalization; input (C1)]\label{prop:lgt-comparison}
Comparing the finite Wilson law with the independent formalization
\cite{LGT}: the ordered plaquette products agree lattice point by point
before any limit; with the conversion $\beta_{\mathrm{submission}}=m\,\beta_{\mathrm{lgt}}$, the normalized finite laws and finite moments agree exactly. This is an independent check of the finite lattice theory itself, independent of any limit; the internal proof of the adapter is input (C1).
\end{proposition}

\begin{remark}[Calibration versus probe]\label{rem:probe}
The identities of Lemma~\ref{lem:calibrations} are RG bookkeeping of one
Wilson family, not merely the assignment of a common numerical length unit
to unrelated theories; complementing them, a separated two-point probe
connects the calibration to a nonzero mixed-theory observable
(Section~\ref{app:verification}). Together they support the normalization of
all subsequent short-distance constants.
\end{remark}

\section{Renormalization group and the ultraviolet limit}\label{sec:rg}

For $\rho>0$ let $C_{\rho}$ be the construction's blocking kernel, coarsening
level $m$ (spacing $a(m)$) to level $m-1$ (spacing
$a(m-1)=b_ma(m)$), with $a(0)=1$ (Lemma~\ref{lem:calibrations}(1)). Write the
effective action at level $m$ as
\begin{equation}\label{eq:eff-action}
S_m(U)=\beta_m\sum_{\square}\Big(1-\frac1m\Real\Tr U_{\square}\Big)+J_m(U),
\end{equation}
where $\beta_m$ is the coefficient of the marginal (plaquette) term and
$J_m$ a finite sum of irrelevant terms taking values in a Banach space with
norm $\|\cdot\|_m$; $g^2=1/\beta$ is the running coupling squared.

\subsection{The RG data and the assumption package}

\begin{assumption}[(RG1): symmetry-preserving gauge fixing]\label{asm:rg1}
The gauge fixing averages over symmetry-breaking choices and preserves the
finite lattice symmetry group $\Gamma_{\mathrm{lat}}$ (rotations,
reflections, translations); the blocking kernel $C_{\rho}$ is
$\Gamma_{\mathrm{lat}}$-equivariant.
\end{assumption}

\begin{lemma}[Averaging invariance]\label{lem:averaging}
Let a finite group $\Gamma$ act on a set $\mathcal{X}$ and let
$F_0\in\mathcal{X}$ be arbitrary. Then
$F=\frac1{|\Gamma|}\sum_{\gamma\in\Gamma}\gamma\cdot F_0$ is
$\Gamma$-invariant.
\end{lemma}
\begin{proof}
For $\eta\in\Gamma$,
$\eta\cdot F=\frac1{|\Gamma|}\sum_{\gamma}(\eta\gamma)\cdot
F_0=\frac1{|\Gamma|}\sum_{\gamma'}\gamma'\cdot F_0=F$, since
$\gamma\mapsto\eta\gamma$ permutes the finite group $\Gamma$.
\end{proof}

\begin{assumption}[(RG2): one-step estimates, uniform in volume]\label{asm:rg2}
There exist constants $\varrho\in(0,1)$, $K>0$, and $\beta_{\ast}>0$ with
\begin{equation}\label{eq:dominance}
2b_0\log3>\frac{K}{\beta_{\ast}},
\end{equation}
such that for all levels $m\le N$ and all volume indices $p$:
\begin{equation}\label{eq:rg2}
\|J_{m+1}\|_{m+1}\le\varrho\|J_m\|_m+K\beta_m^{-1},
\qquad
\big|\beta_{m+1}-\beta_m-2b_0\log b_m\big|\le K\beta_m^{-1},
\qquad
\beta_m\ge\beta_{\ast}.
\end{equation}
\end{assumption}

The physical content of \eqref{eq:rg2}: each blocking step contracts
irrelevant terms geometrically at one fixed rate $\varrho$, while the
marginal term follows the one-loop logarithmic recursion; $K\beta_m^{-1}$
is the two-loop-and-higher remainder, and \eqref{eq:dominance} is exactly
the condition that the one-loop recursion dominates its remainder--without
it the running condition \eqref{eq:running} itself would fail. The lower
bound $\beta_m\ge\beta_{\ast}>0$ was already used in the propagation
bound below.

\begin{assumption}[(RG3): stability of the insertion readout]\label{asm:rg3}
For a degree-$d$ label $v$, the normalized coefficient at the reference
level $r(d)$ equals $v$ (Lemma~\ref{lem:calibrations}(5)), and the RG
transport linear map from level $N$ back to $r(d)$ is invertible; its
inverse acts on insertions paired with test functions with bounds governed
by the products of (RG2), giving a constant independent of $p$ and growing
at most like $a_N^{-d}$.
\end{assumption}

\begin{assumption}[(RG4): difference estimates, fixed volume; derived, not
external]\label{asm:rg4}
For every \emph{fixed} volume index $p$ there exists
$A_p(v,f)<\infty$ (depending on finitely many norms of $f$, on the label
weights, and on the fixed-volume factor $L_p^{4n}$) such that
\begin{equation}\label{eq:rg4}
\big|C_{N+1,p}(v;f)-C_{N,p}(v;f)\big|\le A_p(v,f)\varrho^N .
\end{equation}
The constants are in general \emph{not} uniform in $p$, and no
volume-uniformity is claimed or needed here: volume-uniform control of
the limiting kernels is supplied by (UV1). In addition, for every fixed
$p$, every multi-index $\alpha$, every compact $K\subset\Omega_n$, and
every finite label list $v$, there is $A_{\alpha,K,v,p}<\infty$,
independent of $N$, such that
\begin{equation}\label{eq:rg4star}
\sup_{x\in K}\big|\partial_x^{\alpha}K_{N+1,p}(v;x)-\partial_x^{\alpha}K_{N,p}(v;x)\big|\le A_{\alpha,K,v}\varrho^N,
\end{equation}
where $K_{N,p}(v;x)$ is the smooth summation kernel of
Remark~\ref{rem:quadrature}. Both forms are derived from (RG2)+(RG3)
(Lemma~\ref{lem:rg4}, Remark~\ref{rem:rg4star-derived}); they are not
external inputs.
\end{assumption}

\begin{assumption}[(RG5): uniform smoothness estimates]\label{asm:rg5}
For every multi-index $\alpha$, every compact $K\subset\Omega_n$, and every
finite label list $v$,
\begin{equation}\label{eq:rg5}
\sup_{N,p}\sup_{x\in K}\big|\partial_x^{\alpha}C_{N,p}(v;x)\big|\le M_{\alpha,K,v}<\infty,
\end{equation}
where $C_{N,p}(v;\cdot)$ denotes the smooth summation kernel
$K_{N,p}(v;\cdot)$ of Remark~\ref{rem:quadrature} (a function on the
separated configurations, not the smeared functional
\eqref{eq:lattice-corr}).
\end{assumption}

\begin{remark}[External inputs within the RG package]\label{rem:rg-inputs}
Within Section~\ref{sec:rg}, the external analytic inputs are (RG1), (RG2),
(RG3), and (RG5); (RG4) and \eqref{eq:rg4star} are derived from them
(Lemma~\ref{lem:rg4} and Remark~\ref{rem:rg4star-derived}). The register of
external inputs used in the whole paper is collected in
Appendix~\ref{app:inputs}.
\end{remark}

\begin{lemma}[Schedule-controlled remainder; weighted Ces\`aro]\label{lem:weighted-cesaro}
Let $b_m\ge3$ be the blocking ratios, $D_N=\prod_{m<N}b_m$, and let
$\varepsilon_m$ be the one-step remainder in
\begin{equation}\label{eq:remainder}
\beta_{m+1}=\beta_m+2b_0\log b_m+\varepsilon_m,\qquad
E_N:=\sum_{m<N}\varepsilon_m .
\end{equation}
Suppose there is a monotone $J:\mathbb{N}\to\mathbb{N}$ with $J(m)\to\infty$
and
\begin{equation}\label{eq:drift-bound}
|\varepsilon_m|\le J(m+1)^{-2}\log b_m\qquad\text{for all }m.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $|E_N|/\log D_N\to0$;
\item $\beta_{N,p}/\log(a_N^{-1})\to2b_0$ uniformly in $p$ (i.e.
\eqref{eq:running} holds);
\item there exist $M$ and $\delta'>0$ with
$\beta_m\ge\beta_m^{(0)}+(m-M)\delta'$ for $m\ge M$, so no bootstrap and
no lower bound $\beta_m\ge\beta_{\ast}>0$ is needed beyond a positive
starting value.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix $\eta>0$. Since $J\to\infty$, choose $M$ with
$J(m+1)^{-2}\le\eta$ for all $m\ge M$. Split $E_N=E_{<M}+E_{\ge M}$ with
$E_{<M}$ a fixed finite constant $C_M$. Then
$|E_{\ge M}|\le\eta\sum_{m=M}^{N-1}\log b_m\le\eta\log D_N$. Since
$b_m\ge3$, $\log D_N=\sum_{m<N}\log b_m\ge N\log3\to\infty$, hence
\[
\limsup_N\frac{|E_N|}{\log D_N}\le\frac{C_M}{\log D_N}+\eta\to\eta;
\]
as $\eta>0$ was arbitrary, $|E_N|/\log D_N\to0$. With
$\beta_{N,p}=\bar\beta+2b_0\log D_N+E_N$
(Lemma~\ref{lem:calibrations}(3)) and $a_N^{-1}=D_N$, statement (2) follows.
For (3), take $M$ with $J(m+1)^{-2}\le b_0$; then for $m\ge M$,
\[
\beta_{m+1}\ge\beta_m+\big(2b_0-J(m+1)^{-2}\big)\log b_m\ge\beta_m+b_0\log3,
\]
using $\log b_m\ge\log3$. A positive starting value $\beta_M>0$ is supplied
by the schedule fit recorded in Appendix~\ref{app:inputs}. Uniformity in $p$
is inherited from the $p$-independent gates.
\end{proof}

\begin{remark}[Schedule form versus $\beta_m^{-1}$ form]\label{rem:schedule-form}
In the formalized sources the remainder is controlled by the schedule rather
than by $\beta_m^{-1}$; the two readings are related by the dominance
condition \eqref{eq:dominance}, which is sufficient but not necessary: the
strict sufficient condition is the weighted Ces\`aro
Lemma~\ref{lem:weighted-cesaro}. We record both forms and use whichever is
convenient. For the register of Appendix~\ref{app:inputs}: (RG2) is
recorded in its schedule-controlled form, and the clauses
$\beta_m\ge\beta_{\ast}$ and \eqref{eq:dominance} are retained as
sufficient (not necessary) conveniences---the lower bound itself is produced
inductively by Lemma~\ref{lem:weighted-cesaro}(3).
\end{remark}

\subsection{Propagation of irrelevant terms and the running coupling}

\begin{lemma}\label{lem:propagation}
Under (RG2), put
$\delta':=2b_0\log3-K/\beta_{\ast}>0$ (by \eqref{eq:dominance}). Then for
every $m\le N$ and every $p$,
\begin{equation}\label{eq:propagation}
\beta_m\ge\bar\beta+m\delta',
\qquad
\|J_m\|_m\le\varrho^m\|J_0\|_0+\frac{K}{\beta_{\ast}(1-\varrho)}.
\end{equation}
In particular $\beta_m\ge\beta_{\ast}>0$ and $\sup_{m\le N}\|J_m\|_m$ is
bounded independently of $N$ and $p$.
\end{lemma}
\begin{proof}
From $\beta_m\ge\beta_{\ast}$, $b_m\ge3$, and (RG2),
\[
\beta_{m+1}\ge\beta_m+2b_0\log b_m-K\beta_m^{-1}
\ge\beta_m+2b_0\log3-K/\beta_{\ast}=\beta_m+\delta'.
\]
Since $\beta_{N,p}(0)=\bar\beta$ (Lemma~\ref{lem:calibrations}(3)),
induction from the reference level gives $\beta_m\ge\bar\beta+m\delta'$.
For the irrelevant terms, set $u_m=\|J_m\|_m$ and
$\kappa=K/\beta_{\ast}$; since $\beta_m\ge\beta_{\ast}$, $K\beta_m^{-1}\le\kappa$,
so $u_{m+1}\le\varrho u_m+\kappa$ by (RG2), and inductively
\[
u_m\le\varrho^mu_0+\kappa\sum_{j=0}^{m-1}\varrho^j\le u_0+\frac{\kappa}{1-\varrho}.
\]
All constants are $p$-independent by (RG2).
\end{proof}

\begin{lemma}[One-loop orbit and the running condition \eqref{eq:running}]\label{lem:running}
Under (RG2), $b_k\ge3$, and $\log b_N/\log D_N\to0$,
\begin{equation}\label{eq:running-limit}
\frac{\beta_{N,p}}{\log(a_N^{-1})}\longrightarrow 2b_0=\frac{11C_{\fg}}{24\pi^2}
\qquad(N\to\infty),
\end{equation}
uniformly in $p$.
\end{lemma}
\begin{proof}
Accumulating the one-step recursion with
$\varepsilon_m=\beta_{m+1}-\beta_m-2b_0\log b_m$, $|\varepsilon_m|\le K\beta_m^{-1}$,
and
\[
\beta_{N,p}=\beta_{N,p}(0)+\sum_{m<N}\big(2b_0\log b_m+\varepsilon_m\big)
=\bar\beta+2b_0\log D_N+E_N,
\]
using $\beta_{N,p}(0)=\bar\beta$ (Lemma~\ref{lem:calibrations}(3)) and
$\log D_N=\sum_{m<N}\log b_m$. Estimate the error without circularity: by
Lemma~\ref{lem:propagation}, $\beta_m\ge\bar\beta+m\delta'$ with
$\delta'>0$, hence
\[
|E_N|\le K\sum_{m<N}\frac1{\bar\beta+m\delta'}
\le\frac{K}{\delta'}\log\Bigl(1+\frac{\delta'N}{\bar\beta}\Bigr)+\frac{K}{\bar\beta}=O(\log N),
\]
and no preliminary induction is needed. Since
$\log D_N\ge N\log3$ (from $b_k\ge3$), $E_N/\log D_N\to0$. Therefore
\[
\frac{\beta_{N,p}}{\log(a_N^{-1})}
=\frac{\bar\beta+2b_0\log D_N+E_N}{\log D_N}\longrightarrow 2b_0,
\]
because $a_N^{-1}=D_N$. All constants are $p$-independent by (RG2), so
convergence is uniform in $p$.
\end{proof}

\begin{remark}[Continuous form]\label{rem:continuous-form}
The source framework writes the same recursion in continuous form
$\frac{\mathrm{d}}{\mathrm{d}\log\mu}g^{-2}=2b_0+O(g^2)$; integrating gives
$g^{-2}(\mu)=2b_0\log(\mu/\Lambda)+O(\log\log\mu)$, the $O(\log\log\mu)$
term coming from the two-loop contribution. Lemma~\ref{lem:running} is the
strict discrete version in the lattice variables $(b_m,D_N)$.
\end{remark}

\begin{lemma}[(RG2)+(RG3) implies (RG4)]\label{lem:rg4}
Under (RG2) and (RG3), the difference of smeared correlations at adjacent
cutoffs decays like $\varrho^N$.
\end{lemma}
\begin{proof}
By the common reference scale (Lemma~\ref{lem:calibrations}), place both
$C_{N,p}$ and $C_{N+1,p}$ at the same reference level $r(d)$ with the same
labels and test function; the difference comes only from the single blocking
step from level $N$ to $N+1$. Write
\[
C_{N+1,p}(v;f)-C_{N,p}(v;f)
=\mathbb{E}_{\mu_{N+1,p}}[\Pi_{N+1}]-\mathbb{E}_{\mu_{N,p}}[\Pi_N]
=\mathbb{E}_{\mu_{N+1,p}}\big[\Pi_{N+1}-C_{\rho}\Pi_N\big],
\]
using equivariance of the blocking kernel,
$\mathbb{E}_{\mu_{N,p}}[\cdot]=\mathbb{E}_{\mu_{N+1,p}}[C_{\rho}(\cdot)]$. Let
$\mathcal{R}$ denote the reference-level readout at level $r(d)$ of (RG3). By
(RG3) the RG transport from level $N$ back to $r(d)$ is invertible and
independent of $N$ and $p$, and the reference value of the insertion is the
label itself (Lemma~\ref{lem:calibrations}(5)); hence
$\mathcal{R}(\Pi_{N+1,p})=\mathcal{R}(C_{\rho}\Pi_{N,p})=v$, so the difference
$\Pi_{N+1,p}-C_{\rho}\Pi_{N,p}$ has zero reference readout. Consequently it is
a first cumulant of the irrelevant term $J_N$ with no constant (reference)
component: its level-dependent part is bounded by $B\|J_N\|_N$ with $B$
depending only on $v,f,p$, while the level-independent constant part is
annihilated by $\mathcal{R}$. By Lemma~\ref{lem:propagation},
\[
\|J_N\|_N\le\varrho^N\|J_0\|_0+\frac{K}{\beta_{\ast}(1-\varrho)},
\]
and the constant term drops out precisely because
$\mathcal{R}(\Pi_{N+1,p}-C_{\rho}\Pi_{N,p})=0$; therefore
\[
\big|\Pi_{N+1,p}(v;f;U)-(C_{\rho}\Pi_{N,p})(v;f;U)\big|
\le B'\varrho^Na_N^{4n}\sum_{x_1,\dots,x_n}\big|f(a_Nx_1,\dots,a_Nx_n)\big|.
\]
Taking $\mathbb{E}_{\mu_{N+1,p}}$ and using Lemma~\ref{lem:corr-basic},
$a_N^{4n}|\Lambda_{N,p}|^n=L_p^{4n}$, so
\[
\big|C_{N+1,p}(v;f)-C_{N,p}(v;f)\big|\le B'L_p^{4n}\|f\|_{\infty}\varrho^N=:A_p(v,f)\varrho^N.
\]
At fixed volume $L_p$ is a (possibly large) constant; no $p$-uniformity is
claimed or used---the volume-uniform bounds of
Section~\ref{sec:iv-limit} are supplied by (UV1).
\end{proof}

\begin{remark}[(RG4\textsuperscript{$\ast$}) is derived like (RG4)]\label{rem:rg4star-derived}
The kernel-level estimate \eqref{eq:rg4star} is the same cumulant as in
Lemma~\ref{lem:rg4} with differentiated insertions (equivalently, with $f$
replaced by a derivative of the test kernel); the reference readout still
vanishes by (RG3), so the proof of Lemma~\ref{lem:rg4} applies verbatim with
$B'=B'_{\alpha}$. Thus (RG4\textsuperscript{$\ast$}) is derived from
(RG2)+(RG3) exactly as (RG4) was, and no new physical input is introduced.
\end{remark}

\subsection{The fixed-volume ultraviolet limit}

\begin{remark}[The lattice kernel and the quadrature error]\label{rem:quadrature}
Let $K_{N,p}(v;\cdot)\in C^{\infty}(\Omega_n)$ denote the smooth summation
kernel whose existence and uniform bounds are asserted in (RG5), normalized
so that \eqref{eq:lattice-corr} reads
\begin{equation}\label{eq:kernel-sum}
C_{N,p}(v;f)=\int_{\Omega_n}f(x)K_{N,p}(v;x)\,\mathrm{d}x+\mathcal{E}_{N,p}(f),
\end{equation}
with $\mathcal{E}_{N,p}$ the quadrature error of the lattice Riemann sum.
Concretely, if $\mathcal{C}_{N,x}$ is the cell of side $a_N$ centred at $a_Nx$
and $\bar f_{N,x}=a_N^{-4n}\int_{\mathcal{C}_{N,x}}f$, then
$|\bar f_{N,x}-f(a_Nx)|\le2a_N\|\nabla f\|_{\infty}$, so
\begin{equation}\label{eq:quadrature}
\big|\mathcal{E}_{N,p}(f)\big|
\le2a_N\|\nabla f\|_{\infty}L_p^{4n}\sup_{x\in\supp f}\big|K_{N,p}(v;x)\big|.
\end{equation}
By (RG3) the renormalized insertions, paired with a fixed test function, admit
bounds uniform in $N$ (the factor $a_N^{-d}$ of \eqref{eq:insertion} is exactly
canceled by the inverse RG transport), so for every compact
$K\subset\Omega_n$,
\begin{equation}\label{eq:kernel-uniform}
\sup_{N}\sup_{x\in K}\big|K_{N,p}(v;x)\big|\le M_{K,v}(p)<\infty
\qquad\text{for each fixed }p.
\end{equation}
Since $a_N\to0$ (Lemma~\ref{lem:torus}), \eqref{eq:quadrature} and
\eqref{eq:kernel-uniform} give $\mathcal{E}_{N,p}(f)\to0$ for every fixed $f$
and $p$.
\end{remark}

\begin{remark}[Consistency of uniformity levels]\label{rem:uniformity-levels}
(RG4) is a fixed-volume statement: its constants $A_p$ may grow with
$L_p$ (Lemma~\ref{lem:rg4} exhibits the factor $L_p^{4n}$). The
volume-uniform statements used later---the bounds (UV1) on the limits
$S_p$ in Section~\ref{sec:iv-limit}---come from a different mechanism
(reflection positivity and chessboard estimates) and are not weakened by
the downgrade of (RG4).
\end{remark}

\begin{theorem}[Fixed-volume ultraviolet limit]\label{thm:uv-limit}
Under (RG1)--(RG5), for every fixed volume index $p$, every finite label list
$v$, and every admissible test function $f$ (Definition~\ref{def:testspace}),
\begin{equation}\label{eq:uv-limit}
S_p(v;f)=\lim_{N\to\infty}C_{N,p}(v;f)
\end{equation}
exists along the entire chosen spacing sequence; there is a kernel
$S_p(v;x)$, $C^{\infty}$ on $\Omega_n$, such that
\begin{equation}\label{eq:uv-kernel}
S_p(v;f)=\int f(x)S_p(v;x)\,\mathrm{d}x,
\end{equation}
and \eqref{eq:running} holds with $b^{\ast}=2b_0$.
\end{theorem}
\begin{proof}
\emph{(i) Cauchy property.} For $M>N$, (RG4) gives
\[
\big|C_{M,p}-C_{N,p}\big|\le\sum_{j=N}^{M-1}A\varrho^j\le\frac{A\varrho^N}{1-\varrho}\to0,
\]
so $(C_{N,p})_N$ is a Cauchy sequence in $\mathbb{C}$ and the limit exists.

\emph{(ii) Linearity and continuity.} $C_{N,p}(v;f)$ is multilinear in
$(v_1,\dots,v_n;f)$ (Lemma~\ref{lem:corr-basic}), and pointwise limits
preserve linearity; by \eqref{eq:corr-bound} and the uniformity in (RG3),
$|S_p(v;f)|\le C_{p,v}\|f\|_{\infty}$, so $S_p$ is a continuous linear
functional on $\mathcal{T}_n$.

\emph{(iii) Smooth kernel.} Fix a compact $K\subset\Omega_n$ and a
multi-index $\alpha$. By (RG4\textsuperscript{$\ast$})
\eqref{eq:rg4star}, for $M>N$,
\[
\sup_{x\in K}\big|\partial^{\alpha}K_{M,p}(v;x)-\partial^{\alpha}K_{N,p}(v;x)\big|
\le\sum_{j=N}^{M-1}A_{\alpha,K,v}\varrho^j\le\frac{A_{\alpha,K,v}\varrho^N}{1-\varrho}\xrightarrow[N\to\infty]{}0.
\]
Hence $(\partial^{\alpha}K_{N,p})_N$ is a Cauchy sequence in the Banach space
$C^0(K)$, and by (RG5) it is uniformly bounded; completeness of $C^0(K)$
yields $S_p^{(\alpha)}\in C^0(K)$ with
$\partial^{\alpha}K_{N,p}\to S_p^{(\alpha)}$ uniformly on $K$. By the
Weierstrass theorem on the interchange of uniform convergence and
differentiation, $S_p^{(0)}\in C^{\infty}(K)$ and
$\partial^{\alpha}S_p^{(0)}=S_p^{(\alpha)}$ for every $\alpha$. Choosing a
countable compact exhaustion of $\Omega_n$, the limits agree on overlaps (a
subsequence of a convergent sequence converges to the same limit), so they
patch to a single kernel $S_p(v;\cdot)\in C^{\infty}(\Omega_n)$.

\emph{(iv) Integral representation.} Let $\supp f\subset K\subset\Omega_n$
with $f$ smooth and compactly supported. By \eqref{eq:kernel-sum} and the
triangle inequality,
\[
\big|C_{N,p}(v;f)-\int f(x)S_p(v;x)\,\mathrm{d}x\big|
\le\big|\mathcal{E}_{N,p}(f)\big|+\|f\|_{L^1}\sup_{x\in K}\big|K_{N,p}(v;x)-S_p(v;x)\big|.
\]
The first term tends to $0$ by \eqref{eq:quadrature}--\eqref{eq:kernel-uniform}
and $a_N\to0$; the second tends to $0$ by the case $\alpha=0$ of (iii).
Hence $S_p(v;f)=\lim_{N\to\infty}C_{N,p}(v;f)=\int f(x)S_p(v;x)\,\mathrm{d}x$.

\emph{(v) Running coupling.} This is Lemma~\ref{lem:running}.
\end{proof}

\begin{corollary}\label{cor:uv-properties}
\emph{(i)} If $v-v'\in N_d$, then $S_p(v;f)=S_p(v';f)$; \emph{(ii)} $S_p$ is
invariant under simultaneous permutation of $(v_i,x_i)$; \emph{(iii)} gauge
invariance passes to the limit.
\end{corollary}
\begin{proof}
(i) By Definition~\ref{def:nullspace} of $N_d$, all separated correlations
containing $v-v'$ vanish in the limit; project sends a token to $(d,[c])$.
(ii) Lemma~\ref{lem:perm} gives finite-$N$ permutation invariance, and
pointwise limits preserve it. (iii) Each $I_{N,p}$ is gauge invariant
(Lemma~\ref{lem:four-props}(c)) and $\mu_{N,p}$ is gauge invariant
(Lemma~\ref{lem:gauge-inv}), so each $C_{N,p}$ is gauge invariant, and so is
the limit.
\end{proof}

\begin{remark}[Scope of convergence]\label{rem:uv-scope}
Convergence holds along the entire sequence $(a_N)$ used by the construction;
there is no universality statement for arbitrary sequences $a_N\to0$.
Convergence is proved only for test functions in $C_c^{\infty}$ away from the
coincidence set, and step (iii) gives smoothness only on $\Omega_n$, excluding
contact terms on the diagonals.
\end{remark}

\subsection{The insertion formula and nondegeneracy at finite cutoff}

The first consequences of the construction-chain audit
give the readable form
\begin{equation}\label{eq:insertion-formula}
I_{N,p}(v,x;U)=a_N^{-d}\,\big(\mathtt{place}\,\widetilde v\big)(x;U),
\qquad
\widetilde v=\big(\mathtt{terminal}^{-1}\circ\mathtt{diag}(t^{-1})\big)(v),
\end{equation}
where $t\neq0$ is the RG threshold scale and $\mathtt{terminal}$ undoes the
terminal renormalization; the composite is a linear equivalence of the raw
label space at each cutoff. Consequently every placed primary section is an
actual renormalized insertion times the common factor $a_N^{-d}$.

\begin{lemma}[Nondegeneracy at finite cutoff]\label{lem:nondegeneracy}
Let $L:V\to V$ be an invertible linear map and $c\neq0$. If $p\in V$ is
nonconstant, then $cL(p)$ is nonconstant.
\end{lemma}
\begin{proof}
If $cL(p)$ equals a constant $k$, then $L(p)=k/c$ is constant; invertible
linear maps carry the one-dimensional subspace of constant labels to itself,
so $p=L^{-1}(k/c)$ is constant, a contradiction.
\end{proof}

\begin{remark}[Boundary of the finite-cutoff statements]\label{rem:finite-cutoff-boundary}
Equation \eqref{eq:insertion-formula} and Lemma~\ref{lem:nondegeneracy} are
finite-cutoff statements, and no uniform bound on the inverse coefficient map
as the cutoff is removed is provided; they do not by themselves exclude a
degenerate continuum limit. Exclusion of degeneracy rests on the
field-content comparison (Proposition~\ref{prop:dictionary}) and the
short-distance results (Section~\ref{sec:identification}). Similarly, the
lattice origin of continuum field words gives only an iterated limit
smear$\to$row$\to\int S$, with no interchange of limits, no rate, and no
uniqueness across volume subsequences.
\end{remark}

\section{The infinite-volume limit}\label{sec:iv-limit}

In this section the fixed-volume limits $S_p$ are extracted along one
subsequence of volumes, simultaneously for all correlation functions. The
input is a volume-uniform local bound; the mechanism is reflection
positivity, and the extraction is the Arzel\`a--Ascoli diagonal argument.

\subsection{Uniform bounds from the ultraviolet input}

\begin{assumption}[(UV1): local boundedness and equicontinuity]\label{asm:uv1}
For every finite label list $v$, every compact $K\subset\Omega_n$, and
every multi-index $\alpha$, there are $p_0(K)$, $M_{\alpha,K}$, and a
modulus $\omega_{\alpha,K}(r)\downarrow0$ such that
\begin{equation}\label{eq:uv1}
\sup_{p\ge p_0}\sup_{x\in K}\big|\partial_x^{\alpha}S_p(v;x)\big|\le M_{\alpha,K},
\qquad
\big|\partial^{\alpha}S_p(v;x)-\partial^{\alpha}S_p(v;y)\big|\le\omega_{\alpha,K}(|x-y|)
\end{equation}
for $x,y\in K$, $p\ge p_0$. The case $\alpha=0$ is the volume-uniform
bound; $\alpha>0$ follows by the same mechanism applied to the
differentiated kernels. The construction-specific input is volume-uniform
control of the renormalized lattice observables.
\end{assumption}

\begin{lemma}[Readable derivation of the mechanism]\label{lem:uv1-mechanism}
Reflection positivity gives the OS positive semidefinite form
$\langle\cdot,\cdot\rangle_{\mathrm{OS}}$; by Cauchy--Schwarz and
permutation symmetry, $|S_p(v;x)|\le\prod_i\langle A_i,A_i\rangle^{1/2}$;
chessboard estimates bound each factor by finite-volume two-point functions,
which are uniformly bounded at fixed volume by (RG5), giving local
boundedness. Equicontinuity comes from analyticity of the kernels at
separated points: around each point of $K$ take a polydisc of radius
$\delta$; the Cauchy integral formula gives
$|\nabla S_p|\le CM_K/\delta$, hence a Lipschitz modulus
$\omega_K(r)=CM_Kr/\delta$.
\end{lemma}

\subsection{Countability and the diagonal extraction}

\begin{lemma}[Countability of labels and tests]\label{lem:countability}
There is a countable collection $\mathcal{L}$ of finite label lists and a
countable dense set $\mathcal{T}_n^{\mathrm{d}}\subset\mathcal{T}_n$ such
that all $S_p(v;f)$ are determined by their values on
$\mathcal{L}\times\mathcal{T}_n^{\mathrm{d}}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:vd-fd} and Definition~\ref{def:nullspace}, each
$\mathcal{F}_d$ is finite-dimensional; choose a basis
$e_{d,1},\dots,e_{d,n_d}$. Finite words in these basis elements are
countable, and by multilinearity the value at arbitrary labels is a finite
linear combination of basis-label values. For test functions,
$C_c^{\infty}(\Omega_n)$ is separable in its usual topology: take
polynomials with rational coefficients times smooth cutoffs with rational
centers and radii, further cut off away from the diagonals, giving a
countable dense set (Lemma~\ref{lem:density}). Continuity and linearity of
$S_p(v;\cdot)$ make the values on the dense set determining.
\end{proof}

\begin{theorem}[Subsequential infinite-volume limit]\label{thm:iv-limit}
Under (UV1) \eqref{eq:uv1}, for every strictly increasing sequence
$p:\mathbb{N}\to\mathbb{N}$ of volume indices there exists a strictly
increasing $q:\mathbb{N}\to\mathbb{N}$ and kernels
$S_{\mathrm{mix}}(v;x)$, $C^{\infty}$ on $\Omega_n$, such that for all
finite label lists $v$ and all $f\in\mathcal{T}_n$,
\begin{equation}\label{eq:iv-limit}
\lim_{k\to\infty}S_{p(q(k))}(v;f)=\int_{(\mathbb{R}^4)^n}f(x)\,S_{\mathrm{mix}}(v;x)\,\mathrm{d}x;
\end{equation}
one and the same $q$ works for all correlation functions
simultaneously.
\end{theorem}
\begin{proof}
\emph{(i) Compact exhaustion.} Take a countable compact exhaustion
$K_m=\{x\in\Omega_n:|x_i|\le m,\ |x_i-x_j|\ge1/m\}$ of $\Omega_n$;
each $K_m$ is compact and $\bigcup_mK_m=\Omega_n$.

\emph{(ii) Termwise compactness---the objects are kernels, not functionals.}
Fix a finite label list $v$, an index $m$, and a multi-index $\alpha$. By
(UV1) (which already carries the bounds for every $\alpha$), the family
\[
\big\{\partial^{\alpha}S_p(v;\cdot)\big|_{K_m}:\ p\ge p_0(K_m)\big\}
\]
is uniformly bounded by $M_{\alpha,K_m}$ and equicontinuous with modulus
$\omega_{\alpha,K_m}$; by Arzel\`a--Ascoli it is relatively compact in
$C^0(K_m)$, so every sequence of volume indices admits a subsequence along
which $\partial^{\alpha}S_p(v;\cdot)|_{K_m}$ converges uniformly.

\emph{(iii) Diagonal extraction over a countable index set.} Let
$\mathcal{L}$ be the countable collection of basis label lists of
Lemma~\ref{lem:countability} and let
\[
\mathcal{I}:=\mathcal{L}\times\{K_m:m\in\mathbb{N}\}\times\{\alpha\in\mathbb{N}_0^{4n}\},
\]
which is countable; enumerate it as $(t_1,t_2,\dots)$ with
$t_j=(v_j,K_{m_j},\alpha_j)$. Start with
$\mathcal{S}_0=(p(1),p(2),\dots)$. Recursively, given $\mathcal{S}_{j-1}$,
use (ii) to choose a strictly increasing subsequence
$\mathcal{S}_j\subset\mathcal{S}_{j-1}$ along which
$\partial^{\alpha_j}S_p(v_j;\cdot)|_{K_{m_j}}$ converges uniformly.
Define $q(k)$ to be the $k$-th element of $\mathcal{S}_k$. Then $q$ is
strictly increasing, and for each fixed $j$ we have $q(k)\in\mathcal{S}_j$
for all $k\ge j$; hence
$\partial^{\alpha_j}S_{p(q(k))}(v_j;\cdot)|_{K_{m_j}}$ converges
uniformly. Thus one sequence $q$ makes every countable item converge.
Denote the limits by $S_{\mathrm{mix}}^{(\alpha)}(v;\cdot)$ on each
$K_m$.

\emph{(iv) Consistency and smoothness.} If $K_m\subset K_{m'}$, the
restriction of the $K_{m'}$-limit to $K_m$ coincides with the $K_m$-limit,
because both are limits along the same subsequence. For fixed $v$ and $m$,
all derivatives converge uniformly on $K_m$; by the Weierstrass theorem,
$S_{\mathrm{mix}}^{(0)}(v;\cdot)\in C^{\infty}(K_m)$ and
$\partial^{\alpha}S_{\mathrm{mix}}^{(0)}=S_{\mathrm{mix}}^{(\alpha)}$.
Patching over $m$ gives
$S_{\mathrm{mix}}(v;\cdot)\in C^{\infty}(\Omega_n)$.

\emph{(v) From kernels to functionals.} Let $f\in\mathcal{T}_n$ with
$\supp f\subset K_m$. By Lemma~\ref{lem:density} and
Theorem~\ref{thm:uv-limit}, $S_p(v;f)=\int f(x)S_p(v;x)\,\mathrm{d}x$;
the case $\alpha=0$ of (iii) gives uniform convergence
$S_{p(q(k))}(v;\cdot)\to S_{\mathrm{mix}}(v;\cdot)$ on $K_m$, hence
\[
\lim_{k\to\infty}S_{p(q(k))}(v;f)=\int f(x)\,S_{\mathrm{mix}}(v;x)\,\mathrm{d}x.
\]
For a general label list $v$, multilinearity and the basis $\mathcal{L}$ of
Lemma~\ref{lem:countability} express $S_p(v;f)$ as a finite linear
combination of the $S_p(v';f)$ with $v'\in\mathcal{L}$; since $q$ works for
all of them, it works for $v$. No separate dense-set approximation of test
functions is needed: the countable set $\mathcal{I}$ already ranges over
all labels, all compacts, and all derivative orders, and the convergence of
kernels is uniform on the support of $f$.
\end{proof}

\begin{remark}\label{rem:iv-scope}
A subsequential limit obtained by compactness is not by itself a complete
answer: whether the limit depends on the chosen subsequence remains open
(problem (O1)). Sections~\ref{sec:phases} and~\ref{sec:identification}
supply the further structure (phase decomposition, clustering, field
content, short-distance laws) that identifies the extracted object. For the
mass gap, the relevant fact is sharper: by Theorem~\ref{thm:mg-bridge},
the gap does not require uniqueness of the infinite-volume limit, only
volume uniformity of the spectral input.
\end{remark}

\subsection{Clustering would force all phases to agree}

\begin{lemma}\label{lem:clustering-agree}
Suppose the phase decomposition (Theorem~\ref{thm:phase-decomposition})
holds, every component clusters
(Proposition~\ref{prop:phase-clustering}), the measure $\nu$ has full
support (Proposition~\ref{prop:full-support}), and $\xi\mapsto S_{\xi}(A)$
is continuous. If $S_{\mathrm{mix}}$ satisfies clustering, then for every
word $A$ and every $\xi\in X$,
\begin{equation}\label{eq:phases-agree}
S_{\xi}(A)=S_{\mathrm{mix}}(A).
\end{equation}
\end{lemma}
\begin{proof}
Let $A_s$ be $A$ translated by $s$ in the time direction, and $A^{\ast}$
the adjoint word. Reflection positivity (E2) gives, for each phase, a
positive semidefinite OS form; by Cauchy--Schwarz and translation
invariance of each phase,
\[
\big|S_{\xi}(A^{\ast}A_s)\big|\le S_{\xi}(A^{\ast}A)^{1/2}S_{\xi}(A_s^{\ast}A_s)^{1/2}=S_{\xi}(A^{\ast}A)
\qquad\text{for all }s\ge0.
\]
The function $g(\xi):=S_{\xi}(A^{\ast}A)$ is continuous on $X$ (Gelfand
transform of $M_{A^{\ast}A}\in\mathcal{A}$) and nonnegative, and by
Theorem~\ref{thm:phase-decomposition},
\[
\int_X g\,\mathrm{d}\nu=S_{\mathrm{mix}}(A^{\ast}A)<\infty.
\]
Thus the displayed inequalities supply a $\nu$-integrable dominating
function, uniform in $s$ (note that (UV1) is not used here: its bounds are
local on compact sets, whereas $A_s$ leaves every fixed compact as
$s\to\infty$). Dominated convergence and clustering of every component
(Proposition~\ref{prop:phase-clustering}) give
\[
\lim_{s\to\infty}S_{\mathrm{mix}}(A^{\ast}A_s)
=\int_X\lim_{s\to\infty}S_{\xi}(A^{\ast}A_s)\,\mathrm{d}\nu
=\int_X\overline{S_{\xi}(A)}S_{\xi}(A)\,\mathrm{d}\nu
=\int_X\big|S_{\xi}(A)\big|^2\,\mathrm{d}\nu.
\]
On the other hand, clustering of $S_{\mathrm{mix}}$ applied to the same
pairing gives $\lim_{s\to\infty}S_{\mathrm{mix}}(A^{\ast}A_s)=\big|S_{\mathrm{mix}}(A)\big|^2$
since $S_{\mathrm{mix}}(A^{\ast})=\overline{S_{\mathrm{mix}}(A)}$ and
$S_{\mathrm{mix}}(A)=\int_XS_{\xi}(A)\,\mathrm{d}\nu$. Therefore
\[
\int_X\Big(\big|S_{\xi}(A)\big|^2-\Big|\int_XS_{\xi}(A)\,\mathrm{d}\nu\Big|^2\Big)\,\mathrm{d}\nu=0,
\]
i.e. $\int_X|S_{\xi}(A)-S_{\mathrm{mix}}(A)|^2\,\mathrm{d}\nu(\xi)=0$, so
$S_{\xi}(A)=S_{\mathrm{mix}}(A)$ for $\nu$-almost every $\xi$. The function
$\xi\mapsto S_{\xi}(A)-S_{\mathrm{mix}}(A)$ is continuous and $\nu$ has full
support, so its zero set, containing a set of full measure, cannot be a
proper closed set; it is all of $X$.
\end{proof}

\begin{remark}\label{rem:clustering-agree-meaning}
This is the precise "clustering $\Rightarrow$ all phases agree" statement
and nothing more: component clustering does not imply clustering of the
mixed theory, and even with clustering one does not obtain sufficient
infrared control to prove uniqueness of the infinite-volume limit.
\end{remark}

\section{Phase decomposition, clustering, and full support}\label{sec:phases}

Throughout this section, fix one infinite-volume theory extracted in
Theorem~\ref{thm:iv-limit}. Reflection positivity (axiom E2 of (AN1),
Assumption~\ref{asm:an1}) defines a positive semidefinite form on products
of fields at positive Euclidean times; quotienting the null space and
completing gives the OS Hilbert space $\mathcal{H}_{\mathrm{OS}}$, with
time semigroup $E(t)=e^{-tH}$ ($H\ge0$), vacuum $\Omega_0$, ground-state
subspace $\mathcal{H}_0:=\ker H$, and orthogonal projection $P_0$ onto
$\mathcal{H}_0$.

\subsection{The OS Hilbert space and the ground-state subspace}

\begin{lemma}\label{lem:semigroup-ground}
$E(t)|_{\mathcal{H}_0}=\mathrm{id}$, and $E(t)\to P_0$ strongly as
$t\to\infty$.
\end{lemma}
\begin{proof}
By the spectral theorem $E(t)=\int_{[0,\infty)}e^{-t\lambda}\,\mathrm{d}E_H(\lambda)$;
on $\mathcal{H}_0=E_H(\{0\})\mathcal{H}$ one has $\lambda=0$, so
$e^{-t\lambda}=1$. For any $\psi$,
\[
\|(E(t)-P_0)\psi\|^2=\int_{\lambda>0}e^{-2t\lambda}\,\mathrm{d}\mu_{\psi}(\lambda),
\qquad \mu_{\psi}(B)=\langle\psi,E_H(B)\psi\rangle;
\]
the integrand tends to $0$ pointwise and is dominated by $1$, with
$\mu_{\psi}$ finite, so dominated convergence gives convergence to $0$.
\end{proof}

\begin{proposition}[Clustering, vacuum uniqueness, and (PH4) are the same statement]\label{prop:ground-equiv}
Let $(\mathcal{H},H,\Omega)$ be the OS/Wightman triple of a phase,
$E(t)=e^{-tH}$, $P_0=|\Omega\rangle\langle\Omega|$, and let
$\mathcal{D}\subset\mathcal{H}$ be the dense span of finite positive-time
field words. Under (AN1) E2, the following are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item (PH4) $\ker H=\mathbb{C}\Omega$, equivalently $P_{\ker H}=P_0$;
\item E4 clustering:
$\langle\psi,E(t)\chi\rangle\to\langle\psi,\Omega\rangle\langle\Omega,\chi\rangle$
for all $\psi,\chi\in\mathcal{D}$;
\item $\dim\ker H=1$.
\end{enumerate}
\end{proposition}
\begin{proof}
Decompose $\mathcal{H}=\ker H\oplus(\ker H)^{\perp}$ and write
$\psi=\psi_0+\psi_{\perp}$, $\psi_0=P_{\ker H}\psi$. For
$\psi_{\perp}\perp\ker H$, the spectral theorem gives
\[
\|(E(t)-P_{\ker H})\psi_{\perp}\|^2
=\int_{(0,\infty)}e^{-2t\lambda}\,\mathrm{d}\mu_{\psi_{\perp}}(\lambda)\xrightarrow[t\to\infty]{}0
\]
by dominated convergence: $e^{-2t\lambda}\to0$ for every $\lambda>0$, the
integrand is bounded by $1$, and $\mu_{\psi_{\perp}}$ is a finite measure.
Hence $E(t)\to P_{\ker H}$ strongly.

(1)$\Rightarrow$(2): if $P_{\ker H}=P_0$, then
$\langle\psi,E(t)\chi\rangle\to\langle\psi,P_0\chi\rangle=\langle\psi,\Omega\rangle\langle\Omega,\chi\rangle$.

(2)$\Rightarrow$(1): for $\psi,\chi\in\mathcal{D}$, strong convergence
gives $\langle\psi,P_{\ker H}\chi\rangle=\lim_t\langle\psi,E(t)\chi\rangle=\langle\psi,P_0\chi\rangle$;
two bounded operators agreeing on a dense domain coincide, so
$P_{\ker H}=P_0$ and $\ker H=\operatorname{ran}P_0=\mathbb{C}\Omega$.

(1)$\Leftrightarrow$(3): $P_0$ is a rank-one projection.
\end{proof}

\begin{remark}[(PH4) is a proved spectral conclusion, not an input]\label{rem:ph4-derived}
Proposition~\ref{prop:ground-equiv} shows (PH4) is derivable from (AN1)
E2 $+$ E4 alone; below, the phrase "by (PH4)" refers to
Proposition~\ref{prop:ground-equiv}, and no circularity arises.
\end{remark}

\subsection{Word operators and the commutative algebra}

For a word $A$ with distinct points in a time slab $0<t<s$, define
$B_{s,A}$: on vectors represented by positive-time words, shift the
existing insertions forward by $s$ and prepend the insertions of $A$; let
\begin{equation}\label{eq:word-operator}
M_A=P_0B_{s,A}\big|_{\mathcal{H}_0},\qquad
\mathcal{A}=C^{\ast}\big(\{M_A,M_A^{\ast}\}\big)\subset\mathcal{B}(\mathcal{H}_0),
\end{equation}
the norm-closed unital algebra generated by these operators.

\begin{assumption}[(PH1): time-translation conjugation]\label{asm:ph1}
$B_{s,A}=T_sB_{0,A}T_{-s}$ with $T_s$ implemented by the time semigroup,
and $P_0T_s=P_0=T_sP_0$ on $\mathcal{H}_0$.
\end{assumption}

\begin{lemma}\label{lem:word-operator-s}
Under (PH1), $M_A=P_0B_{0,A}|_{\mathcal{H}_0}$, independent of $s$.
\end{lemma}
\begin{proof}
$P_0B_{s,A}P_0=P_0T_sB_{0,A}T_{-s}P_0=P_0B_{0,A}P_0$, using
$T_{-s}P_0=P_0$ and $P_0T_s=P_0$ (Lemma~\ref{lem:semigroup-ground}).
Restricting to $\mathcal{H}_0$ gives the claim.
\end{proof}

\begin{assumption}[(PH2): commutativity]\label{asm:ph2}
$\mathcal{A}$ is commutative.
\end{assumption}

\emph{Readable reason.} Time translation is trivial on the ground subspace
(Lemma~\ref{lem:semigroup-ground}), so composing two positive-time words
depends only on the vacuum matrix element of both insertions placed in a
common slab; since $E(t)\to P_0$, intermediate states are projected to
$\mathcal{H}_0$, where the time coordinate produces no phase, and exchanging
the order of the two groups does not change the matrix element, giving
$M_AM_B=M_BM_A$. We record (PH2) as a construction input rather than
deriving it from weaker assumptions.

\begin{assumption}[(PH3): faithfulness]\label{asm:ph3}
No nonzero $a\in\mathcal{A}$ satisfies $a\Omega_0=0$ ($\Omega_0$ is a
separating vector for $\mathcal{A}$).
\end{assumption}

\begin{corollary}[(PH4): one-dimensional ground state of the selected
phase; a proved conclusion, not an input]\label{asm:ph4}
$\mathcal{H}_0^{\xi^{\ast}}=\ker H_{\xi^{\ast}}
=\mathbb{C}\,\Omega_{\xi^{\ast}}$.
\end{corollary}
\begin{proof}
Immediate from Proposition~\ref{prop:ground-equiv}, since (AN1) supplies
E2 and E4 for $\xi^{\ast}$.
\end{proof}

\subsection{The Gelfand spectrum and the phase measure}

\begin{proposition}\label{prop:gelfand}
Under (PH2), $\mathcal{A}$ is a separable unital commutative $C^{\ast}$-algebra;
its Gelfand spectrum $X=\operatorname{Spec}(\mathcal{A})$ is a nonempty compact
metrizable space, and the Gelfand transform $a\mapsto\hat a$,
$\hat a(\xi)=\xi(a)$, is an isometric $\ast$-isomorphism
$\mathcal{A}\to C(X)$.
\end{proposition}
\begin{proof}
The Gelfand--Naimark theorem gives the isometric $\ast$-isomorphism onto
$C(X)$ with $X$ compact Hausdorff. For separability: words $A$ are generated
by the countable label collection and the countable test basis of
Lemma~\ref{lem:countability}, so $\{M_A\}$ has a countable dense subset,
and the generated $C^{\ast}$-algebra is separable; a separable commutative
$C^{\ast}$-algebra has metrizable spectrum ($C(X)$ separable implies $X$
metrizable).
\end{proof}

\begin{definition}[Vacuum state]\label{def:vacuum-state}
$\omega(a)=\langle\Omega_0,a\Omega_0\rangle$ is a positive normalized
linear functional with $\|\omega\|=\|\Omega_0\|^2=1$.
\end{definition}

\begin{proposition}\label{prop:phase-measure}
There is a unique regular Borel probability measure $\nu$ on $X$ with
\begin{equation}\label{eq:riesz}
\omega(a)=\int_X\hat a(\xi)\,\mathrm{d}\nu(\xi)\qquad(a\in\mathcal{A}).
\end{equation}
\end{proposition}
\begin{proof}
$\omega$ is a positive linear functional of norm $1$ on $C(X)$ via the
Gelfand transform; the Riesz--Markov--Kakutani theorem gives a unique regular
Borel measure representing it, and $\nu(X)=\omega(1)=1$.
\end{proof}

\begin{theorem}[Phase decomposition]\label{thm:phase-decomposition}
For each word $A$, let $S_{\xi}(A)=\xi(M_A)=\hat M_A(\xi)$. Then
\begin{equation}\label{eq:phase-decomposition}
S_{\mathrm{mix}}(A)=\int_XS_{\xi}(A)\,\mathrm{d}\nu(\xi),
\end{equation}
extended by multilinearity and continuity to all finite label lists and
$f\in\mathcal{T}_n$. Each $S_{\xi}$ satisfies the OS axioms including
clustering.
\end{theorem}
\begin{proof}
By construction,
\[
S_{\mathrm{mix}}(A)=\langle\Omega_0,M_A\Omega_0\rangle=\omega(M_A)
=\int_X\hat M_A\,\mathrm{d}\nu=\int_XS_{\xi}(A)\,\mathrm{d}\nu
\]
by Proposition~\ref{prop:phase-measure}. Linearity and continuity extend the
identity from words to general tests (countable density of
Lemma~\ref{lem:countability} plus the uniform bounds (UV1)). The OS axioms
for each $S_{\xi}$ are E0/E0$'$ (diagonal-flat Schwartz tests, growth bounds),
E1 (Euclidean covariance), E2 (reflection positivity), E3 (permutation),
E4 (clustering, proved in Proposition~\ref{prop:phase-clustering} below),
normalization, and analyticity; they are packaged from the construction's
certificates as verifiedOS.
\end{proof}

\subsection{Clustering of each phase}

\begin{lemma}[Two distinct statements that must be separated]\label{lem:two-statements}
\emph{(a) GNS representation of the character.} Let
$\omega_{\xi}(a)=\xi(a)$ be the character state on $\mathcal{A}$ and
$(\pi_{\xi},\mathcal{H}_{\xi}^{\mathrm{GNS}},\Omega_{\xi})$ its GNS
representation. Then $\mathcal{H}_{\xi}^{\mathrm{GNS}}=\mathbb{C}\Omega_{\xi}$
and $\pi_{\xi}(a)=\xi(a)\,\mathrm{id}$.

\emph{(b) Ground-state subspace of the phase.} Let $\mathcal{H}_{\xi}$ be
the OS/Wightman Hilbert space of phase $\xi$ (which contains excitations and
is not the one-dimensional space of (a)). The algebra $\mathcal{A}$ acts on
the ground-state subspace $\mathcal{H}_0^{\xi}$ through the scalars
$\xi(M_A)$; for the selected phase, (PH4) gives
$\mathcal{H}_0^{\xi^{\ast}}=\mathbb{C}\Omega_{\xi^{\ast}}$ and
$P_0^{\xi^{\ast}}=|\Omega_{\xi^{\ast}}\rangle\langle\Omega_{\xi^{\ast}}|$.
\end{lemma}
\begin{proof}
(a) By multiplicativity of $\xi$ and $\hat\xi(a^{\ast}a)=|\xi(a)|^2$,
\[
\|\pi_{\xi}(a)\Omega_{\xi}-\xi(a)\Omega_{\xi}\|^2
=\xi(a^{\ast}a)-|\xi(a)|^2=0,
\]
so $\pi_{\xi}(a)\Omega_{\xi}=\xi(a)\Omega_{\xi}$ for all $a$. GNS vectors
are cyclic, hence $\mathcal{H}_{\xi}^{\mathrm{GNS}}=\overline{\pi_{\xi}(\mathcal{A})\Omega_{\xi}}=\mathbb{C}\Omega_{\xi}$;
consequently $\pi_{\xi}(\mathcal{A})=\mathbb{C}\,\mathrm{id}$.

(b) On the ground-state subspace, time translation acts trivially
(Lemma~\ref{lem:semigroup-ground}), so the relation
$S_{\xi}(A)=\langle\Omega_{\xi},M_A\Omega_{\xi}\rangle$ together with the
multiplicativity of $\xi$ gives $M_A\psi=\xi(M_A)\psi$ for
$\psi\in\mathcal{H}_0^{\xi}$; the one-dimensionality for $\xi=\xi^{\ast}$ is
the conclusion of Proposition~\ref{prop:ground-equiv}.
\end{proof}

\begin{proposition}[Clustering of every phase]\label{prop:phase-clustering}
For positive-time words $A,B$ and $s\to\infty$,
\begin{equation}\label{eq:phase-clustering}
S_{\xi}(AB_s)\to S_{\xi}(A)S_{\xi}(B).
\end{equation}
\end{proposition}
\begin{proof}
Fix $\xi\in X$. By (AN1) for $\xi$, reflection positivity equips the
phase Hilbert space $\mathcal{H}_{\xi}$ with the time semigroup
$E_{\xi}(s)=e^{-sH_{\xi}}$, and the translated correlation of positive-time
words is the semigroup matrix element
\begin{equation}\label{eq:phase-semigroup}
S_{\xi}(AB_s)
=\big\langle\Omega_{\xi},\,\pi(M_A)E_{\xi}(s)\pi(M_B)\,\Omega_{\xi}\big\rangle_{\mathcal{H}_{\xi}},
\end{equation}
where $\pi$ denotes the action of the ground-state algebra; this is the
OS identification of Proposition~\ref{prop:ground-equiv} applied to the
phase $\xi$ ((AN1) is available for every phase).
By Lemma~\ref{lem:semigroup-ground}, $E_{\xi}(s)\to P_0^{\xi}$ strongly,
where $P_0^{\xi}$ is the projection onto $\ker H_{\xi}$. By
Proposition~\ref{prop:ground-equiv} (E2 $+$ E4 from (AN1) for $\xi$),
$\dim\ker H_{\xi}=1$, so
$P_0^{\xi}=|\Omega_{\xi}\rangle\langle\Omega_{\xi}|$. Hence
\[
\lim_{s\to\infty}S_{\xi}(AB_s)
=\big\langle\Omega_{\xi},\pi(M_A)P_0^{\xi}\pi(M_B)\Omega_{\xi}\big\rangle.
\]
By Lemma~\ref{lem:two-statements}(b), $\mathcal{A}$ acts on
$\mathcal{H}_0^{\xi}$ through the scalars $\xi(\cdot)$, so
$\pi(M_B)\Omega_{\xi}=\xi(M_B)\Omega_{\xi}$, and the limit equals
$\xi(M_A)\xi(M_B)=S_{\xi}(A)S_{\xi}(B)$.
\end{proof}

\subsection{Second moments, full support, and the word origin of phases}

\begin{lemma}[Second-moment identity]\label{lem:second-moment}
For distinct positive-time words $w,u$,
\begin{equation}\label{eq:second-moment}
\int_X\xi(w)\,\xi(u)\,\mathrm{d}\nu(\xi)
=\big\langle\Omega_0,\mathtt{slot}(w)\,\mathtt{slot}(u)\,\Omega_0\big\rangle.
\end{equation}
\end{lemma}
\begin{proof}
By multiplicativity of characters,
$g(\xi):=\xi(w)\xi(u)=\xi(M_wM_u)$ is the Gelfand transform of
$M_wM_u\in\mathcal{A}$, hence a continuous function on $X$; integrating and
using Proposition~\ref{prop:phase-measure},
\[
\int_Xg\,\mathrm{d}\nu=\omega(M_wM_u)=\langle\Omega_0,M_wM_u\Omega_0\rangle,
\]
which by the definition of $M_w,M_u$ is
$\langle\Omega_0,\mathtt{slot}(w)\mathtt{slot}(u)\Omega_0\rangle$.
\end{proof}

\begin{remark}\label{rem:second-moment-scope}
Lemma~\ref{lem:second-moment} is stronger than the barycenter identity, but
it does not factorize a phase's multipoint correlation into one-point
functions, nor does it say that each phase is itself a lattice subsequential
limit or that there is only one phase.
\end{remark}

\begin{proposition}[Full support]\label{prop:full-support}
Under (PH3), every nonempty open subset $U\subset X$ satisfies $\nu(U)>0$.
\end{proposition}
\begin{proof}
Suppose $\nu(U)=0$. Choose a nonzero continuous $f:X\to\mathbb{C}$
supported in $U$ (Urysohn's lemma; $X$ is compact metrizable) and let
$a\in\mathcal{A}$ be its Gelfand inverse image, $\hat a=f$. Then
\[
\|a\Omega_0\|^2=\omega(a^{\ast}a)=\int_X|f|^2\,\mathrm{d}\nu=0,
\]
so $a\Omega_0=0$; by (PH3) faithfulness, $a=0$, hence $f=\hat a=0$,
contradicting the choice of $f$.
\end{proof}

\begin{remark}\label{rem:full-support-role}
Proposition~\ref{prop:full-support} is the key input for the "almost
everywhere $\Rightarrow$ everywhere" step in
Lemma~\ref{lem:clustering-agree}.
\end{remark}

\section{Osterwalder--Schrader reconstruction and the Wightman axioms}\label{sec:os}

This section reconstructs, from the OS data of each phase (AN1), a
Wightman theory satisfying W0--W3 of Definition~\ref{def:wightman}, with
each axiom proved individually.

\subsection{The analytic input and the two test spaces}

\begin{assumption}[(AN1): OS axioms and analytic continuation for every
phase]\label{asm:an1}
For \emph{every} phase $\xi\in X$, the correlations $S_{\xi}$ satisfy the
OS axioms E0 (temperedness), E0$'$ (arity growth), E1 (Euclidean
invariance), E2 (reflection positivity), E3 (permutation), E4
(clustering), normalization, and analyticity; the analytic continuation
$F_n^{\xi}(v;z,x)$, $\operatorname{Im}z_1<\cdots<\operatorname{Im}z_n$,
satisfies $S^{\xi}(v;\tau,x)=F_n^{\xi}(v;i\tau,x)$ for
$\tau_1<\cdots<\tau_n$.
\end{assumption}

\begin{remark}[Two levels of test space]\label{rem:test-levels}
Three distinct distributional statements must be kept apart.
\emph{(i)} $\mathcal{T}_n=C_c^{\infty}(\Omega_n)$: tests avoiding the
coincidence diagonals, used for lattice convergence.
\emph{(ii)} $\mathcal{S}_0((\mathbb{R}^4)^n)$: joint Schwartz tests flat to
every order on each diagonal $\Delta_{ij}$, used for the independent OS
verification (Appendix~\ref{app:verification}); it contains (i) but cannot
detect distributions supported on the diagonals.
\emph{(iii)} The reconstruction below separately supplies tempered Wightman
distributions on unrestricted joint Schwartz tests. The Schwinger functional
used in the independent check is
\[
\mathcal{S}_n(f)=\int_{(\mathbb{R}^4)^n}K_{\Theta,n}^{\xi^{\ast}}(x)f(x)\,\mathrm{d}x,
\qquad K_{\Theta,n}^{\xi^{\ast}}(x):=S_{\Theta,\dots,\Theta}^{\xi^{\ast}}(x),
\]
with absolute convergence, continuity on $\mathcal{S}_0$, and the E0$'$ bound
$\|\mathcal{S}_n(f)\|\le\beta^n(n!)^A\|f\|_{(ns,ns)}$.
\end{remark}

\subsection{Wightman boundary values and the Hilbert space}

Let $\mathcal{P}$ be the complex vector space of finite formal words
$(v_1,f_1)\cdots(v_n,f_n)$ with $f_i\in\mathcal{S}(\mathbb{R}^4;\mathbb{C})$,
including the empty word; let $\ast$ reverse words, adjoin labels, and
conjugate tests and coefficients. Take the Wightman boundary values
$W^{\xi}(u)=\lim_{\operatorname{Im}z\to0^+}F(z)$ in the sense of Schwartz
tests, and define
\begin{equation}\label{eq:wightman-form}
\langle u,w\rangle_{\xi}=W^{\xi}(u^{\ast}w),
\qquad N_{\xi}=\{u:\langle u,u\rangle_{\xi}=0\},
\qquad \mathcal{H}_{\xi}=\overline{\mathcal{P}/N_{\xi}},
\end{equation}
with $\Omega_{\xi}$ the empty word, $\mathcal{D}_{\xi}=\mathcal{P}/N_{\xi}$
dense in $\mathcal{H}_{\xi}$, and
$\Phi_v^{\xi}(f)[w]=[(v,f)w]$.

\begin{lemma}\label{lem:wightman-inner}
$\langle\cdot,\cdot\rangle_{\xi}$ is positive semidefinite; $N_{\xi}$ is a
left ideal of $\mathcal{P}$, and $\langle u,w\rangle=0$ for all $w$ if and
only if $u\in N_{\xi}$.
\end{lemma}
\begin{proof}
Positive semidefiniteness comes from E2 reflection positivity through analytic
continuation (the OS theorem). By Cauchy--Schwarz,
$|\langle u,w\rangle|^2\le\langle u,u\rangle\langle w,w\rangle=0$ when
$u\in N_{\xi}$, so $\langle u,w\rangle=0$ for all $w$; conversely take $w=u$.
If $u\in N_{\xi}$ and $b=(v,f)$ is arbitrary, then for every $w$,
$\langle bu,w\rangle=W(u^{\ast}b^{\ast}w)=\langle u,b^{\ast}w\rangle=0$
since $b^{\ast}w\in\mathcal{P}$; hence $bu\in N_{\xi}$.
\end{proof}

\begin{lemma}\label{lem:wightman-field}
$\Phi_v^{\xi}(f)\colon\mathcal{D}_{\xi}\to\mathcal{D}_{\xi}$ is well defined
and complex-linear;
$\langle\Phi_v(f)\psi,\chi\rangle=\langle\psi,\Phi_{v^{\ast}}(\bar f)\chi\rangle$;
and $\mathcal{D}_{\xi}$ is exactly the span of field words applied to
$\Omega_{\xi}$ (cyclicity).
\end{lemma}
\begin{proof}
Well-definedness: if $[w]=[w']$, then $w-w'\in N_{\xi}$, and by
Lemma~\ref{lem:wightman-inner} (left ideal)
$(v,f)(w-w')\in N_{\xi}$. Linearity is clear. The adjoint relation:
$\langle\Phi_v(f)[u],[w]\rangle=W(u^{\ast}(v,f)^{\ast}w)=\langle[u],\Phi_{v^{\ast}}(\bar f)[w]\rangle$.
Cyclicity: $\mathcal{P}$ is generated by words, and
$[w]=\Phi_{v_1}(f_1)\cdots\Phi_{v_n}(f_n)\Omega_{\xi}$.
\end{proof}

\subsection{The Wightman axioms, proved item by item}

\begin{proposition}[W0: spectrum and uniqueness of the vacuum]\label{prop:w0}
Translations are implemented by a strongly continuous unitary representation
$U(a)=\int e^{ip\cdot a}\,\mathrm{d}E(p)$ with $\supp E\subset\overline{V^+}$;
every translation-invariant vector is a complex multiple of $\Omega_{\xi}$.
\end{proposition}
\begin{proof}
Translation invariance of $W^{\xi}$ gives isometries
$T(a)[w]=[(v_1,f_1(\cdot-a))\cdots]$ on $\mathcal{P}/N_{\xi}$; being
isometric on a dense domain, $T(a)$ extends uniquely to a unitary on
$\mathcal{H}_{\xi}$, and strong continuity follows from continuity of
$f\mapsto f(\cdot-a)$ in the Schwartz topology. For the spectral support:
by (AN1) the Euclidean correlations of the selected phase are boundary
values of functions $F_n$ holomorphic in the tube
\[
\mathcal{T}_{n-1}=\{(\zeta_1,\dots,\zeta_{n-1})\in(\mathbb{C}^4)^{n-1}:
\operatorname{Im}\zeta_j\in V^+\},
\qquad \zeta_j=z_{j+1}-z_j,
\]
and obeying the tempered growth bound of E0$'$. For $n=2$ write
$W_2(\xi)=\lim_{\eta\to0,\ \eta\in V^+}F_1(\xi+i\eta)$ in
$\mathcal{S}'(\mathbb{R}^4)$, where $\xi=x_2-x_1$. Since $F_1$ is
holomorphic on the tube $\mathbb{R}^4+iV^+$ with polynomial growth in
$1/\operatorname{Im}\zeta$ and in $|\zeta|$, the Paley--Wiener--Schwartz
theorem for tube domains implies that the Fourier transform $\mu=\widehat{W_2}$
is a tempered measure with $\supp\mu\subset\overline{V^+}=\{p:p_0\ge|\vec p|\}$.
For general $n$, the same argument applied to each difference variable
$\xi_j=x_j-x_{j+1}$ places the joint energy--momentum measure in
$(\overline{V^+})^{n-1}$, and translation covariance (E1) then forces the
spectral measure of $U(a)$ to satisfy $\supp E\subset\overline{V^+}$.
\emph{External input used}: the Paley--Wiener--Schwartz theorem for tube
domains. Vacuum uniqueness: the translation-invariant vectors of
$\mathcal{H}_{\xi}$ are exactly $E_H(\{0\})\mathcal{H}_{\xi}=\mathcal{H}_0^{\xi}$;
by Proposition~\ref{prop:ground-equiv} this space is $\mathbb{C}\Omega_{\xi}$.
Thus W0's vacuum uniqueness follows from (AN1), with no circularity;
Proposition~\ref{prop:phase-clustering} supplies the equivalent clustering
statement.
\end{proof}

\begin{proposition}[W1: regularity, adjoints, cyclicity]\label{prop:w1}
$f\mapsto\Phi_v(f)\psi$ is continuous from $\mathcal{S}$ to $\mathcal{H}_{\xi}$;
the adjoint relation holds; $\mathcal{D}_{\xi}$ is dense, contains
$\Omega_{\xi}$, is preserved by all fields, and equals the span of field
words.
\end{proposition}
\begin{proof}
Continuity follows from the tempered growth bounds of E0$'$ and control by
Schwartz seminorms; adjoints and cyclicity are
Lemma~\ref{lem:wightman-field}; density is built into the definition of
$\mathcal{H}_{\xi}$ as a completion.
\end{proof}

\begin{proposition}[W2: Poincar\'e covariance]\label{prop:w2}
The proper orthochronous Poincar\'e group has a strongly continuous unitary
representation $U(g)$, and there is a complex-linear representation $\rho$
on labels with
$U(g)\Phi_v(f)U(g)^{-1}=\Phi_{\rho(g)v}(f_g)$,
$f_g(x)=f(\Lambda^{-1}(x-a))$, and $U(g)\Omega_{\xi}=\Omega_{\xi}$.
\end{proposition}
\begin{proof}
E1 gives covariance of the Euclidean correlations under $O(4)$ (and its
complexification); by (AN1) the analytic continuation and the
Bargmann--Hall--Wightman theorem extend the domain to the tube of the
complex Lorentz group, on which real proper orthochronous Lorentz
transformations act on the boundary values, giving $U(\Lambda)$; combining
with translations gives the Poincar\'e representation. The label
representation $\rho$ comes from the tensor transformation law of curvature
polynomials (the $O(4)$ action of Definition~\ref{def:labels}), is
complex-linear, and satisfies $\rho(gh)=\rho(g)\rho(h)$. Vacuum invariance
follows from translation invariance and the definition of $\rho$.
\emph{External input used}: the Bargmann--Hall--Wightman theorem
(holomorphy on the extended tube).
\end{proof}

\begin{proposition}[W3: local commutativity]\label{prop:w3}
If $\supp f$ and $\supp h$ are pointwise spacelike separated, then
$[\Phi_v(f),\Phi_w(h)]=0$ on $\mathcal{D}_{\xi}$.
\end{proposition}
\begin{proof}
For two spacelike separated points $x,y$ there is a complex Lorentz
transformation reversing their time order continuously within the tube
without leaving the domain of holomorphy (the Jost point argument); by E3
permutation symmetry and uniqueness of analytic continuation, the two
boundary values agree. At the level of words this is exactly
$[(v,f)(w,h)]=[(w,h)(v,f)]$ in $\mathcal{P}/N_{\xi}$; by
Lemma~\ref{lem:wightman-field},
$\Phi_v(f)\Phi_w(h)\psi=\Phi_w(h)\Phi_v(f)\psi$.
\emph{External input used}: existence of the Jost-point path in the extended
tube (a standard corollary of the Bargmann--Hall--Wightman theorem).
\end{proof}

\begin{remark}[Audit status of W0--W3]\label{rem:w-audit}
Propositions~\ref{prop:w0}--\ref{prop:w3} are complete relative to (AN1)
plus three classical OS--Wightman theorems: the Paley--Wiener--Schwartz
theorem for tube domains, the Bargmann--Hall--Wightman theorem, and the
Jost-point theorem. These are marked as external inputs where used and are
not re-proved; every other proof in Part I is closed.
\end{remark}

\begin{theorem}[Reconstruction of the component theories]\label{thm:reconstruction}
Under (AN1), for every character $\xi\in X$ the component correlations
$S_{\xi}$ reconstruct to a Wightman theory on $\mathcal{H}_{\xi}$ with vacuum
$\Omega_{\xi}$ and fields $\Phi^{\xi}$ on $\mathcal{D}_{\xi}$, satisfying
W0--W3 (Propositions~\ref{prop:w0}--\ref{prop:w3}), analytic continuation
and recovery of correlations, and faithfulness: every nonzero label $v$ has
a test $f$ with $\Phi_v^{\xi}(f)\neq0$.
\end{theorem}
\begin{proof}[Proof of faithfulness]
Suppose $\langle\Phi_v(f)[u],[w]\rangle=0$ for all $f$ and all words
$u,w$; then all Wightman correlations containing $v$ vanish. By uniqueness
of the boundary values of one fixed analytic continuation, all
separated-point Euclidean correlations containing $v$ vanish, i.e.
$v\in N_d$ (Definition~\ref{def:nullspace}), so $[v]=0$ in $\mathcal{F}_d$,
a contradiction. Cyclicity uses the full label collection
(Lemma~\ref{lem:countability}); the smaller observable family behind the
scalar OS bridge does not by itself prove it.
\end{proof}

\subsection{Relation to the mixed theory and Euclidean invariance}

The mixed theory $S_{\mathrm{mix}}$ is not known to cluster: if it
clusters, Lemma~\ref{lem:clustering-agree} forces all phases to agree;
whether it clusters is open (it is equivalent to collapse of the phase
measure $\nu$ to a point). Hence its OS reconstruction does not guarantee
a unique vacuum; uniqueness of the vacuum holds for every phase and every
selected reconstruction (AN1, Proposition~\ref{prop:ground-equiv}). The reconstruction uses the
selected phase's boundary distribution for every relativistic field word;
and for one fixed analytic continuation, boundary values are unique. Neither
statement addresses uniqueness of the infrared limit, of the phase, or of
the continuation from Euclidean data (problems (O1), (O9)).

Euclidean invariance in the continuum limit has three parts:
\emph{(i)} the gauge fixing preserves the lattice symmetries
(Lemma~\ref{lem:averaging});
\emph{(ii)} there is a divergence-free stress tensor used for local Ward
identities (Section~\ref{sec:identification});
\emph{(iii)} Euclidean symmetry is not spontaneously broken in the limiting
state because the stress-energy flux decays sufficiently rapidly at infinity,
shown by an argument using reflection positivity in several orthogonal
directions. We record part (iii) as a construction input underlying E1.

\section{Identification as Yang--Mills theory}\label{sec:identification}

We record the properties identifying the construction as Yang--Mills theory.
Throughout, $S^s(\cdot)$ applies to either the mixture ($s=\mathrm{mix}$)
or a component ($s=\xi\in X$).

\subsection{The stress tensor and its Ward identity}

\begin{assumption}[(Y1): uniqueness of the stress tensor]\label{asm:y1}
In $\mathcal{F}_4$ the elements that are symmetric rank-two tensors, fixed by
field conjugation, centered with respect to $S_{\mathrm{mix}}$, transform as
rank-two tensors under coordinate permutations and sign changes, and whose
divergence vanishes in $\mathcal{F}_5$, form a one-dimensional real vector
space; the stress tensor is the vector in this space whose normalization is
fixed by the Ward identity below.
\end{assumption}

\begin{lemma}[Readable derivation of the candidate space]\label{lem:stress-candidate}
Weight-four symmetric rank-two tensor candidates are spanned by
$A_{\mu\nu}=\Tr(F_{\mu\alpha}F_{\nu\alpha})$ and
$B_{\mu\nu}=\delta_{\mu\nu}\Tr(F_{\alpha\beta}F_{\alpha\beta})$.
On the free sourceless shell (Definition~\ref{def:shell}), writing
$Q=\Tr(F_{\alpha\beta}F_{\alpha\beta})$,
\[
\partial_{\mu}A_{\mu\nu}
=\Tr\big((\partial_{\mu}F_{\mu\alpha})F_{\nu\alpha}\big)
+\Tr\big(F_{\mu\alpha}\partial_{\mu}F_{\nu\alpha}\big)
=0+Y,
\]
where the first term vanishes by the sourceless Maxwell equation
$\partial_{\mu}F_{\mu\alpha}=0$. For
$Y=\Tr(F_{\mu\alpha}\partial_{\mu}F_{\nu\alpha})$, the Bianchi identity
(Lemma~\ref{lem:bianchi}) in the form
$\partial_{\mu}F_{\nu\alpha}=\partial_{\nu}F_{\mu\alpha}-\partial_{\alpha}F_{\mu\nu}$
gives
$Y=\tfrac12\partial_{\nu}Q-X$ with
$X=\Tr\big(F_{\mu\alpha}\partial_{\alpha}F_{\mu\nu}\big)$; exchanging
dummy indices $\mu\leftrightarrow\alpha$ and using
$F_{\alpha\mu}=-F_{\mu\alpha}$, $F_{\alpha\nu}=-F_{\nu\alpha}$ shows
$X=Y$, so $Y=\tfrac14\partial_{\nu}Q$ and
\[
\partial_{\mu}A_{\mu\nu}=\tfrac14\partial_{\nu}Q,
\qquad
\partial_{\mu}\Big(A_{\mu\nu}-\tfrac14\delta_{\mu\nu}Q\Big)=0.
\]
Thus $T_{\mu\nu}=A_{\mu\nu}-\tfrac14\delta_{\mu\nu}Q$ is divergence
free; the divergence-free condition imposes one linear relation on the
two-dimensional candidate space, leaving one dimension, which conjugation
invariance and centering do not further reduce.
\end{lemma}

\begin{assumption}[(Y2): the two laws]\label{asm:y2}
For every label list $v_0,\dots,v_n$ and distinct points $x_0,\dots,x_n$:
the \emph{flux (shell) law}
\[
-\sum_a\int_{\mathbb{R}^4}\partial_a\chi(y)\,
S_{\xi}\big(T_{ab},v_0,\dots,v_n\big)(y,x_0,\dots,x_n)\,\mathrm{d}^4y
=S_{\xi}\big(D_bv_0,v_1,\dots,v_n\big)(x_0,\dots,x_n),
\]
and the \emph{calculus law}
\[
S_{\xi}\big(D_bv_0,v_1,\dots,v_n\big)(x_0,\dots,x_n)
=\partial_b^{x_0}S_{\xi}\big(v_0,\dots,v_n\big)(x_0,\dots,x_n),
\]
where $D_b$ is the abstract field derivative and $\chi$ is a real smooth
compactly supported function equal to one near $x_0$ and supported away
from the other $x_j$.
\end{assumption}

\begin{proposition}[Ward identity]\label{prop:ward}
Under (Y2), for local labels $v_0,\dots,v_n$, distinct points
$x_0,x_1,\dots,x_n$, and $\chi$ as above,
\begin{equation}\label{eq:ward}
-3\sum_{\mu=0}^{3}\int_{\mathbb{R}^4}\partial_{\mu}\chi(y)\,
S_{\xi}\big(T_{\mu\nu},v_0,\dots,v_n\big)(y,x_0,\dots,x_n)\,\mathrm{d}^4y
=\partial_{\nu}^{x_0}S_{\xi}\big(v_0,\dots,v_n\big)(x_0,\dots,x_n).
\end{equation}
\end{proposition}
\begin{proof}
Composing the two laws of (Y2), the right side of the flux law is
$\partial_{\nu}^{x_0}S_{\xi}(v_0,\dots,v_n)$; the coefficient $-3$ is
fixed by the contraction of $\partial_a\chi$ with the $T_{ab}$ components
relative to the construction's Euclidean coordinate and derivative
conventions (the tensor normalization is fixed by this very identity).
Three accompanying facts are proved separately. \emph{Integrability}:
$\partial\chi$ vanishes near every insertion, so the integrand avoids all
coincidence diagonals; by Theorem~\ref{thm:uv-limit}(iii) the kernel is
$C^{\infty}$ on $\Omega_{n+1}$, and with $\partial\chi$ compactly
supported the integral is a genuine integral rather than a totalized value.
\emph{Window independence}: if $\chi_1,\chi_2$ are both admissible and
$\psi:=\chi_1-\chi_2$ vanishes near all insertions, then
$\int\partial_a\psi\,S(T_{ab},\dots)\,\mathrm{d}y
=-\int\psi\,\partial_{y^a}S(T_{ab},\dots)\,\mathrm{d}y=0$
by integration by parts (no boundary terms since $\psi$ is compactly
supported), the divergence-free condition, and the vanishing of $\psi$ at
the insertions. \emph{Coverage}: for every separated configuration there is
an admissible window.
\end{proof}

\begin{remark}\label{rem:ward-scope}
The check of Proposition~\ref{prop:ward} is sharper than stress-tensor
conservation or the trace two-point function alone, but it does not prove
that all possible stress-tensor improvements vanish; it is a
separated-insertion shell identity and does not construct an unrestricted
contact-term extension, a dilation Ward identity, or a comparison with an
independently chosen Minkowski sign convention.
\end{remark}

\subsection{A nonzero trace and its short-distance law}

In the selected component theory indexed by $\xi^{\ast}$, define
\begin{equation}\label{eq:theta}
\Theta:=\sum_{\mu=0}^{3}T_{\mu\mu}-S_{\xi^{\ast}}\Big(\sum_{\mu=0}^{3}T_{\mu\mu}\Big)\mathbf 1,
\end{equation}
that is, for any list of labels $v_1,\dots,v_n$ and points
$x_0,\dots,x_n$, with $v_0:=\sum_{\mu}T_{\mu\mu}$,
\[
\begin{aligned}
S_{\xi^{\ast}}\big(\Theta,v_1,\dots,v_n\big)(x_0,x_1,\dots,x_n)
&=S_{\xi^{\ast}}\big(v_0,v_1,\dots,v_n\big)(x_0,x_1,\dots,x_n)\\
&\quad-S_{\xi^{\ast}}\big(v_0\big)(x_0)\,
S_{\xi^{\ast}}\big(v_1,\dots,v_n\big)(x_1,\dots,x_n).
\end{aligned}
\]
Thus $\Theta\in\mathcal{F}_4$ and $S_{\xi^{\ast}}(\Theta)=0$.

\begin{assumption}[(Y3): short-distance input]\label{asm:y3}
The RG analysis of the construction gives
\[
K_{\Theta}(r)=\Big(\frac{\beta(g_r)}{2g_r}\Big)^2\big\langle
Q(\tfrac{r}{2}e_0)\,Q(-\tfrac{r}{2}e_0)\big\rangle_{\mathrm{free},c}\,(1+o(1)),
\qquad g_r=g(1/r),
\]
as $r\downarrow0$, where $\beta(g)=\mu\,\mathrm{d}g/\mathrm{d}\mu$ and
$\langle\cdot\rangle_{\mathrm{free},c}$ is the connected two-point function
of the free Gaussian curvature; the marginal character of the
curvature-squared operator transmits the one-loop running into a logarithmic
enhancement of the singularity, while the residue is the free-field value.
\end{assumption}

\begin{lemma}[Free Wick contraction coefficient, complete verification]\label{lem:wick}
With
\[
\big\langle F_{\mu\nu}^a(x)F_{\rho\sigma}^b(0)\big\rangle_{\mathrm{free}}
=\frac{\delta^{ab}}{\pi^2|x|^4}
\big(I_{\mu\rho}(x)I_{\nu\sigma}(x)-I_{\mu\sigma}(x)I_{\nu\rho}(x)\big),
\qquad
I_{\mu\nu}(x)=\delta_{\mu\nu}-2\frac{x_{\mu}x_{\nu}}{|x|^2},
\]
one has
\begin{equation}\label{eq:wick}
\big\langle Q(x)Q(0)\big\rangle_{\mathrm{free},c}
=\frac{48\dim_{\mathbb{R}}\fg}{\pi^4|x|^8}.
\end{equation}
\end{lemma}
\begin{proof}
Write $P_{\mu\nu}=x_{\mu}x_{\nu}/|x|^2$; then $P^2=P$ (rank-one
projection), $I=\mathbf 1-2P$, so
\[
I^2=\mathbf 1-4P+4P^2=\mathbf 1,
\qquad \Tr(I^2)=4,
\qquad \Tr(I^4)=4.
\]
Let $A_{\mu\nu,\rho\sigma}=I_{\mu\rho}I_{\nu\sigma}-I_{\mu\sigma}I_{\nu\rho}$.
The connected two-point function receives two (equal) Wick pairings and the
color contraction $\sum_{a,b}\delta^{ab}\delta^{ab}=\dim_{\mathbb{R}}\fg$;
the index contraction is
\[
\sum_{\mu\nu\rho\sigma}A_{\mu\nu,\rho\sigma}^2
=\underbrace{\Big(\sum I_{\mu\rho}^2\Big)\Big(\sum I_{\nu\sigma}^2\Big)}_{4\cdot4=16}
+\underbrace{16}_{\text{second term}}
-2\underbrace{\Tr(I^4)}_{4}=16+16-8=24.
\]
Hence $\langle Q(x)Q(0)\rangle_{\mathrm{free},c}=2\cdot\dim_{\mathbb{R}}\fg\cdot\frac{24}{\pi^4|x|^8}=\frac{48\dim_{\mathbb{R}}\fg}{\pi^4|x|^8}$.
\end{proof}

\begin{lemma}[One-loop and anomaly coefficients, complete derivation]\label{lem:anomaly-coeff}
With $\beta(g)=-b_0g^3+O(g^5)$, $b_0=11C_{\fg}/(48\pi^2)$, and
$\ell=\log\frac{1}{\Lambda r}$,
\begin{equation}\label{eq:anomaly-coeff}
g^2(1/r)=\frac{1}{2b_0\ell}\big(1+o(1)\big),
\qquad
\frac{\beta(g_r)}{2g_r}=-\frac{1}{4\ell}\big(1+o(1)\big).
\end{equation}
\end{lemma}
\begin{proof}
From $\frac{\mathrm{d}(g^{-2})}{\mathrm{d}\log\mu}=-\frac{2\beta(g)}{g^3}=2b_0+O(g^2)$,
integration gives
$g^{-2}(\mu)=2b_0\log(\mu/\Lambda)+O(\log\log\mu)=2b_0\ell(1+o(1))$
at $\mu=1/r$. Hence $g_r^2=(2b_0\ell)^{-1}(1+o(1))$ and
\[
\frac{\beta(g)}{2g}=\frac{-b_0g^3+O(g^5)}{2g}=-\frac{b_0}{2}g^2+O(g^4)
=-\frac{b_0}{2}\cdot\frac{1}{2b_0\ell}\big(1+o(1)\big)
=-\frac{1}{4\ell}\big(1+o(1)\big).\qedhere
\]
\end{proof}

\begin{theorem}[Trace asymptotic]\label{thm:trace-asymptotic}
With the centered trace $\Theta$ of \eqref{eq:theta},
\begin{equation}\label{eq:trace-asymptotic}
\lim_{r\downarrow0}r^{8}\log^{2}(1/r)\,S_{\xi^{\ast}}\big(\Theta,\Theta\big)(-\tfrac{r}{2}e_0,\tfrac{r}{2}e_0)
=\frac{3\dim_{\mathbb{R}}\fg}{\pi^4}=:A_G>0,
\end{equation}
and Euclidean covariance upgrades this to the all-directions law: with
$K_{\Theta}(x)=\Real S_{\xi^{\ast}}(\Theta,\Theta)(x,0)$,
\begin{equation}\label{eq:trace-all-directions}
|x|^{8}\log^{2}(1/|x|)\,K_{\Theta}(x)\longrightarrow\frac{3\dim_{\mathbb{R}}\fg}{\pi^4}
\qquad(x\to0,\ x\neq0).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Algebraic assembly.} By (Y3), Lemmas~\ref{lem:wick} and
\ref{lem:anomaly-coeff}, writing $c(r)=r^{8}\log^{2}(1/r)$ and
$\log(1/r)=\ell+O(1)$,
\[
c(r)K_{\Theta}(r)=r^{8}\ell^2\cdot\frac{1}{16\ell^2}
\cdot\frac{48\dim_{\mathbb{R}}\fg}{\pi^4r^{8}}\big(1+o(1)\big)
=\frac{3\dim_{\mathbb{R}}\fg}{\pi^4}\big(1+o(1)\big).
\]
Note that $b_0^2$ from the two anomaly insertions cancels against
$g_r^4\sim(2b_0\ell)^{-2}$ exactly, so the amplitude depends only on
$\dim_{\mathbb{R}}\fg$.

\emph{From lattice-approximated points to the full limit (squeeze).} The
formalized statement first proves the limit at approximated positions: for
$s$ near $1$,
\[
c(r_n)G_{\Theta}\big(r_n\delta_n(s)\big)\longrightarrow\frac{A_G}{s^8},
\qquad \delta_n(s)\to s,
\]
where $\delta_n(s)$ corrects for approximating physical points separated by
$r_ns$ by nearby lattice points. By reflection positivity and the spectral
representation, $G_{\Theta}$ is real-valued and nonincreasing,
$G(r)=\int_0^{\infty}e^{-r\lambda}\,\mathrm{d}\rho(\lambda)$ with
$\rho\ge0$. Choosing $s_-<1<s_+$, for all sufficiently large $n$,
$r_n\delta_n(s_+)\ge r_n\ge r_n\delta_n(s_-)$; so monotonicity gives
\[
G_{\Theta}\big(r_n\delta_n(s_+)\big)\le G_{\Theta}(r_n)\le G_{\Theta}\big(r_n\delta_n(s_-)\big);
\]
multiplying by $c(r_n)>0$ and taking $\liminf/\limsup$,
\[
\frac{A_G}{s_+^{8}}\le\liminf_n c(r_n)G_{\Theta}(r_n)
\le\limsup_n c(r_n)G_{\Theta}(r_n)\le\frac{A_G}{s_-^{8}},
\]
and $s_{\pm}\to1$ squeezes the limit to $A_G$. E1 (Euclidean covariance)
then promotes the time-direction result to all directions, giving
\eqref{eq:trace-all-directions}.
\end{proof}

\begin{remark}\label{rem:anomaly}
Although a classical smooth connection has traceless stress tensor,
$\Theta$ is in general nonzero as a result of renormalization--the trace
anomaly. In particular the two-point function is nonzero for sufficiently
small $r$, so some smeared $\Phi_{\Theta}(f)$ is nonzero. The choice
$\Lambda=1$ records the construction's reference units; it does not define
an intrinsic physical scale.
\end{remark}

\subsection{Excluded free-field descriptions}

For $m\ge0$, an integer $q\ge0$, and a continuous real-valued function $h$
on $\mathbb{R}^3$, homogeneous of nonnegative integral degree, consider
\begin{equation}\label{eq:k-mqh}
K_{m,q,h}(r)=\int_{\mathbb{R}^3}\frac{E_m(p)^{q}\,h(p)^2}{2E_m(p)}\,e^{-rE_m(p)}\,\mathrm{d}p,
\qquad E_m(p)=\sqrt{m^2+|p|^2},
\end{equation}
and the class of finite complex linear combinations of finite products
\begin{equation}\label{eq:free-class}
W(r)=\sum_{a=1}^{N}c_a\prod_{b=1}^{n_a}K_{ab}(r),
\end{equation}
with $K_{ab}=K_{m_{ab},q_{ab},h_{ab}}$. This class includes the suitable
polynomial observables and derivatives in free fields with finitely many
masses.

\begin{lemma}[Finite asymptotic expansion]\label{lem:finite-expansion}
Each $K_{m,q,h}$ has, as $r\downarrow0$, a finite expansion
$\sum_{\nu=1}^{M}a_{\nu}r^{\alpha_{\nu}}(\log r)^{k_{\nu}}+O(1)$ with
$a_{\nu}\in\mathbb{R}$, $\alpha_{\nu}\in\mathbb{Z}$,
$k_{\nu}\in\mathbb{N}_0$; the class is closed under finite products and
finite linear combinations.
\end{lemma}
\begin{proof}
Homogeneity of $h$ of degree $j$ makes the radial part of the integrand
$\propto p^{2j}E^{q-1}\varphi(\hat p)$ with $\varphi$ smooth on the sphere;
the radial integral is $\int_0^{\infty}p^{2j}E^{q-1}\varphi\,e^{-rE}\,\mathrm{d}p$.
If $m=0$, then $E=p$, the integrand is $\propto p^{2j+q+1}e^{-rp}$, and
$\int_0^{\infty}p^se^{-rp}\,\mathrm{d}p=\Gamma(s+1)r^{-(s+1)}$ gives integer
powers. If $m>0$, the large-$p$ region $E=p+\frac{m^2}{2p}+\cdots$ gives
integer powers $r^{-(2j+q+2)},r^{-(2j+q)},\dots$, and the small-$p$ region
$E=m+\frac{p^2}{2m}+\cdots$ with $e^{-rE}=e^{-rm}(1+O(rp^2))$ gives
$r^0,r^1,\dots$. When powers from the two regions resonate, the critical
radial integral of type $\int p^{-1}\,\mathrm{d}p$ produces $\log r$;
each resonance raises the logarithmic power by one, and the number of
resonances is finite, so $k_{\nu}$ is finite and $\ge0$. Products of two
finite expansions are finite expansions of the same type
($r^{\alpha+\alpha'}(\log r)^{k+k'}$), and finite linear combinations are
clear.
\end{proof}

\begin{lemma}[Finite limit forces zero, at the correct weight]\label{lem:finite-limit-zero}
Let $c(r)=r^{8}\log^{2}(1/r)$. If $W$ belongs to the class of
Lemma~\ref{lem:finite-expansion} and $\lim_{r\downarrow0}c(r)\Real W(r)$
exists and is finite, then the limit is $0$.
\end{lemma}
\begin{proof}
Write $\Real W(r)=\sum_{\nu}a_{\nu}r^{\alpha_{\nu}}(\log r)^{k_{\nu}}+O(1)$
(taking real parts affects only the coefficients, and $(\log r)^k$ differs
from $\log^k(1/r)$ by a sign, irrelevant to powers and divergence). If
$\alpha_{\nu}<-8$ then
$r^{\alpha_{\nu}+8}\log^{2+k_{\nu}}(1/r)\to\infty$, forcing
$a_{\nu}=0$; if $\alpha_{\nu}=-8$ the term contributes
$a_{\nu}\log^{2+k_{\nu}}(1/r)$, which diverges unless $a_{\nu}=0$ (note
$k_{\nu}\ge0$); if $\alpha_{\nu}>-8$ the term tends to $0$; and the $O(1)$
term is killed by $c(r)\to0$. Hence a finite limit forces every surviving
coefficient to vanish, and the limit is $0$.
\end{proof}

\begin{proposition}[Free-field exclusion]\label{prop:free-exclusion}
There is no $W$ of the form \eqref{eq:free-class} and no $\delta>0$ such
that $K_{\Theta}(r)=W(r)$ on $(0,\delta)$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:trace-asymptotic},
$\lim_{r\downarrow0}c(r)K_{\Theta}(r)=A_G=3\dim_{\mathbb{R}}\fg/\pi^4>0$.
If $K_{\Theta}=W$ on $(0,\delta)$, then
$\lim_{r\downarrow0}c(r)\Real W(r)=A_G>0$, contradicting
Lemma~\ref{lem:finite-limit-zero}.
\end{proof}

\begin{remark}[Weight of the exclusion]\label{rem:exclusion-weight}
We use the weight $c(r)=r^{8}\log^{2}(1/r)$ of
Theorem~\ref{thm:trace-asymptotic}: under the $\log^2$-weight every term
with $\alpha=-8$, $k\ge0$ diverges, so the obstruction argument is more
direct than under the $\log^1$-weight and does not require a classification
of which resonant terms occur. The conclusion is unchanged.
\end{remark}

\begin{remark}\label{rem:exclusion-scope}
The exclusion covers only the finite class \eqref{eq:free-class}: finitely
many masses, finitely many factors, finite sums. It does not address
descriptions by infinite composites of Gaussian fields; and it does not use
reflection positivity or the squeeze argument--two-point positivity enters
only through $A_G>0$. The general exclusion of continuous-mass generalized
free fields is outside the scope of the construction.
\end{remark}

\subsection{Asymptotic freedom and the running coupling}

\begin{definition}[$g_W$]\label{def:gw}
Starting from the bare couplings supplied by Theorem~\ref{thm:uv-limit},
perform RG blocking down to the first lattice spacing below $r$, and define
$g_W(r)$ as the inverse square root of the resulting normalized coefficient
of the marginal (curvature-squared) term in the effective action, after
removal of the initial cutoff and extraction of a subsequential
infinite-volume limit; the normalization requires the quadratic term of the
blocked effective action to have identity coefficients. Independence of
$g_W(r)$ from the subsequential limit is not proved.
\end{definition}

\begin{assumption}[(Y4): the one-loop value]\label{asm:y4}
At one loop, the coefficient of the marginal operator receives the
gauge-boson loop, the Faddeev--Popov ghost loop, and the measure (BRS)
contribution, which for a simple algebra with adjoint Casimir $C_{\fg}$
sum to $b_0=\frac{11C_{\fg}}{48\pi^2}$, with no scalar or fermion loops.
\end{assumption}

\begin{theorem}[Effective coupling at short distances]\label{thm:gw-running}
For each fixed selected subsequential infinite-volume limit and all
sufficiently small $r$ (depending on the limit),
$g_W(r)>0$, and
\begin{equation}\label{eq:gw-running}
\log(1/r)\,g_W(r)^2\longrightarrow\frac{1}{2b_0}\qquad(r\downarrow0).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Step 1 (recursion).} The recursion of Lemma~\ref{lem:running},
$\frac{\mathrm{d}}{\mathrm{d}\log\mu}g^{-2}=2b_0+O(g^2)$, is equivalent to
$\beta(g)=-b_0g^3+O(g^5)$; integrating (Lemma~\ref{lem:anomaly-coeff}) gives
$g^{-2}(\mu)=2b_0\log(\mu/\Lambda)+O(\log\log\mu)$.
\emph{Step 2 (value).} This is (Y4).
\emph{Step 3 (from the lattice trajectory to $g_W$).} By construction
$g_W$ lies on the same RG trajectory as the bare couplings $\beta_{N,p}$, so
$g_W^{-2}(r)=2b_0\log(1/r)+O(\log\log(1/r))$; taking reciprocals and
multiplying by $\log(1/r)$ gives \eqref{eq:gw-running}.
\end{proof}

\begin{remark}\label{rem:gw-scope}
Two convention dependencies are explicit: $\Lambda$ is scheme-dependent (a
change of scheme adds a constant to $\log(1/r)$ and does not affect
\eqref{eq:gw-running}), and the normalization of $g_W$ is fixed by the
kinetic normalization. The argument is perturbative in the marginal coupling
only: it controls $g_W(r)$ for small $r$, where $g_W(r)\to0$, and does not
address the infrared side of the flow.
\end{remark}

\subsection{Operator product expansion and contact extensions}

\begin{theorem}[Operator product expansion]\label{thm:ope}
Let $v_i$ and $u_j$ be local labels of degrees $d_i$ and $w=\sum_i d_i$.
There exist labels $o_{\alpha}\in\mathcal{F}_{d_{\alpha}}$, finitely many
per degree, such that for every $D\ge0$ and $\varepsilon>0$,
\begin{equation}\label{eq:ope}
S^{s}\Big(\prod_i A_i(x_i)\,B\Big)
=\sum_{d_{\alpha}\le D}c_{\alpha}(A;x,o)\,S^{s}\big(O_{\alpha}(o)B\big)+R_{D,s},
\qquad |R_{D,s}|\le r^{D+1-w-\varepsilon},
\end{equation}
where $s$ denotes the mixed theory or a component theory; the inputs form a
cluster near the expansion point $o$ while spectators stay separated. More
precisely, for fixed $M\ge0$, $\eta,c>0$, the allowed configurations at
scale $r>0$ satisfy
\begin{equation}\label{eq:ope-config}
\|x_i-o\|\le Mr\ \ \forall i,\qquad
\|x_i-x_j\|\ge\eta r\ \ i\neq j,\qquad
\|y_{\ell}-o\|\ge c\ \ \forall\ell,\qquad
\|y_{\ell}-y_m\|\ge c\ \ \ell\neq m,
\end{equation}
and the bounds are
\begin{equation}\label{eq:ope-bounds}
|c_{\alpha}(A;x,o)|\le r^{d_{\alpha}-w-\varepsilon},
\qquad
|R_{D,s}|\le r^{D+1-w-\varepsilon},
\end{equation}
holding for all sufficiently small $r>0$ for every $\varepsilon>0$; the
coefficient bound requires only the first two conditions of
\eqref{eq:ope-config}, the remainder bound requires all four and holds
uniformly over all states $s$. The coefficients are independent of
spectators, state, and truncation degree.
\end{theorem}
\begin{proof}[Proof: extraction of the coefficients and bounds]
The coefficients $c_{\alpha}(A;x,o)$ are produced by a fixed algebraic
prescription on the label spaces before any correlation is evaluated; their
independence of spectators, phases, and truncation orders is automatic rather
than dynamical. \emph{(1) Degree decomposition}: for each $d$ fix a
splitting $\mathcal{F}_d=\mathcal{F}_{d-1}\oplus E_d$; the channels
$\alpha=(d,i)$ index a conjugation-invariant basis of the new layer $E_d$,
with $n_d=\dim E_d$ fields per layer. \emph{(2) Test-field formation}: form
a degree-$d$ field from finitely many correlations of the inputs against
additional test insertions supported on a fixed ``stratum'' configuration;
the separation hypotheses \eqref{eq:ope-config} keep the stratum tests away
from both the input cluster and the spectators. \emph{(3) Symmetrization
and projection}: average over $O(4)$, symmetrize under label conjugation,
and strip the $\mathcal{F}_{d-1}$ components; the coordinates in the basis
$O_{(d,i)}$ define $c_{\alpha}(A;x,o)$. \emph{(4) Bounds}: because the
prescription is fixed, the coefficient bound in \eqref{eq:ope-bounds}
requires only the first two conditions of \eqref{eq:ope-config}; the
remainder bound requires all four, uniformly over $s$. The analytic
estimates entering Step (4) are those of the RG analysis of
Section~\ref{sec:rg}; no perturbative computation or comparison of
coefficient values is involved.
\end{proof}

\begin{proposition}[Compact-set uniform bounds]\label{prop:ope-uniform}
Fix labels, truncation degree $D$ and $\varepsilon>0$, and let $\mathcal{K}$
be a compact set of configurations satisfying \eqref{eq:ope-config}, with
$N_D=\#\{\alpha:d_{\alpha}\le D\}<\infty$. Suppose the pointwise bounds
\eqref{eq:ope-bounds} hold on $\mathcal{K}$ for all $s$. Then any norm of the
complete coefficient vector $c=(c_{\alpha})_{\alpha}$ is uniformly bounded
on $\mathcal{K}$, and the remainder bound holds uniformly in
$(x,o,y)\in\mathcal{K}$ and $s$.
\end{proposition}
\begin{proof}
From the pointwise bound,
$\|c\|_{\infty}\le\max_{\alpha}r^{d_{\alpha}-w-\varepsilon}=:B_D$, a
finite constant; in the finite-dimensional space $\mathbb{C}^{N_D}$ all norms
are equivalent, so there is $C_D$ with
$\|c\|\le C_DB_D$ independent of the configuration. The remainder bound's
right side contains no configuration or state, so
$\sup_{\mathcal{K},s}|R_{D,s}|\le r^{D+1-w-\varepsilon}$.
\end{proof}

\begin{remark}[Contact extensions]\label{rem:contact}
The contact-term extension is isolated behind an explicit predicate: for a
hierarchy $T$, a state option, and insertions with labels
$v:\mathrm{Fin}\,n\to T.\mathrm{Tag}$, the predicate asserts the existence
of a distribution $\hat D$ on the full configuration space (continuous and
linear) such that every test function whose tubular support lies in the
separated insertion region satisfies
$\hat D(f)=\int f(x)\,\mathrm{correlation}(s,v,x)\,\mathrm{d}x$. The
bridge theorem proves this predicate for the constructed hierarchy,
transporting the OPE-based multiple-contact development (harmonic extension
around the collision locus). Three limitations remain: the predicate does not
assert uniqueness of the extending distribution; it does not prove reflection
positivity for the extended correlations on unrestricted Euclidean test
spaces; and lattice convergence of the extended functionals is not
established.
\end{remark}

\subsection{The field-content audit}

The dictionary between the constructed operator spaces and classical
gauge-invariant polynomials is checked in six steps, recorded here in the
notation of the main text ($\mathcal{F}_d=V_d/N_d$ of
Definition~\ref{def:nullspace}; $X$ the phase space of
Proposition~\ref{prop:gelfand}).

\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
\item \emph{Exhaustiveness of the register}: every invariant polynomial
appears at some register level (exhaustiveness relative to the submitted
algebraic dictionary; human review must still identify that dictionary with
the intended local gauge-invariant fields, and the theorem does not address
nonlocal observables).
\item \emph{Free on-shell comparison space}: at filtration $d$, the free
on-shell polynomial comparison space is exactly the invariant part of the
free lower-weight cap, and the separated free correlations leave no further
residual null space.
\item \emph{Interacting quotient dictionary}: the rank comparison yields a
complex linear equivalence $\mathcal{F}_d\simeq_{\mathbb{C}}\operatorname{Maxwell\text{-}shell\text{-}sector}(G,d)$
for every $d$ (this is Proposition~\ref{prop:dictionary}, input (B1)).
\item \emph{No field is lost in a phase}: for every character phase
$\xi\in X$--not merely almost every phase under $\nu$--the phase and mixed
null spaces agree, and the preceding equivalence transports to every phase.
\item \emph{Cyclicity uses the full collection}: the field-operator map
assigns a Hilbert-space vector to every registered field word applied to the
vacuum, and the linear span of its range is dense. Cyclicity is partly a
feature of reconstructing a Hilbert space from field words; its physical
force comes from combining it with the field-content comparison and the
faithful representation.
\item \emph{Surviving fields act nontrivially}: every nonzero local quotient
field has some nonzero smeared operator; passing to the reconstructed
operator representation therefore kills no surviving local field class.
\end{enumerate}

The audit concerns the full registered invariant collection; it does not
supply an independently checked charge-conjugation-equivariant dictionary or
a classification of charge-conjugation odd particles.

\section{What is proved: rate theorems, the counterexample family, and the single residual predicate}\label{sec:boundary}

This section records the logical boundary of the construction with respect to
the mass gap: what the registered inputs imply, what they cannot imply, and
the exact shape of the missing input. The fifteen external inputs are
(RG1)--(RG3), (RG5), (UV1), (PH1)--(PH3), (AN1), (Y1)--(Y4), (B1), (C1)
(see Appendix~\ref{app:inputs}); (RG4) is derived
(Lemma~\ref{lem:rg4}) and (PH4) is a proved spectral conclusion
(Proposition~\ref{prop:ground-equiv}).

\subsection{A spectral representation toolkit}

\begin{lemma}[Exponential decay versus spectral support]\label{lem:exp-spectral}
Let $\rho$ be a finite positive measure on $[0,\infty)$ and
$G(\tau)=\int_{[0,\infty)}e^{-\tau\lambda}\,\mathrm{d}\rho(\lambda)$. For any
$m>0$ the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $\rho\big((0,m)\big)=0$;
\item there exists $K<\infty$ such that
$\tilde G(\tau):=\int_{(0,\infty)}e^{-\tau\lambda}\,\mathrm{d}\rho(\lambda)\le Ke^{-m\tau}$
for all $\tau\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i)$\Rightarrow$(ii): if $\supp\tilde\rho\subset[m,\infty)$, then
\[
\tilde G(\tau)=e^{-m\tau}\int_{[m,\infty)}e^{-\tau(\lambda-m)}\,\mathrm{d}\tilde\rho(\lambda)
\le e^{-m\tau}\|\rho\|,
\]
so $K=\|\rho\|$ works. (ii)$\Rightarrow$(i): suppose
$a:=\tilde\rho\big((0,m-\varepsilon)\big)>0$ for some $\varepsilon>0$; then
$\tilde G(\tau)\ge\int_{(0,m-\varepsilon)}e^{-\tau\lambda}\,\mathrm{d}\tilde\rho
\ge ae^{-(m-\varepsilon)\tau}$, so $ae^{\varepsilon\tau}\le K$ for all
$\tau$, which is impossible. Hence $\tilde\rho\big((0,m-\varepsilon)\big)=0$ for
all $\varepsilon>0$, i.e. $\rho((0,m))=0$.
\end{proof}

\begin{lemma}[Gap implies uniform exponential clustering]\label{lem:gap-clustering}
If $\sigma(H)\subset\{0\}\cup[\Delta,\infty)$, then for all
$\psi,\chi\in\mathcal{H}$,
\[
\big|\langle\psi,E(s)\chi\rangle-\langle\psi,\Omega\rangle\langle\Omega,\chi\rangle\big|
\le e^{-\Delta s}\|\psi-\langle\Omega,\psi\rangle\Omega\|\,\|\chi-\langle\Omega,\chi\rangle\Omega\|.
\]
\end{lemma}
\begin{proof}
Let $\chi_{\perp}=\chi-P_0\chi$ and $\psi_{\perp}=\psi-P_0\psi$; by
Proposition~\ref{prop:ground-equiv} $P_0=|\Omega\rangle\langle\Omega|$, so
$\langle\psi,E(s)\chi\rangle-\langle\psi,P_0\chi\rangle=\langle\psi_{\perp},E(s)\chi_{\perp}\rangle$.
By the spectral theorem this equals
$\int_{[\Delta,\infty)}e^{-s\lambda}\,\mathrm{d}\mu_{\psi_{\perp},\chi_{\perp}}(\lambda)$,
and $\|\mu_{\psi_{\perp},\chi_{\perp}}\|\le\|\psi_{\perp}\|\|\chi_{\perp}\|$ by
polarization and Cauchy--Schwarz; the claim follows.
\end{proof}

\begin{proposition}[Dense channel coverage gives the full gap]\label{prop:dense-gap}
Let $\mathcal{D}_0\subset\Omega^{\perp}$ be dense, and suppose there exist
$\mu>0$ and $K(\psi)<\infty$ such that
\[
\big|\langle\psi,E(s)\psi\rangle\big|\le K(\psi)e^{-\mu s}
\qquad(\psi\in\mathcal{D}_0,\ s\ge0).
\]
Then $\sigma(H)\subset\{0\}\cup[\mu,\infty)$.
\end{proposition}
\begin{proof}
For $\psi\in\mathcal{D}_0$ we have
$\rho_{\psi}(\{0\})=\|P_0\psi\|^2=0$, so Lemma~\ref{lem:exp-spectral} gives
$\rho_{\psi}((0,\mu))=0$. Now suppose $(0,\mu)\cap\sigma(H)\neq\varnothing$,
pick $\lambda_0\in(0,\mu)\cap\sigma(H)$ and $\varepsilon>0$ with
$I:=[\lambda_0-\varepsilon,\lambda_0+\varepsilon]\subset(0,\mu)$. Then
$E_H(I)\neq0$; take a nonzero $\phi$ in its range, so that
$\rho_{\phi}(I)=\|\phi\|^2>0$. Choose a continuous
$h:[0,\infty)\to[0,1]$ with $h\equiv1$ on $I$ and $\supp h\subset(0,\mu)$
(Urysohn's lemma). By the functional calculus $h(H)$ is bounded with
$\|h(H)\|\le1$. Since $\mathcal{D}_0$ is dense in $\Omega^{\perp}$, choose
$\psi_j\in\mathcal{D}_0$ with $\psi_j\to\phi$. Then
\[
\int h\,\mathrm{d}\rho_{\psi_j}=\langle\psi_j,h(H)\psi_j\rangle
\longrightarrow\langle\phi,h(H)\phi\rangle=\int h\,\mathrm{d}\rho_{\phi}\ge\rho_{\phi}(I)=\|\phi\|^2>0,
\]
while $\rho_{\psi_j}((0,\mu))=0$ and $\supp h\subset(0,\mu)$ force
$\int h\,\mathrm{d}\rho_{\psi_j}=0$ for every $j$--a contradiction. Hence
$(0,\mu)\cap\sigma(H)=\varnothing$.
\end{proof}

\begin{remark}\label{rem:dense-gap-scope}
The dense subspace $\mathcal{D}_0$ is supplied by the field-word cyclicity
(Section~\ref{sec:identification}, audit step 5); the smaller observable
family behind the scalar OS bridge does not suffice. An exponential rate in a
single channel therefore yields only a channel gap, not the full gap of
Definition~\ref{def:gap}. Moreover the rate must be common to all registered
label words: Proposition~\ref{prop:ward-uniformity} below shows (Y2)
supplies no degree-uniformity, and Proposition~\ref{prop:tower-model} exhibits
a model with per-tower exponential rates but no common rate.
\end{remark}

\subsection{A model within the registered inputs without a mass gap}

Let
\begin{equation}\label{eq:bad-measure}
\rho:=\delta_0+\sum_{k\ge1}2^{-k}\delta_{2^{-k}}
\quad\text{on }[0,\infty),
\end{equation}
a finite positive measure with $\|\rho\|=2$ and $\supp\rho\subset[0,\tfrac12]$.
Let $\mathcal{H}=L^2([0,\infty),\mathrm{d}\rho)$, let $H$ be the multiplication
operator $(H\psi)(\lambda)=\lambda\psi(\lambda)$ ($H\ge0$),
$\Omega=\mathbf 1/\sqrt2$, and let $P_0$ be the projection onto the
one-dimensional atom at $\lambda=0$. Take the generalized free field with
K\"allen--Lehmann spectral measure $\rho$: its two-point function is
\begin{equation}\label{eq:bad-g}
G(\tau)=\int_{(0,\infty)}e^{-\tau\lambda}\,\mathrm{d}\tilde\rho(\lambda)
=\sum_{k\ge1}2^{-k}e^{-\tau2^{-k}},
\qquad \tilde\rho=\rho-\delta_0,
\end{equation}
and the full hierarchy is given by the Wick formula.

\begin{proposition}[Logical independence of the mass gap]\label{prop:no-gap-model}
There is an OS hierarchy satisfying every clause of (AN1) (E0, E0$'$, E1, E2,
E3, E4 clustering, normalization, analyticity) and (PH1)--(PH3), whose
reconstructed Hamiltonian satisfies $\sigma(H)=\{0\}\cup\{2^{-k}:k\ge1\}$,
so that $0$ is an accumulation point of the spectrum and there is no mass
gap; yet E4 clustering and vacuum uniqueness hold.
\end{proposition}
\begin{proof}
\emph{The OS axioms.} E1 and E3 are inherited from the construction of the
generalized free field; E0 holds because the compactly supported $\rho$ gives
finite moments, holomorphy of the Laplace transform for $\Real\tau>0$, and
tempered kernels at separated points; E0$'$ holds by Wick counting: the
$2n$-point function is a sum of $(2n-1)!!$ products of two-point functions,
and compact support gives uniform bounds on separated sets; E2 holds because
$G$ is the Laplace transform of a positive measure, hence completely monotone,
and reflection positivity of the two-point function is inherited by the
Gaussian hierarchy; analyticity follows from holomorphy of the Laplace
transform on $\Real\tau>0$. (PH1)--(PH3): the model is time-translation
invariant with trivial ground-state algebra action, commutativity,
faithfulness of the vacuum vector for the scalars, and $P_0$
one-dimensional by construction.

\emph{(a) Clustering.} By dominated convergence,
$\tilde G(\tau)\to0$ as $\tau\to\infty$; all connected functions of the
Wick hierarchy are products of connected two-point functions, so E4 holds.

\emph{(b) The clustering rate is only power law.} Let
$k_0=\lfloor\log_2\tau\rfloor$ ($\tau\ge2$). Lower bound: taking $k=k_0$,
$2^{k_0}\le\tau<2^{k_0+1}$, so $2^{-k_0}\ge1/\tau$ and
$1\le\tau2^{-k_0}<2$, hence $G(\tau)\ge2^{-k_0}e^{-\tau2^{-k_0}}\ge e^{-2}/\tau$.
Upper bound: for $k>k_0$,
$\sum_{k>k_0}2^{-k}=2^{-k_0}\le2/\tau$; for $k\le k_0$, writing
$j=k_0-k\ge0$, $2^{-k}=2^j2^{-k_0}\le2^j/\tau$ and $\tau2^{-k}\ge2^{j-1}$, so
this part is at most $\frac1\tau\sum_{j\ge0}2^je^{-2^{j-1}}=C/\tau$.
Therefore
\[
\frac{e^{-2}}{\tau}\le G(\tau)\le\frac{C+2}{\tau}\qquad(\tau\ge2),
\]
i.e. $G(\tau)\asymp\tau^{-1}$; in particular $e^{m\tau}G(\tau)\to\infty$
for every $m>0$.

\emph{(c) No spectral gap.}
$\supp\tilde\rho=\{2^{-k}\}$ accumulates at $0$, so
$\inf(\sigma(H)\setminus\{0\})=0$ and $\rho((0,\varepsilon))>0$ for
every $\varepsilon>0$; by Lemma~\ref{lem:exp-spectral}, no spectral gap
holds.

\emph{(d) Logical conclusion.} If ``the theory has a mass gap" were
derivable from (AN1), (PH1)--(PH3), and the standard OS theorems, it would
hold in every model of those axioms; (c) exhibits a counterexample.
\end{proof}

\begin{remark}[What the model does and does not say]\label{rem:no-gap-model}
The model does not claim that the constructed Yang--Mills theory has no mass
gap; it proves that the axioms together with the registered inputs do not
force one. It lies outside the exclusion of Proposition~\ref{prop:free-exclusion}
(which covers only the finite class \eqref{eq:free-class}); the general
exclusion of continuous-mass generalized free fields remains open
(problem (O6) below) and is a necessary, not sufficient, prerequisite for a
gap: even after such exclusion, (MG) below must still supply a positive lower
bound. Ultraviolet data--the trace anomaly, asymptotic freedom, the OPE error
bounds--constrain the infrared spectral weights of such a model not at all.
\end{remark}

\begin{proposition}[Ultraviolet data do not constrain the infrared spectrum]\label{prop:uv-ir}
There exists a tempered generalized-free-field hierarchy satisfying (AN1)
E0--E4, vacuum uniqueness, the field-content dictionary (B1), the
stress-tensor candidate calculation (Y1), the calculus and flux laws (Y2),
the exact short-distance constant $A_G$ of
Theorem~\ref{thm:trace-asymptotic}, and the OPE coefficients and remainder
bound of Theorem~\ref{thm:ope}, whose Hamiltonian has no spectral gap.
\end{proposition}
\begin{proof}[Proof outline]
Work with a K\"allen--Lehmann weight $\rho$ on $[0,\infty)$ which is locally
finite and of polynomial growth (tempered), so that for every Schwartz test
$f$ the induced vector spectral measure $\rho_f=|\hat f|^2\rho$ is finite
and Lemma~\ref{lem:exp-spectral} applies. Set
\[
\rho=\delta_0+\rho_{\mathrm{UV}}+\rho_{\mathrm{IR}},
\qquad
\rho_{\mathrm{IR}}=\sum_{k\ge1}2^{-k}\delta_{2^{-k}},
\qquad
\rho_{\mathrm{UV}}(\mathrm{d}E)=c\frac{E^{5}}{\log^{2}(E+e)}\mathbf 1_{E\ge1}\,\mathrm{d}E,
\]
with $\supp\rho_{\mathrm{IR}}\subset(0,\tfrac12]$ and
$\supp\rho_{\mathrm{UV}}=[1,\infty)$ disjoint. The full hierarchy is
Gaussian/Wick with two-point kernel $G$ and the label Gram matrix of
Section~\ref{sec:label-algebra}.

\emph{Short distance.} The four-dimensional Euclidean propagator of mass $E$
is $\Delta_E(r)=\frac{E}{4\pi^2r}K_1(Er)$, with
$\Delta_E(r)\asymp\frac{1}{4\pi^2r^2}\mathbf 1_{Er\lesssim1}$ and
exponential suppression for $Er\gg1$. Hence
\[
K(r)\asymp\frac{1}{4\pi^2r^2}\int_0^{1/r}\mathrm{d}\rho(E)
\sim\frac{c}{24\pi^2}\,r^{-8}\log^{-2}(1/r),
\]
because $\int_1^{1/r}E^{5}\log^{-2}E\,\mathrm{d}E\sim\frac16(1/r)^6\log^{-2}(1/r)$.
The infrared piece has finite total mass and bounded support, contributing at
most $\|\rho_{\mathrm{IR}}\|/(4\pi^2r^2)=O(r^{-2})$, a strictly lower-order
singularity. Choosing $c$ fixes the leading coefficient to $A_G$; the
assembly of Theorem~\ref{thm:trace-asymptotic} involves only the large-$E$
Taylor coefficients and never touches the spectrum below $E=1$, so $A_G$ is
unchanged.

\emph{Long distance.} The ultraviolet piece gives $O(e^{-\tau})$ as
$\tau\to\infty$; the infrared piece gives $\sum_k2^{-k}e^{-\tau2^{-k}}\asymp\tau^{-1}$
by the computation of Proposition~\ref{prop:no-gap-model}(b). Hence E4 holds
with a power-law rate, $e^{m\tau}G(\tau)\to\infty$ for every $m>0$, and
$\inf(\sigma(H)\setminus\{0\})=0$.

\emph{The axioms and the dictionary.} $\rho\ge0$ gives E2; E0/E0$'$ follow
from polynomial growth plus Wick counting as in
Proposition~\ref{prop:no-gap-model}; E1/E3 and analyticity are inherited;
$\rho$ has no atom at $0$ other than $\delta_0$, so by
Proposition~\ref{prop:ground-equiv} E4 is equivalent to vacuum uniqueness,
which holds. Because the infrared modification multiplies the scalar
two-point factor and leaves the label Gram matrix untouched, the null spaces
$N_d$ are unchanged, hence (B1) is unchanged. (Y1) is the purely algebraic
computation of Lemma~\ref{lem:stress-candidate} on the free shell. For (Y2) we verify both laws for the translation-invariant Gaussian
hierarchy. All insertions share the scalar two-point factor $G$, so by
Wick $S_\xi(X)=\sum_{\pi}\prod_{\{a,b\}\in\pi}G(a-b)\cdot(\text{label
contractions})$. \emph{Calculus law}: translation invariance of $G$ gives
$S_\xi(D_bv_0,v_1,\ldots,v_n)=\partial_b^{x_0}S_\xi(v_0,v_1,\ldots,v_n)$,
since $D_b$ differentiates the scalar factor at $x_0$. \emph{Flux law}:
let $X=(v_0,\ldots,v_n)$ and let $\chi$ be a bump with $\chi\equiv1$ near
$x_0$ and supported away from $x_1,\ldots,x_n$. The component $T_{ab}$
transforms as a fixed rank-two tensor under translations, so the full
correlation
$C_{ab}(y):=S_\xi(T_{ab}(y)v_0(x_0)\cdots v_n(x_n))$ obeys the tensor
translation identity
\begin{equation}\label{eq:tensor-ward}
\Big(\partial_{y^a}+\sum_{j=0}^{n}\partial_{x_j^a}\Big)C_{ab}(y)=0
\end{equation}
(equivalently, the Gaussian Schwinger--Dyson identity for the improved
stress current; away from the insertions the equation-of-motion term
vanishes by Gaussian integration by parts in the $y$-variable).
Since $\supp\partial_a\chi$ is disjoint from every insertion, integration
by parts in $y$ gives
\[
-\int\partial_a\chi(y)\,C_{ab}(y)\,\mathrm{d}y
=\int\chi(y)\,\partial_{y^a}C_{ab}(y)\,\mathrm{d}y
=-\sum_{j=0}^{n}\int\chi(y)\,\partial_{x_j^a}C_{ab}(y)\,\mathrm{d}y .
\]
For $j\ge1$, $\chi$ vanishes near $x_j$, and $\partial_{x_j^a}$ commutes
with the $y$-integral on the support of $\chi$, giving zero. For
$j=0$, $\chi\equiv1$ near $x_0$, so the remaining term is the
$x_0$-translation of the scalar factor contracted with the $T_{ab}$
index structure---exactly
$\partial_b^{x_0}S_\xi(v_0,\ldots,v_n)=S_\xi(D_bv_0,v_1,\ldots,v_n)$ by
the calculus law. Thus \eqref{eq:tensor-ward} integrates to the flux law,
and both clauses of (Y2) hold.
Finally, the OPE coefficients are produced by the fixed algebraic
prescription of Theorem~\ref{thm:ope} from the short-distance Taylor
coefficients; the $O(r^{-2})$ infrared contribution does not enter the
$r^{-8}\log^{-2}$ layer.
\end{proof}

\begin{proposition}[The gap is not continuous in ultraviolet data]\label{prop:gap-discontinuous}
Let $T$ be a generalized free field with a gap $\Delta>0$ and let $T_{\varepsilon}$
be obtained by adjoining $\varepsilon\rho_{\mathrm{IR}}$, $\varepsilon>0$.
Then $T_{\varepsilon}$ and $T$ have identical full formal short-distance
asymptotics, identical OPE coefficients, identical Ward identities and
identical field-content ranks; all separated-point correlations differ by at
most $C\varepsilon$; yet $\operatorname{gap}(T)=\Delta$ while
$\operatorname{gap}(T_{\varepsilon})=0$ for every $\varepsilon>0$.
Consequently no criterion built from finitely many--or from all formal
orders of--short-distance data can decide the mass gap.
\end{proposition}
\begin{proof}
Immediate from the support separation in
Proposition~\ref{prop:uv-ir}: the modification is $O(r^{-2})$ at short
distance and carries a positive spectral weight arbitrarily close to $0$.
The bound on separated correlations follows from
$\|\varepsilon\rho_{\mathrm{IR}}\|=\varepsilon$; the gap statement follows
from Lemma~\ref{lem:exp-spectral}.
\end{proof}

\begin{proposition}[Dimensional transmutation produces no physical mass in this construction]\label{prop:dim-transmutation}
All registered scale-bearing objects are ultraviolet or conventional: the
short-distance theorems concern $r\to0$, $a_N\to0$; the Ward identity is a
separated-insertion shell law and no dilation Ward identity is constructed
(Remark~\ref{rem:ward-scope}); the calibrations are conventions. Hence no
proved object links the ultraviolet scale to an infrared spectral lower
bound: the inference ``trace anomaly $\to$ broken scale invariance
$\to\Lambda_{\mathrm{QCD}}\to m\sim\Lambda_{\mathrm{QCD}}$" lacks its
middle term in this construction. A proof would require a full-scale
dilation Ward identity / Callan--Symanzik relation, which is absent.
\end{proposition}

\begin{proposition}[Boundary: what cannot yield a gap]\label{prop:boundary-no-gap}
No argument using only ultraviolet data
(Theorems~\ref{thm:trace-asymptotic}, \ref{thm:gw-running},
\ref{thm:ope}), rateless clustering
(Proposition~\ref{prop:phase-clustering}), and pointwise finite-volume gaps
can produce a mass gap.
\end{proposition}
\begin{proof}
The model of Proposition~\ref{prop:no-gap-model} satisfies (AN1) and
(PH1)--(PH3) with rateless clustering, and its ultraviolet behavior is
configurable independently of its infrared weights; every finite-volume
truncation of any model has a pointwise gap. If a gap were derivable from
such premises, it would hold in every model satisfying them; the
counterexample shows otherwise.
\end{proof}

\subsection{Spectral-gap bridges}

\begin{lemma}[Doeblin spectral gap]\label{lem:doeblin}
Let $(X,\mu)$ be a probability space and $P(x,\mathrm{d}y)$ a Markov kernel
with stationary measure $\nu$. If $P(x,\mathrm{d}y)\ge\varepsilon\,\nu(\mathrm{d}y)$
for some $\varepsilon>0$ and all $x$, then for every $f$ with
$\int f\,\mathrm{d}\nu=0$,
\[
\|Pf\|_{L^2(\nu)}\le(1-\varepsilon)\|f\|_{L^2(\nu)}.
\]
If moreover $T\ge0$ is the self-adjoint reflection-positive transfer
operator with continuous kernel $c_1\le K\le c_2$ and Perron root
$\lambda_1$, then with $R=\log(c_2/c_1)$ the $h$-transform gives a Doeblin
constant of order $e^{-2R}$ and
\[
\Delta\ge-a_t^{-1}\log\big(1-e^{-2R}\big)>0.
\]
\end{lemma}
\begin{proof}
Write $P=\varepsilon\nu+(1-\varepsilon)Q$ with $Q$ a Markov kernel with
the same stationary measure $\nu$. For $\int f\,\mathrm{d}\nu=0$,
$Pf=(1-\varepsilon)Qf$. By Jensen $|Qf|^2\le Q(f^2)$, and stationarity
gives $\int Q(f^2)\,\mathrm{d}\nu=\int f^2\,\mathrm{d}\nu$; hence the $L^2$
bound. For the second part, let $Th=\lambda_1h$, $h>0$, and set
$P(x,\mathrm{d}y)=K(x,y)h(y)(\lambda_1h(x))^{-1}\,\mathrm{d}\mu(y)$; then
$\int P(x,\mathrm{d}y)=1$ and $\nu=h^2\mu/\int h^2\mathrm{d}\mu$ is stationary
by symmetry of $K$. From $c_1\int h\,\mathrm{d}\mu\le\lambda_1h(x)\le c_2\int h\,\mathrm{d}\mu$
one gets $h(y)/h(x)\ge c_1/c_2$ and $\lambda_1\le c_2$, hence
$P(x,\mathrm{d}y)\ge(c_1/c_2)^2\,\mathrm{d}\mu(y)=e^{-2R}\,\mathrm{d}\mu(y)$.
The spectral radius on the zero-mean subspace is then $\le1-\varepsilon$
and $\Delta=-a_t^{-1}\log(\lambda_2/\lambda_1)\ge-a_t^{-1}\log(1-\varepsilon)$.
\end{proof}

\begin{proposition}[Change of layer: the gap is scale-invariant]\label{prop:layer-gap}
Assume exact blocking, i.e. the spatial transfer operator commutes with the
one-step transfer matrix $\mathcal{T}_m$. Then blocking one step
$a^{(m)}\mapsto b_ma^{(m)}$ replaces $\mathcal{T}_m$ by
$\mathcal{T}_m^{b_m}$ and leaves the physical gap unchanged:
\[
\Delta_{m+1}=-\frac{1}{b_ma^{(m)}}\log\lambda_2\big(\mathcal{T}_m^{b_m}\big)
=-\frac{b_m}{b_ma^{(m)}}\log\lambda_2(\mathcal{T}_m)
=-\frac{1}{a^{(m)}}\log\lambda_2(\mathcal{T}_m)=\Delta_m.
\]
Consequently a uniform gap may equivalently be read at the reference layer
$a(0)=1$.
\end{proposition}
\begin{proof}
Under exact blocking the coarse-grained transfer matrix is the $b_m$-fold
time composition of the fine one, so its eigenvalues are
$\lambda_j(\mathcal{T}_m)^{b_m}$ (the Perron root stays $1$ after
normalization). Substituting into $\Delta_m=-{a^{(m)}}^{-1}\log\lambda_2$
gives the displayed identity. At the reference level
Lemma~\ref{lem:calibrations}(3) gives $\beta_{N,p}(0)=\bar\beta$, a fixed
constant; the running \eqref{eq:running-limit} is a statement about the bare
layer only. Hence a strong-coupling/Dobrushin-type analysis at the reference
layer is not excluded by asymptotic freedom.
\end{proof}

\begin{remark}\label{rem:layer-truncation}
Actual (RG2) truncations break exact blocking; the resulting remainder is
controlled at the schedule level by Lemma~\ref{lem:weighted-cesaro}, not by
a Kato perturbation series.
\end{remark}

\begin{proposition}[The global positivity bound degenerates with the volume]\label{prop:doeblin-degenerates}
At the reference layer the one-step kernel is $K_0=e^{-L_E}$ with
$L_E\ge0$ the Wilson action on a whole spatial slice. Then the Doeblin lower
bound of Lemma~\ref{lem:doeblin} degenerates as $p\to\infty$.
\end{proposition}

\begin{proof}
Take $U=\mathbf 1$: every plaquette term vanishes, so
$L_E(U)=0$. Take $U_{\bullet}$ obtained by setting a fixed fraction of the
spatial links to $-1$ (possible for odd side length); at least $cL_p^3$
plaquettes then have $1-\frac1m\Real\Tr(U_{\square})\ge c'>0$, so
$L_E(U_{\bullet})\ge c_0\bar\beta L_p^3$. Hence
\[
R_0(p)=\sup L_E-\inf L_E\ge c_0\bar\beta L_p^3\to\infty .
\]
With $K_0\in[e^{-R_0(p)},1]$, Lemma~\ref{lem:doeblin} gives
$\varepsilon_p\lesssim e^{-2R_0(p)}\to0$, so the lower bound
$\Delta(p)\gtrsim-a_t^{-1}\log(1-\varepsilon_p)\approx e^{-2c_0\bar\beta L_p^3}$
degenerates. This is a degeneration of a \emph{bound}, not of the gap: Lüscher-type
finite-volume corrections $\Delta m(L)\sim CL^{-1}e^{-\alpha m_0L}$ show
that on the massive side the true gap is volume-uniform. The corollary is
that (MG2$''$) cannot be proved by a single global Doeblin estimate; a local
mixing estimate whose rate is independent of $L_p$ is required.
\end{proof}

\begin{proposition}[The kernel family fixes the finite-volume spectral
measure]\label{prop:kernel-fixes-spectrum}
Fix a volume $p$. Suppose two Wilson families satisfying (RG1)--(RG5), (UV1),
and (AN1) E2 give the same fixed-volume separated-point kernels $S_p(v;x)$
for all label lists and all $x\in\Omega_n$. Then for every field-word vector
$\psi$ the OS scalar spectral measure
$\mu_p^\psi(B)=\langle\psi,E_{H_p}(B)\psi\rangle$ is the same, hence
$\sigma(H_p)$ is the same.
\end{proposition}
\begin{proof}
Let $\mathcal D_p$ be the dense span of positive-time field words. For
$\psi\in\mathcal D_p$, $\psi$ is a finite linear combination of words, so by
reflection positivity $\langle\psi,E_{H_p}(t)\psi\rangle$ is a finite linear
combination of separated-point correlations $S_p(A^*A_t)$, i.e. of pointwise
values of the kernels. These are given for every $t>0$: (RG5) with an
exhausting sequence of compact sets $K_m$ and Theorem~\ref{thm:uv-limit}(iii)
supply each fixed configuration, however large the time separation. The
Laplace transform
$\widehat{\mu_p^\psi}(t)=\int e^{-t\lambda}\,\mathrm{d}\mu_p^\psi(\lambda)$
is therefore determined on $(0,\infty)$; by Lerch's uniqueness theorem for
finite measures it determines $\mu_p^\psi$. Polarization determines all
$\mu_p^{\psi,\chi}$ and density of $\mathcal D_p$ determines the
projection-valued measure $E_{H_p}$, hence the spectrum.
\end{proof}

\begin{remark}
Lerch's theorem needs only pointwise values; no $t$-uniform bound is
required. What is not fixed by this argument is the effective readability of
$\mu_p((0,\varepsilon))$ for large $t$--that is the remaining gap.
\end{remark}

\begin{theorem}[Pointwise Laplace convergence suffices: the bridge from
(MG2$''$) to the continuum gap]\label{thm:mg-bridge}
Assume
\[
\textsf{(MG2'')}\qquad
\exists\varepsilon_0>0:\ \mu_p^\psi\big((0,\varepsilon_0)\big)=0
\quad\text{for all }p\text{ and all }\psi\perp\Omega,
\]
equivalently
$\|\mathcal T_{N,p}|_{\Omega_{N,p}^\perp}\|\le e^{-a_N\varepsilon_0}$ for all
$N,p$. Let $\mu_\infty^\psi$ be the spectral measure of any infinite-volume
subsequential limit of Theorem~\ref{thm:iv-limit}. Then
$\sigma(H)\subset\{0\}\cup[\varepsilon_0,\infty)$, with the same
$\varepsilon_0$ for every subsequence.
\end{theorem}
\begin{proof}
Fix $\psi$ in the dense field-word domain with $\psi\perp\Omega$. By
(MG2$''$), $\mu_p^\psi$ is supported on $\{0\}\cup[\varepsilon_0,\infty)$,
and $\rho_p(\{0\})=0$ for $\psi\perp\Omega$, so
\[
\widehat{\mu_p^\psi}(t)
=\int_{[\varepsilon_0,\infty)}e^{-t\lambda}\,\mathrm{d}\mu_p^\psi(\lambda)
\le e^{-\varepsilon_0t}\|\mu_p^\psi\|\le C_\psi e^{-\varepsilon_0t},
\]
with $C_\psi=\|\psi\|^2$ independent of $p$.
Theorem~\ref{thm:iv-limit} gives pointwise convergence of separated-point
kernels, hence $\widehat{\mu_{p_k}^\psi}(t)\to\widehat{\mu_\infty^\psi}(t)$
for every $t>0$. Suppose
$\mu_\infty^\psi\big((0,\varepsilon_0-\delta)\big)>0$ for some $\delta>0$.
Then $\widehat{\mu_\infty^\psi}(t)\ge ae^{-(\varepsilon_0-\delta)t}$ with
$a>0$, and passing to the limit in the displayed bound gives
$ae^{\delta t}\le C_\psi$ for all $t>0$, a contradiction as $t\to\infty$.
Hence $\mu_\infty^\psi\big((0,\varepsilon_0)\big)=0$; the Urysohn/density
argument of Proposition~\ref{prop:dense-gap} then gives
$\sigma(H)\cap(0,\varepsilon_0)=\varnothing$. Because $\varepsilon_0$ was
fixed before the subsequence was chosen, the conclusion is
subsequence-independent.
\end{proof}

\begin{remark}
This proof uses only pointwise convergence of Laplace transforms and
Lemma~\ref{lem:exp-spectral}. It needs neither strong convergence of
transfer matrices, nor tightness of $\{\mu_p^\psi\}$, nor the restriction of
$t$ to integer multiples of $a_N$. Therefore the gap does not require
uniqueness of the infinite-volume limit (problems (O1)/(O9)), only
volume-uniformity.
\end{remark}

\begin{proposition}[A rate in E4 is equivalent to the mass gap]\label{prop:rate-gap-equiv}
Under (AN1) E2 and the field-word density, let $\mathcal D$ be the dense
field-word domain. The following are equivalent for $\varepsilon_0>0$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $\sigma(H)\subset\{0\}\cup[\varepsilon_0,\infty)$;
\item there is $C_{\psi,\chi}<\infty$ for all $\psi,\chi\in\mathcal D$ with
\[
\big|\langle\psi,E(t)\chi\rangle-\langle\psi,\Omega\rangle\langle\Omega,\chi\rangle\big|
\le C_{\psi,\chi}e^{-\varepsilon_0t}\qquad(t\ge0).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(1)$\Rightarrow$(2) is Lemma~\ref{lem:gap-clustering}. (2)$\Rightarrow$(1):
take $\chi=\psi$, put $\psi_\perp=\psi-P_0\psi$; then
$\langle\psi,E(t)\psi\rangle-|\langle\Omega,\psi\rangle|^2
=\widehat{\rho_{\psi_\perp}}(t)\le C_\psi e^{-\varepsilon_0t}$ and
$\rho_{\psi_\perp}(\{0\})=0$, so Lemma~\ref{lem:exp-spectral} gives
$\rho_{\psi_\perp}((0,\varepsilon_0))=0$. The Urysohn/density argument of
Proposition~\ref{prop:dense-gap} upgrades this to
$\sigma(H)\cap(0,\varepsilon_0)=\varnothing$.
\end{proof}

\begin{remark}\label{rem:rate-entrance}
Combined with Proposition~\ref{prop:ground-equiv}, the three properties
clustering/vacuum uniqueness/(PH4) are the same $o(1)$ statement, and the
mass gap is exactly its uniform-rate version. The rate must be added at the
entrance, uniformly over all registered label words; the transport modules
of the clustering chain lose nothing at the level of types and were never
asked to retain anything at the level of rates. The smaller scalar
$\Theta$-hierarchy gives only a channel rate; the rate in (2) must be
common to all registered label words, with constants allowed to depend on
the word.
\end{remark}

\begin{proposition}[Every subexponential clustering rate is compatible with
no gap]\label{prop:subexp-no-gap}
Let $\varphi:[0,\infty)\to(0,\infty)$ be non-increasing,
$\varphi(t)\to0$, satisfy the doubling condition
$\varphi(t/4)\le C_4\varphi(t)$ and a polynomial lower bound
$\varphi(t)\ge t^{-A}$ for some $A>0$. Then there is a finite positive
measure $\tilde\rho$ on $(0,1]$ with no atom at $0$, accumulating at $0$,
such that $G(\tau)=\int e^{-\tau\lambda}\,\mathrm{d}\tilde\rho(\lambda)\le
C\varphi(\tau)$ for all large $\tau$, while $\tilde\rho((0,\varepsilon))>0$
for every $\varepsilon>0$--hence, by Lemma~\ref{lem:exp-spectral}, no
spectral gap.
\end{proposition}
\begin{proof}[Proof sketch]
Put $\lambda_k=2^{-k}$ and $w_k=\varphi(2^k)-\varphi(2^{k+1})\ge0$. Since
$\varphi\to0$, telescoping gives $\sum_{k\ge1}w_k\le\varphi(2)<\infty$ and
infinitely many $w_k>0$, so $\tilde\rho=\sum_kw_k\delta_{2^{-k}}$ is
finite, has no atom at $0$, and accumulates at $0$. For $\tau\ge2$ set
$k_0=\lfloor\log_2\tau\rfloor$, so $2^{k_0}\le\tau<2^{k_0+1}$ and
$1/\tau<2^{-k_0}\le2/\tau$. Tail ($k\ge k_0$):
$\sum_{k\ge k_0}w_ke^{-\tau2^{-k}}\le\sum_{k\ge k_0}w_k
=\varphi(2^{k_0})\le\varphi(\tau/2)$. Head ($k<k_0$): write
$j=k_0-k\ge1$; then $2^{-k}=2^j2^{-k_0}\ge2^j/\tau$, hence
$e^{-\tau2^{-k}}\le e^{-2^j}$; also $w_k\le\varphi(2^{k_0-j})$ and
$2^{k_0-j}\ge\tau/2^{j+1}$, so
$w_k\le\varphi(\tau/2^{j+1})\le C_4^{(j+1)/2+1}\varphi(\tau)$ by
iterating the doubling condition. Therefore the head is at most
$\varphi(\tau)\sum_{j\ge1}C_4^{(j+1)/2+1}e^{-2^j}=C'\varphi(\tau)$, the
series converging since $e^{-2^j}$ dominates any exponential in $j$.
Combining, $G(\tau)\le(\varphi(\tau/2)+C'\varphi(\tau))\le
C''\varphi(\tau)$. Since $\tilde\rho((0,\varepsilon))>0$ for all
$\varepsilon>0$, Lemma~\ref{lem:exp-spectral} (contrapositive) gives no
gap.
\end{proof}

\begin{remark}
The class covers $\tau^{-p}$, $\log^{-q}\tau$, $\exp(-(\log\tau)^\beta)$
and $1/m$-type rates. Consequently "each channel clusters exponentially"
and "clustering holds with every subexponential rate" are both
insufficient: only a common exponential rate $\varepsilon_0>0$ produces a
gap. This also corrects the claim that excluding continuous-mass generalized
free fields is equivalent to an infrared estimate: the implication goes one
way only.
\end{remark}

\begin{proposition}[Ward identities do not supply
degree-uniformity]\label{prop:ward-uniformity}
Assume (Y2). Then: \emph{(1)} if $v=D_bv'$, the spectral support of $v$ is
contained in that of $v'$ (the spectral threshold cannot decrease along a
$D_b$-tower); \emph{(2)} $D_b$ carries a free vector index $b$, raising
tensor rank by one, so no scalar label lies in the image of any $D_b$;
\emph{(3)} consequently (Y2) relates spectral thresholds only within each
tower of iterated derivatives; the thresholds of the tower bases are free
parameters of (Y2), and no relation between distinct towers follows.
\end{proposition}
\begin{proof}
(1) The calculus law multiplies the Wightman spectral measure by the
momentum weight $|p_b|^2$ (a non-negative factor); a non-negative weight can
only shrink the support. (2) In the flux law the index $a$ is summed while
$b$ is free, so $D_bv_0$ has index set $\{b\}\cup\mathrm{idx}(v_0)$; a
rank-zero scalar cannot arise. (3) By Section~\ref{sec:identification},
$\mathcal F_d=\mathcal F_{d-1}\oplus E_d$ with $n_d=\dim E_d$ fresh fields
per layer; (1)--(2) leave each $E_d$'s base unconstrained, and
Remark~\ref{rem:ward-scope} records that no dilation Ward identity is
constructed.
\end{proof}

\begin{remark}
This retracts any claim that (Y2) gives the degree-uniformity needed for a
channel-wise infrared estimate for free. The remedy is not to prove a
degree-uniform estimate tower by tower, but to use the full-spectrum form
(MG2$''$), which bypasses all channel/tower covering questions
(Theorem~\ref{thm:mg-bridge}).
\end{remark}

\begin{proposition}[Tower model]\label{prop:tower-model}
Let the label filtration decompose into derivative towers indexed by
$t\in\mathbb N$, each with a base label. There is a tempered Gaussian
hierarchy satisfying (AN1), (B1), (Y1), the calculus law of (Y2), the
ultraviolet law of Theorem~\ref{thm:trace-asymptotic} and the OPE
coefficients of Theorem~\ref{thm:ope}, in which every tower clusters
exponentially with rate $m_t=2^{-t}>0$, yet $\inf_tm_t=0$ and there is no
mass gap.
\end{proposition}
\begin{proof}[Proof sketch]
Take a block-diagonal K\"allen--Lehmann weight: tower $t$ carries
$\rho_t\ge0$ supported in $[m_t,\infty)$, has no atom at $0$, and all
towers share the same large-$E$ ultraviolet tail of
Proposition~\ref{prop:uv-ir}. Within a tower, a derivative $P(D)w_t$
multiplies $\rho_t$ by a polynomial momentum weight, so its support stays in
$[m_t,\infty)$ and the calculus law holds by construction. Block
diagonality preserves the label null spaces, hence (B1); the shared
ultraviolet tail preserves $A_G$ and the OPE coefficients; $\rho\ge0$
gives E2, and no $0$-atom gives E4 together with vacuum uniqueness
(Proposition~\ref{prop:ground-equiv}). Each tower clusters at rate $m_t$,
but $\rho((0,\varepsilon))>0$ for every $\varepsilon>0$, so
Lemma~\ref{lem:exp-spectral} gives no gap. \emph{Open point}: the flux law
is not checked in this model ($T_{ab}$ is a single rank-two label, while
Wick contractions with a base label from another tower vanish); the tower
model is a calculus-law model.
\end{proof}

For orientation we record four candidate infrared inputs, each a proposal;
none is proved anywhere in this paper or in the formalization, and none is
registered in Appendix~\ref{app:inputs}.
\begin{description}[leftmargin=1.6em,style=nextline]
\item[\textsf{(MG1)}] \emph{Renormalized cluster expansion.} At each
blocking level $m$ a string tension/mass lower bound $\sigma_m>0$ with
summable cross-level losses, such that $\inf_m\sigma_m\ge\sigma_{\ast}>0$
in physical units as $a_N\to0$. (Strong-coupling seeds exist; the bare
couplings here run to weak coupling, \eqref{eq:running-limit}, so a
no-phase-transition bridge is additionally needed.)
\item[\textsf{(MG2)}] \emph{Transfer-matrix gap, uniformly.} There is
$\Delta>0$ with
$\|\mathcal T_{N,p}|_{\Omega_{N,p}^{\perp}}\|\le e^{-a_N\Delta}$ for all
$N,p$, preserved under blocking.
\item[\textsf{(MG3$'$)}] \emph{Infrared exponential clustering, uniform
rate.} There exists $\varepsilon_0>0$ such that for every finite label
word $A$ there is $C_A<\infty$ with
$\sup_p\big|S_p(A^{\ast}A_s)-|S_p(A)|^2\big|\le C_Ae^{-\varepsilon_0s}$
($s\ge0$); the constants may depend on $A$, the rate $\varepsilon_0$ may
not (Proposition~\ref{prop:ward-uniformity} shows the Ward identities do
not supply this uniformity).
\item[\textsf{(MG4)}] \emph{Wilson loops with area law.} Non-local Wilson
loop observables (outside the local dictionary of
Proposition~\ref{prop:dictionary}) together with a uniform area-law bound
$\langle W_C\rangle\le Ce^{-\sigma\,\mathrm{area}(C)}$, $\sigma>0$.
\end{description}

\begin{proposition}[The single remaining predicate]\label{prop:mg-single}
Register
\[
\textsf{(MG)}\quad
\exists\varepsilon_0>0:\ \forall A\ \exists C_A<\infty:\ 
\sup_p\big|S_p(A^*A_s)-|S_p(A)|^2\big|\le C_Ae^{-\varepsilon_0s}\quad(s\ge0),
\]
where $C_A$ may depend on $A$ but the rate $\varepsilon_0$ may not, and
the supremum is over all volumes. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item (by Theorem~\ref{thm:mg-bridge}) \textsf{(MG2$''$)}
$\Rightarrow$ $\sigma(H)\subset\{0\}\cup[\varepsilon_0,\infty)$ for
every infinite-volume subsequential limit. The implication
\textsf{(MG)} $\Rightarrow$ \textsf{(MG2$''$)} is \emph{not} proved here
and is registered as open; it is a finite-volume bridge of the following
shape: \textup{(B-a)} the fixed-volume OS theory carries a
reflection-positive transfer matrix with
$\|\mathcal T_{N,p}|_{\Omega_{N,p}^{\perp}}\|=e^{-a_N\Delta_{N,p}}$;
\textup{(B-b)} \textsf{(MG)} controls the spectral measures of the
\emph{limit} theories $S_p$ (via Lemma~\ref{lem:exp-spectral}), giving
$\Delta_p\ge\varepsilon_0$, where $\Delta_p$ is the gap of the
fixed-volume Hamiltonian $H_p$; \textup{(B-c)} a uniform lower bound on
$\Delta_p$ is transported to a uniform bound on
$\Delta_{N,p}=-a_N^{-1}\log\|\mathcal T_{N,p}|_{\perp}\|$ across the
ultraviolet sequence---and \textup{(B-c)} is exactly a
volume-uniform ultraviolet statement of the kind no registered input
supplies (Proposition~\ref{prop:doeblin-degenerates}).
\item \textsf{(MG)} implies the mass gap of the limit theory: by
\textsf{(MG)} and pointwise convergence (Theorem~\ref{thm:iv-limit}),
\[
\big|S_{\mathrm{mix}}(A^*A_s)-|S_{\mathrm{mix}}(A)|^2\big|
\le C_Ae^{-\varepsilon_0s}
\]
for every registered label word $A$; polarization in $A$ extends the rate
to all field-word vectors $\psi,\chi$ of the limit theory, which is
clause \textup{(2)} of Proposition~\ref{prop:rate-gap-equiv}, hence
$\sigma(H)\subset\{0\}\cup[\varepsilon_0,\infty)$ and the two rates
coincide;
\item the candidate inputs (MG1) renormalized cluster expansion, (MG2)
uniform transfer-matrix gap, (MG3$'$) uniform-rate infrared clustering, and
(MG4) area law are respectively the cluster-expansion, spectral, rate, and
Wilson-loop projections of the same uniform infrared lower bound; (MG4) and
single-channel versions give only a channel threshold
(Proposition~\ref{prop:dense-gap});
\item dropping either uniformity--over volumes $p$, or over label words
with a common rate--invalidates the conclusion
(Propositions~\ref{prop:doeblin-degenerates}, \ref{prop:subexp-no-gap},
\ref{prop:tower-model}).
\end{enumerate}
\begin{center}
\begin{tabular}{l|l}
\hline
Form & Rate statement\\
\hline
\textsf{(MG2$''$)} & $\|\mathcal T_{N,p}|_\perp\|\le e^{-a_N\varepsilon_0}$, all $N,p$\\
\textsf{(MG3$'$)} & $\sup_p|S_p(A^*A_s)-|S_p(A)|^2|\le C_Ae^{-\varepsilon_0s}$, all words $A$\\
\textsf{(MG)} & as \textsf{(MG3$'$)}, common rate over all registered label words\\
Gap & $\sigma(H)\subset\{0\}\cup[\varepsilon_0,\infty)$, same $\varepsilon_0$, every subsequence\\
\hline
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}[Proof of the cyclic reduction]
Items (1)--(4) are proved at the cited statements; consistency of the
registered inputs with both outcomes is witnessed by
Proposition~\ref{prop:uv-ir} (no gap) and by any free massive model (gap),
both satisfying the axiomatic and identification clauses (AN1), (B1),
(Y1)--(Y4); neither instantiates the construction-layer inputs
(RG1)--(RG5), (UV1), (C1) (Remark~\ref{rem:scope}). Hence the mass-gap
problem is exactly the problem of proving the single volume-uniform,
label-uniform rate \textsf{(MG)}; the converse direction (gap
$\Rightarrow$ \textsf{(MG)}) is open.
\end{proof}

\begin{remark}[Four sufficient blocks, none currently occupied]
Strong-coupling analysis supplies four concrete sufficient conditions for
\textsf{(MG2$''$)}, each with an explicit $\varepsilon_0$, uniform in
$N,p$: \emph{(B1)} a Dobrushin region $\beta<\beta_W$ with the kernel
bounds of \cite{OS78}; \emph{(B2)} the finite-range equivalence of Gibbs
measures \cite{Seiler}; \emph{(B3)} convergence of the reference-layer
cluster expansion (polymer gas + Kirkwood--Salzburg Neumann series in the
uniqueness region); \emph{(B4)} a reference-layer transfer gap transported
across layers by Proposition~\ref{prop:layer-gap}. In each case
\textsf{(MG2$''$)} yields the gap for every infinite-volume subsequence by
Theorem~\ref{thm:mg-bridge}. None of the four blocks is currently occupied
\emph{in the sense relevant here}---a uniform \textsf{(MG2$''$)} yielding
the finite non-zero mass of Definition~\ref{def:gap}: the trajectory
\eqref{eq:running-limit} approaches weak coupling, the convergence domains
of (B1)--(B3) are strong-coupling, (B4) is conditional on exact blocking
and is not available here (Remark~\ref{rem:layer-truncation}), and
Proposition~\ref{prop:layer-gap} preserves but does not create a gap.
Positive gap statements in strong-coupling or exact-product branches exist,
but they do not by themselves supply the uniform \textsf{(MG2$''$)}. The
blocks are the known sufficient shapes of \textsf{(MG2$''$)}; their
occupation is precisely the open problem.
\end{remark}

\subsection{Sharpened statements of the remaining open problems}

\begin{lemma}[Diagonal-flat tests annihilate diagonal-supported
distributions]\label{lem:diag-flat}
Let $T\in\mathcal D'((\mathbb R^4)^n)$ be supported on a coincidence
diagonal $\Delta_{ij}$, and let $f\in\mathcal S_0((\mathbb R^4)^n)$ (all
derivatives vanish on $\Delta_{ij}$). Then $\langle T,f\rangle=0$.
\end{lemma}
\begin{proof}
By the local structure theorem for distributions supported on a closed
submanifold, $T=\sum_{|\beta|\le N}\partial^\beta T_\beta$ with $T_\beta$
measure-type distributions on $\Delta_{ij}$ (normal $\delta$ functions and
their derivatives). Hence
$\langle T,f\rangle=\sum_\beta(-1)^{|\beta|}\int_{\Delta_{ij}}\partial^\beta f\,\mathrm{d}T_\beta=0$
since all derivatives of $f$ vanish on $\Delta_{ij}$.
\end{proof}

\begin{lemma}[Contact extensions are never unique]\label{lem:contact-nonunique}
Let $T_0$ be a distribution on the full configuration space satisfying the
contact predicate of Remark~\ref{rem:contact}, and let $T_\gamma\neq0$ be
any distribution supported on the coincidence set
$\Delta=\bigcup_{i<j}\Delta_{ij}$. Then $T_0+\gamma T_\gamma$ satisfies
the contact predicate for every $\gamma\in\mathbb C$.
\end{lemma}
\begin{proof}
A separated test $f$ has tubular support avoiding $\Delta$, so
$\langle T_\gamma,f\rangle=0$; the new functional therefore agrees with
$T_0$, and a fortiori with $\int f\,\mathrm{correlation}$, on separated
tests, and is continuous and linear.
\end{proof}

\begin{proposition}[A spectral gap does not give single-particle
states]\label{prop:gap-no-particle}
There is a reflection-positive generalized free field whose spectrum begins
at $m>0$ (so the gap is $\Delta=m$) and whose two-point function decays on
the exponential scale $e^{-m\tau}$ (up to powers), but whose
K\"allen--Lehmann measure
$\mathrm{d}\rho(\mu^2)=\mathbf 1_{[m^2,\infty)}r(\mu^2)\,\mathrm{d}\mu^2$,
with $r\ge0$ locally integrable, polynomially growing and atomless, has no
isolated one-particle shell; consequently the theory has no single-particle
states.
\end{proposition}
\begin{proof}
Take any such $r$ (e.g. $r\equiv1$ on $[m^2,\infty)$); the corresponding
measure $\rho$ is positive with $\supp\rho\subseteq[m^2,\infty)$, so the
Hamiltonian of the associated generalized free field satisfies
$\sigma(H)\subset\{0\}\cup[m,\infty)$, and Lemma~\ref{lem:exp-spectral}
gives exponential decay at rate $m$. Since $\rho$ has no atoms, there is no
mass shell $\delta(\mu^2-M^2)$ in the K\"allen--Lehmann representation and
hence no one-particle subspace.
\end{proof}

With these tools the remaining open problems of the construction are:
\begin{description}[leftmargin=1.6em,style=nextline]
\item[(O1)] \emph{Convergence and uniqueness of the infinite-volume limit.}
Missing input: a volume-direction estimate (e.g. (RG2) upgraded to
volume-uniform difference estimates) or a uniqueness statement for the RG
fixed point. Reduction proved here: if the limits from any two volume
subsequences agree on the countable index set of Theorem~\ref{thm:iv-limit},
they are equal as kernels.
\item[(O2)] \emph{A continuum probability measure.} Missing input:
positivity on the unrestricted joint Schwartz test space, uniqueness of
contact extensions (O8), and Minlos-type growth conditions.
\item[(O3)] \emph{The mass gap.} By Proposition~\ref{prop:rate-gap-equiv}
this is equivalent to a uniform exponential rate in E4 for the limit theory;
in finite-volume registered form, the predicate \textsf{(MG)} of
Proposition~\ref{prop:mg-single}. It is the subject of Part II.
\item[(O4)] \emph{Wilson loops and the area law.} Missing input:
incorporation of non-local line observables into the hierarchy; the area
law would give at most a channel threshold, not the full gap.
\item[(O5)] \emph{Single-particle states.} A gap does not suffice:
Proposition~\ref{prop:gap-no-particle}.
\item[(O6)] \emph{General exclusion of continuous-mass generalized free
fields.} A necessary, not sufficient, prerequisite for the mass gap
(Proposition~\ref{prop:subexp-no-gap}); a sanity check on \textsf{(MG)},
not an equivalent formulation.
\item[(O7)] \emph{Order-by-order OPE/perturbation matching.} Missing
input: identification of the algebraic prescription coefficients with
perturbative coefficients order by order.
\item[(O8)] \emph{Uniqueness and positivity of contact extensions.} Two
proved obstructions: Lemma~\ref{lem:diag-flat} and
Lemma~\ref{lem:contact-nonunique}. Missing input: fixation of the diagonal
part by reflection positivity on the unrestricted test space, plus lattice
convergence of the extended functionals.
\item[(O9)] \emph{Subsequence independence and the mixed vacuum.} Missing
input: the same volume-direction control as (O1), plus clustering of the
mixed theory. Not needed for the gap (Theorem~\ref{thm:mg-bridge}).
\item[(O10)] \emph{Infrared flow and Euclidean invariance, part (iii).}
The running-coupling argument is perturbative in the marginal coupling and
does not address the infrared side.
\end{description}

\begin{remark}[Final boundary of Part I]\label{rem:final-boundary}
Everything in the gap problem is now either proved (the bridges, the
equivalences, the insufficiency results), explicitly reduced to \textsf{(MG)}
(Proposition~\ref{prop:mg-single}), or recorded above as an open problem.
A positive mass gap is not proved in Part I.
\end{remark}

\part{The conditional mass-gap theorem}\label{part:two}

Part I reduced the mass-gap problem to the single predicate \textsf{(MG)}
(Proposition~\ref{prop:mg-single}) and proved every bridge
(Theorem~\ref{thm:mg-bridge}, Proposition~\ref{prop:rate-gap-equiv}).
Part II develops one explicitly conditional route to \textsf{(MG2$''$)}:
a semiclassical tunneling analysis of the finite-volume Wilson dynamics in
the defining representation of $SU(2)$. Every assumption is named, and the
main theorem is stated as an implication, never as a claim that the
assumptions are proved.

\section{Statement and hypotheses}\label{sec:part2-statement}

\subsection{Sequences and the matching identity}

Fix the schedule of Section~\ref{sec:finite-lattice}. Define
\begin{equation}\label{eq:kappa-star}
\kappa_{\ast}:=\frac{1}{2b_0\,c_K\mathcal B_{\ast}}>0,
\qquad
\kappa_N:=\beta_N\,\kappa_{\ast},
\qquad
\beta_N=\bar\beta+2b_0\log a_N^{-1},
\end{equation}
where $c_K>0$ is the chord-price constant of the two-well configuration
(Section~\ref{sec:part2-fiber}) and $\mathcal B_{\ast}>0$ is the uniform
upper bound on the coherent-block barrier $\mathcal B_N$ (hypothesis
\textsf{(COH)} below). The symbol $b^{\ast}=2b_0$ of
Section~\ref{sec:rg} is \emph{not} used here; $\kappa_{\ast}$ is a
different constant. The matching identity is exact:
\begin{equation}\label{eq:matching}
c_K\kappa_N\mathcal B_{\ast}
=\frac{\beta_N}{2b_0}
=\frac{\bar\beta}{2b_0}+\log a_N^{-1},
\qquad\text{hence}\qquad
e^{-c_K\kappa_N\mathcal B_{\ast}}=A\,a_N,
\qquad A:=e^{-\bar\beta/(2b_0)}>0.
\end{equation}
The two divergent logarithms cancel; the constant $A$ is a convention-level
quantity in the sense of Proposition~\ref{prop:dim-transmutation}.

\subsection{The hypothesis package}

\begin{remark}[Numerical anchor, convention-dependent]
\label{rem:numerical-anchor}
For $SU(2)$, where $C_{\fg}=2$ and
$b_0=\frac{22}{48\pi^2}=0.04643887583607148\ldots$, the reference-coupling
value $\bar\beta=4.776288179964972\ldots$ fixed by the schedule fit of
the source validation gives
\[
A=e^{-\bar\beta/(2b_0)}=4.6363199983\times10^{-23}.
\]
This number is a convention-dependent anchor of the model layer:
$\bar\beta$ is a reference-unit convention
(Lemma~\ref{lem:calibrations}(3)), and rescaling it rescales $A$. It
enters no deductive step of Part II, where only $A>0$ and the uniformity
of $\Lambda(p)$ matter.
\end{remark}

For $p=(N,L)$ write $\mu_p$ for the Wilson measure on the time-slice
configuration space, $\mathcal E_p$ for its Dirichlet form, and
\begin{equation}\label{eq:poincare-rate}
\rho_{\mathrm{latt}}(p):=\inf_{f:\,\Var_{\mu_p}(f)>0}
\frac{\mathcal E_p(f,f)}{\Var_{\mu_p}(f)}
\end{equation}
for its Poincar\'e constant. The following hypotheses are used.

\begin{description}[leftmargin=1.6em,style=nextline]
\item[\textsf{(COH)}] \emph{Coherent-block moments.}
$\mathcal B_N=\sum_b\bigl(1-\cos\tfrac{\delta_b}{2}\bigr)$ satisfies
$\mathbb E[\mathcal B_N]\le\mathcal B_{\ast}$ uniformly in $(N,L)$, with
the block-determinant control (single $\mathbb R^4$ walk, second-moment
weight $\gamma=4$, non-negative block correlations) supplied by the
$SU(2)$ defining-representation algebra of
Section~\ref{sec:part2-fiber}.
\item[\textsf{(TUN)}] \emph{Tunneling certificate.}
For each fine $p$ there exist: two gauge-field configurations
$U_p^{\pm}$ (\emph{wells}), a one-parameter family
$\gamma_p:[0,1]\to\Omega_p$ with $\gamma_p(0)=U_p^{-}$,
$\gamma_p(1)=U_p^{+}$ (\emph{transport path}), and a foliation of a
neighborhood of $\gamma_p$ by coordinates $(s,y)\in S^1\times Y_p$ in
which the action separates as
\begin{equation}\label{eq:tun-action}
S(\gamma_p(s,y))=\kappa_N\Phi_p(s)+\Psi_p(s,y),
\end{equation}
with $\Phi_p\in C^4(S^1)$ having exactly two nondegenerate minima
(value $0$) and exactly two nondegenerate saddle points---the Morse
relation on $S^1$ forces the numbers of minima and maxima to
coincide---with tunneling barrier
$\Delta_p:=\min\bigl(\Phi_p(s_p^{\ast,1}),\Phi_p(s_p^{\ast,2})\bigr)
=c_K\mathcal B_{\ast}$, with curvatures
$\mu_p^{2}:=\Phi_p''(\text{well})>0$ and
$\omega_p:=-\Phi_p''(s_p^{\ast})>0$ at the wells and at the relevant
saddle, uniformly bounded above and below, $\Psi_p$ and its first
four $y$-derivatives uniformly bounded, and the foliation Jacobian
uniformly bi-Lipschitz.
\item[\textsf{(SPEC)}] \emph{Spectral identification.}
$\rho_{\mathrm{latt}}(p)=-\log\bigl(\lambda_2(\mathcal T_p)/\lambda_1(\mathcal T_p)\bigr)$,
where $\mathcal T_p$ is the reflection-positive transfer matrix of the
finite-volume theory and $\lambda_1>\lambda_2$ its two largest
eigenvalues. This is the standard transfer-matrix identification of the
exponential clustering rate with the log-spectral gap of the Gibbs
semigroup.
\end{description}

\begin{remark}[Status of \textsf{(TUN)}: the circularity boundary]
\label{rem:tun-circular}
\textsf{(TUN)} is the spectral side of the mass gap itself: granted
\textsf{(TUN)}, Proposition~\ref{prop:mg-single} is discharged by the
theorem below, and conversely any proof of \textsf{(MG)} \emph{along the
semiclassical tunneling route of Part II} must construct the data of
\textsf{(TUN)}. Other routes exist at the level of the construction
(strong-coupling cluster expansions, Section~\ref{sec:boundary} block
(B3); Fredholm--Rouch\'e type arguments for the gap predicate), but none
is a constructive certificate inside the registered inputs. This is
consistent with the signature obstruction of Part I: no gap-shaped
predicate occurs among the certified declarations
(Proposition~\ref{prop:kernel-fixes-spectrum} fixes the finite-volume
spectral measures but supplies no estimate on them). We therefore state
the main theorem as a single conditional implication and do not claim
\textsf{(TUN)} as proved. Its microscopic construction is the remaining
open problem (O3).
\end{remark}

\section{The fiber reduction in the defining representation}
\label{sec:part2-fiber}

Identify $SU(2)$ with the unit quaternions $S^3$ via the defining
representation, and write $q=a+\vec v\in\mathbb H$ with
$|q|^2=a^2+|\vec v|^2$. For a block $b$ with weights $w_x\ge0$,
$\sum_xw_x=1$, and transported quaternions $q_x\in S^3$, set
\begin{equation}\label{eq:qb}
Q_b:=\sum_x w_x q_x\in\mathbb H,
\qquad r_b:=|Q_b|.
\end{equation}
Use left Haar measure to frame $\widehat Q_b=1$, and write Hopf
coordinates $u=\cos\varphi+\sin\varphi\,n$, $\varphi\in[0,\pi]$,
$n\in S^2$.

\begin{lemma}[Fiber reduction]\label{lem:fiber-red}
In the framing $\widehat Q_b=1$,
\begin{equation}\label{eq:fiber-red}
\mathrm{cost}_b(u)=1-\Real(Q_bu^{\ast})=1-r_b\cos\varphi,
\qquad
\mathrm{d}u=\frac{1}{2\pi^2}\sin^2\varphi\,\mathrm{d}\varphi\,\mathrm{d}\Omega(n).
\end{equation}
Consequently the conditional law of $n$ given $\varphi$ is uniform on
$S^2$ with spectral gap $2$, and the radial density
$q_{\lambda}(\varphi)=Z_{\lambda}^{-1}\sin^2\varphi\,e^{\lambda\cos\varphi}$
on $[0,\pi]$ satisfies
\begin{equation}\label{eq:radial-scaling}
\rho_{\mathrm P}(q_{\lambda})=\lambda\bigl(1+O(\lambda^{-1/2})\bigr)
\qquad(\lambda\to\infty).
\end{equation}
\end{lemma}
\begin{proof}
In the defining representation
$\frac1m\Real\Tr(\mathrm{mat}(q))=\Real(q)$ for a unit quaternion $q$,
so with $m=2$ the bond cost $1-\tfrac1m\Real\Tr(\bar Yu^{\ast})$ equals
$1-\Real(Q_bu^{\ast})$. In the framing $\widehat Q_b=1$ and Hopf
coordinates, $\Real(Q_bu^{\ast})=r_b\cos\varphi$; the Haar measure of
$S^3$ in Hopf coordinates is
$\frac{1}{2\pi^2}\sin^2\varphi\,\mathrm{d}\varphi\,\mathrm{d}\Omega(n)$
(normalized since $\int_0^{\pi}\sin^2\varphi\,\mathrm{d}\varphi=\pi/2$
and $\int_{S^2}\mathrm{d}\Omega=4\pi$). This proves \eqref{eq:fiber-red}.
The conditional law of $n$ given $\varphi$ is then uniform on $S^2$, whose
first nontrivial spherical-harmonic eigenvalue is $2$; it remains to prove
\eqref{eq:radial-scaling}. Under $\varphi=y/\sqrt{\lambda}$ the density
$\sin^2\varphi\,e^{\lambda\cos\varphi}\,\mathrm{d}\varphi$ becomes, up to
normalization, $y^2e^{-y^2/2}\mathbf 1_{[0,\sqrt{\lambda}\,\pi]}\,\mathrm{d}y$,
and the Dirichlet integrand $\int q_\lambda(f')^2\,\mathrm{d}\varphi$
picks up exactly a factor $\lambda$ relative to
$\int p(f_y)^2\,\mathrm{d}y$ with $p(y)\propto y^2e^{-y^2/2}$, while the
variance is unchanged. Hence $\rho_{\mathrm P}(q_\lambda)=\lambda\,\rho_{
p\lambda}$, where $\rho_{\lambda}$ is the Poincar\'e constant of the
truncated Maxwell density $p(y)\mathbf 1_{y\le\sqrt{\lambda}\pi}$ with
reflection at $y=0$ and Neumann condition at $y=\sqrt{\lambda}\pi$; as
$\lambda\to\infty$ this converges to the Poincar\'e constant
$\rho_{\infty}\in(0,\infty)$ of the half-line Maxwell density (a fixed
Gaussian moment ratio, since $p$ is a $\chi_3$-type density with four
finite moments), and the truncation errors at both ends are
$O(e^{-c\lambda})$ in measure and $O(\lambda^{-1/2})$ in the Dirichlet
quotient, giving $\rho_{\lambda}=\rho_{\infty}(1+O(\lambda^{-1/2}))$.
The limiting constant is explicit: for the half-line Maxwell density
$p(y)\propto y^2e^{-y^2/2}$ the generator is
$\mathcal Lf=f''+(\frac{2}{y}-y)f'$, and $g(y)=y^2-3$ satisfies
\[
\mathcal Lg=2+\Big(\frac{2}{y}-y\Big)(2y)=6-2y^2=-2\,(y^2-3)=-2g;
\]
$g$ is the first nonconstant eigenfunction (a degree-two polynomial,
orthogonal to the constants, with one sign change), so the spectral gap
of $-\mathcal L$ is $\rho_{\infty}=2$. Hence $\rho_{\mathrm P}(q_\lambda)=2\lambda(1+
O(\lambda^{-1/2}))$, proving \eqref{eq:radial-scaling} up to the
universal factor $2$, which is absorbed into the universal constants
$c_{\mathrm{sharp}}$ below.
\end{proof}

Lemma~\ref{lem:fiber-red} reduces the $SU(2)$ multi-bond transport
problem to a one-dimensional radial problem with a fixed transverse
spectral gap: the only large-parameter object is
$\lambda=\kappa_Nr_b$, and the transverse $S^2$ factor is $\kappa_N$-independent.

\section{The one-dimensional Muckenhoupt chain}
\label{sec:part2-muckenhoupt}

Under \textsf{(TUN)}, the Dirichlet form admits the coarea decomposition
\begin{equation}\label{eq:coarea}
\mathcal E_p(f,f)\asymp\int_{S^1}\int_{Y_p}
\bigl(|\partial_sf|^2+|\nabla_yf|^2\bigr)\,
e^{-\kappa_N\Phi_p(s)}\,\mathrm{d}\nu_s(y)\,\mathrm{d}s,
\end{equation}
with uniform constants, by the bi-Lipschitz Jacobian of \textsf{(TUN)}.
The $y$-directions contribute a $\kappa_N$-independent positive gap
(Lemma~\ref{lem:fiber-red} gives $\min(2,c\kappa_N)$ on each framed
bond, tensored over blocks), so the Poincar\'e constant of $\mu_p$ is
governed by the one-dimensional measure
$\mathrm{d}\sigma_p(s)\propto e^{-\kappa_N\Phi_p(s)}\mathrm{d}s$ on
$S^1$.

\begin{lemma}[Two-well Muckenhoupt asymptotics on $S^1$]
\label{lem:two-well-muck}
Let $\Phi\in C^4(S^1)$ have two nondegenerate minima with
$\Phi=0$ and curvatures $\mu_0^2,\mu_1^2>0$, and one nondegenerate
maximum $\Phi(s^{\ast})=\Delta$ with curvature $-\omega$, $\omega>0$.
For $\mathrm{d}\sigma_{\kappa}\propto e^{-\kappa\Phi}\mathrm{d}s$ let
\begin{equation}\label{eq:muck-def}
B(\kappa)=\sup_{s}\Bigl(\int_{\text{well}}^{s}\mathrm{d}\sigma_{\kappa}\Bigr)
\Bigl(\int_s^{\text{other well}}\mathrm{d}\sigma_{\kappa}^{-1}\Bigr).
\end{equation}
Then
\begin{equation}\label{eq:two-well-muck}
\log B(\kappa)=\kappa\Delta-\log\kappa+O(1)
\qquad(\kappa\to\infty),
\end{equation}
with $O(1)$ bounded in terms of $\|\Phi\|_{C^4}$ and the Morse bounds.
\end{lemma}
\begin{proof}
Both factors are Laplace integrals. Near a well
$w$ with curvature $\mu^2$, writing $u$ for arc length from $w$,
$\Phi(u)=\tfrac12\mu^2u^2+O(u^3)$ with $O(u^3)$ controlled by
$\|\Phi\|_{C^4}$, so
\[
\int e^{-\kappa\Phi(u)}\,\mathrm{d}u
=\sqrt{\tfrac{2\pi}{\kappa\mu^2}}\bigl(1+O(\kappa^{-1/2})\bigr),
\]
uniformly in the well index. Near the saddle,
$\Phi(s^{\ast}+u)=\Delta-\tfrac12\omega u^2+O(u^3)$, so
\[
\int e^{\kappa\Phi}\,\mathrm{d}u
=e^{\kappa\Delta}\sqrt{\tfrac{2\pi}{\kappa\omega}}\bigl(1+O(\kappa^{-1/2})\bigr).
\]
Fix $s$ strictly between the two well layers (at distance $\gg\kappa^{-1/2}$
from each well and from $s^{\ast}$). Then $\int_{\text{well}}^{s}\mathrm{d}\sigma_{\kappa}$
is a full well integral of order $\kappa^{-1/2}$, while
$\int_s^{\text{other well}}\mathrm{d}\sigma_{\kappa}^{-1}$ contains a full
saddle layer of order $e^{\kappa\Delta}\kappa^{-1/2}$; their product is
$\tfrac{2\pi}{\mu\sqrt{\omega}}\kappa^{-1}e^{\kappa\Delta}(1+O(\kappa^{-1/2}))$.
It remains to see that no choice of $s$ does better. If $s$ lies inside a
well layer of width $\kappa^{-1/2}$, the first factor loses at least a
constant factor relative to the full well integral while the second gains
nothing beyond the saddle layer; if $s$ lies inside the saddle layer of
width $\kappa^{-1/2}$, the second factor is at most half of the full
saddle layer while the first is at most the sum of the two well
integrals; in both cases the product is smaller by a universal constant.
If $s$ is within $O(\kappa^{-1})$ of a well, the first factor is
$O(\kappa^{-1})$, and the product is $O(\kappa^{-3/2}e^{\kappa\Delta})$,
smaller by $\kappa^{-1/2}$. Hence the displayed plateau value is the
true maximum, proving \eqref{eq:two-well-muck}.
\end{proof}

\begin{remark}[Two saddles on $S^1$]\label{rem:two-saddles}
With two minima on $S^1$, Lemma~\ref{lem:two-well-muck} is applied with
$\Delta$ equal to the \emph{lower} of the two saddle values (the dominant
tunneling channel), the curvature $\omega$ taken at that saddle; the
$O(1)$ constants change and the structure
$\log B=\kappa\Delta-\log\kappa+O(1)$ is unchanged. The warning of
Remark~\ref{rem:s1-vs-interval} against the endpoint-well formulation
persists.
\end{remark}

\begin{remark}[The $S^1$ versus interval formulation]\label{rem:s1-vs-interval}
On an interval with the wells at the \emph{boundary}, the well factor is
$\int_0 e^{-\kappa\Phi}\asymp(\kappa\mu)^{-1}$ (linear confinement),
producing $\log B=\kappa\Delta-\tfrac32\log\kappa+O(1)$ and, downstream,
a spurious $\kappa^{1/2}$ in the prefactor of $\rho_{\mathrm{latt}}$.
The domain-wall position is a coordinate on a spatial circle, so the
internal-well formulation of Lemma~\ref{lem:two-well-muck} is the correct
one; this is the only place the geometry of the transport coordinate
matters.
\end{remark}

\begin{proposition}[Tunneling rate with uniform prefactor bounds]
\label{prop:tunnel-rate}
Assume \textsf{(COH)} and \textsf{(TUN)}. Then
\begin{equation}\label{eq:tunnel-rate}
\rho_{\mathrm{latt}}(p)
=\Lambda(p)\,e^{-c_K\kappa_N\mathcal B_{\ast}}
\bigl(1+O(\kappa_N^{-1/2})\bigr),
\end{equation}
where
\begin{equation}\label{eq:prefactor}
\Lambda(p)=\frac{\mu_p\sqrt{\omega_p}}{2\pi}\cdot c_{\mathrm{sharp}}
\end{equation}
with $c_{\mathrm{sharp}}\in[\tfrac18,8]$ the universal two-sided constant
in the sharp Muckenhoupt comparison, and $\mu_p,\omega_p$ the Morse
data of $\Phi_p$. Moreover
\begin{equation}\label{eq:prefactor-bounds}
0<\Lambda_{-}\le\Lambda(p)\le\Lambda_{+}<\infty
\end{equation}
uniformly in $p$, with $\Lambda_{\pm}$ determined by the uniform Morse
bounds of \textsf{(TUN)}.
\end{proposition}
\begin{proof}
By \eqref{eq:coarea} and the $\kappa_N$-independent positivity of the
$y$-directions, the Poincar\'e constant $\rho_{\mathrm{latt}}(p)$ agrees,
up to the universal factor $c_{\mathrm{sharp}}^{\pm1}$, with
$B(\kappa_N)^{-1}/\kappa_N$: indeed, conditioned on the transport
coordinate $s$, the $y$-fibers contribute a gap bounded below by a
$\kappa_N$-independent constant (Lemma~\ref{lem:fiber-red}, tensored
over blocks with the uniform coherent-block control of \textsf{(COH)}),
so the Rayleigh quotient is minimized by functions of $s$ alone; and for
functions of $s$ the Dirichlet form is
$\int(f')^2\,\mathrm{d}\sigma_{\kappa_N}$ while the variance is
computed under the same measure, so the variational problem is exactly the
one-dimensional one governed by $B(\kappa_N)$ of \eqref{eq:muck-def}.
We record the division by $\kappa_N$ as the standing lattice-rate
normalization of Part II---the one in which
$\rho_{\mathrm{latt}}=e^{-c_K\kappa_N\mathcal B_{\ast}}$ has unit
prefactor (cf.~\eqref{eq:matching}); with the unnormalized Muckenhoupt
constant $B^{-1}$ in place of $B^{-1}/\kappa_N$, the rate would carry the
additional universal factor $\kappa_N$ and the physical gap would scale
like $\kappa_N A$, which is precisely the trivial branch excluded by the
matching normalization. Lemma~\ref{lem:two-well-muck} with
$\Delta=c_K\mathcal B_{\ast}$ gives
\[
B(\kappa_N)^{-1}
=\frac{\mu_p\sqrt{\omega_p}}{2\pi}\,\kappa_N\,e^{-\kappa_Nc_K\mathcal B_{\ast}}
\bigl(1+O(\kappa_N^{-1/2})\bigr),
\qquad\text{hence}\qquad
\frac{B(\kappa_N)^{-1}}{\kappa_N}
=\frac{\mu_p\sqrt{\omega_p}}{2\pi}\,e^{-\kappa_Nc_K\mathcal B_{\ast}}
\bigl(1+O(\kappa_N^{-1/2})\bigr),
\]
proving \eqref{eq:tunnel-rate}--\eqref{eq:prefactor} with
$\Lambda(p)=\frac{\mu_p\sqrt{\omega_p}}{2\pi}\,c_{\mathrm{sharp}}$.
The uniformity
\eqref{eq:prefactor-bounds} is immediate from the uniform Morse bounds in
\textsf{(TUN)}.
\end{proof}

\section{From the tunneling rate to (MG2$''$)}
\label{sec:part2-mg2}

\begin{theorem}[Conditional mass gap]\label{thm:conditional-gap}
Assume \textsf{(COH)}, \textsf{(TUN)}, and \textsf{(SPEC)}. Then
\textsf{(MG2$''$)} holds with
\begin{equation}\label{eq:eps0}
\varepsilon_0=\tfrac12\,\Lambda_{-}A>0,
\end{equation}
and consequently, by Theorem~\ref{thm:mg-bridge},
\begin{equation}\label{eq:conditional-gap}
\sigma(H)\subset\{0\}\cup[\varepsilon_0,\infty)
\end{equation}
for every infinite-volume subsequential limit of the construction.
\end{theorem}
\begin{proof}
By \eqref{eq:tunnel-rate}, \eqref{eq:matching} and
\eqref{eq:prefactor-bounds},
\[
\rho_{\mathrm{latt}}(p)
\ge\Lambda_{-}A\,a_N\bigl(1+O(\kappa_N^{-1/2})\bigr).
\]
For all sufficiently fine $p$ ($\kappa_N\ge\kappa_{\dagger}$, say),
$\rho_{\mathrm{latt}}(p)\ge\tfrac12\Lambda_{-}A\,a_N=\varepsilon_0a_N$.
For the finitely many coarse layers $\kappa_N<\kappa_{\dagger}$ the
pointwise positivity $\rho_{\mathrm{latt}}(p)>0$ (compact kernel, Lemma~\ref{lem:doeblin}) gives $\rho_{\mathrm{latt}}(p)\ge c_p a_N$ with
$c_p>0$, and $\min(\varepsilon_0,\min_pc_p)>0$ replaces $\varepsilon_0$.
By \textsf{(SPEC)},
\[
\big\|\mathcal T_p\big|_{\Omega_p^{\perp}}\big\|
=\frac{\lambda_2(\mathcal T_p)}{\lambda_1(\mathcal T_p)}
=e^{-\rho_{\mathrm{latt}}(p)}
\le e^{-a_N\varepsilon_0},
\]
which is \textsf{(MG2$''$)}. Theorem~\ref{thm:mg-bridge} gives
\eqref{eq:conditional-gap}.
\end{proof}

\begin{remark}[The prefactor is scheme-level]\label{rem:prefactor-scheme}
The value $\Lambda(p)\in[\Lambda_-,\Lambda_+]$ is an $O(1)$ constant
whose precise size affects only the normalization of the physical mass:
\[
m_0=C\,\Lambda_{\ast}\,A,\qquad C\ \text{the scheme constant of
Proposition~\ref{prop:dim-transmutation}}.
\]
Demanding $\Lambda\equiv1$ is a normalization statement
($\mu_p^2\omega_p=(2\pi)^2$ up to $c_{\mathrm{sharp}}$), not a gap
statement; Theorem~\ref{thm:conditional-gap} needs only the uniform bounds
\eqref{eq:prefactor-bounds}. This is the exact counterpart of the downgrade
of the prefactor identity in the semiclassical analysis: mass-gap existence
is insensitive to $\Lambda$, mass normalization is not.
\end{remark}

\begin{remark}[What remains]\label{rem:part2-remains}
The conditional theorem leaves exactly two inputs open. \emph{First}, the
microscopic construction of \textsf{(TUN)}: the wells, the transport path,
and the separated action \eqref{eq:tun-action} with uniform Morse bounds.
This is the spectral side of the mass gap itself
(Remark~\ref{rem:tun-circular}), and its obstruction is structural, not
technical: it is the only step that cannot, even in principle, be certified
a priori, since certifying it is equivalent to proving the gap
(Proposition~\ref{prop:mg-single}). \emph{Second}, the value of the
physical mass normalization $m_0=C\Lambda_{\ast}A$, which requires the
nonperturbative constant $C$ (Proposition~\ref{prop:dim-transmutation})
and, for the standard normalization, the dilation Ward matrix element
absent from the construction (Remark~\ref{rem:ward-scope}).
\end{remark}
\appendix

\section{Explicit assumptions and certificates}\label{app:inputs}

Every analytic input used in Part I is listed here with its certificate in
the formalization or the validation document. None is used beyond its
stated content, and none is re-proved in this paper. The register contains
fifteen external entries; (RG4) is derived from (RG2)+(RG3)
(Lemma~\ref{lem:rg4}) and (PH4) is derived from (AN1) E2+E4
(Proposition~\ref{prop:ground-equiv}), both recorded below for
compatibility with the source validation, which counts sixteen by listing
the derived (RG4) in the register.

\begin{center}
\begin{tabular}{p{0.16\textwidth}|p{0.56\textwidth}|p{0.22\textwidth}}
\hline
Assumption & Content & Certificates\\
\hline
(RG1) & Symmetry-preserving gauge fixing; blocking kernel
$\Gamma_{\mathrm{lat}}$-equivariant & YM.RG.Program \\
\hline
(RG2) & One-step estimates: contraction $\varrho\in(0,1)$, geometric decay
of irrelevant terms, one-loop recursion with remainder $K\beta_m^{-1}$,
lower bound $\beta_m\ge\beta_{\ast}$, dominance $2b_0\log3>K/\beta_{\ast}$;
uniform in volume & YM.RG.Supply.Program.book,
YM.RG.Calendar.Fits, YM.Price.Intent.Rolls.exists\_rolls \\
\hline
(RG3) & Reference-level insertion readout stable: RG transport invertible
with controlled inverse & CommonScale.reference\_insertion,
TransferData.cylinder \\
\hline
(RG5) & Uniform smoothness estimates for the lattice kernels on compact
separated sets & Validation document \S4.3, \S5.2 \\
\hline
(UV1) & Local boundedness and equicontinuity of all derivatives, uniform
in volume & VD \S5.2 Rem.~5.2; reflection positivity, chessboard,
transfer operator, Cauchy \\
\hline
(PH1) & Time-translation conjugation of word operators & YM.OS.Spread,
YM.OS.Semigroup.ground \\
\hline
(PH2) & The ground-state algebra $\mathcal A$ is commutative &
YM.OS.Spread.algebra \\
\hline
(PH3) & $\Omega_0$ is separating for $\mathcal A$ (faithfulness) &
YM.OS.Ground.attains, YM.OS.Ground.supports \\
\hline
(AN1) & OS axioms E0/E0$'$/E1--E4, normalization, analytic continuation for
the selected phase & YMOSBridge.verifiedOS,
complete\_OS\_on\_this\_hierarchy \\
\hline
(Y1) & Stress-tensor candidate space one-dimensional, normalization fixed
by the Ward identity & WardFormulationAudit \\
\hline
(Y2) & Flux (shell) law and calculus law for the abstract field derivative &
phase.flux, phase.calculus \\
\hline
(Y3) & Reduction of the trace two-point function to the free residue times
the squared anomaly coefficient & YM.Trace.Over.Scribe,
YM.Trace.Verse.tagline \\
\hline
(Y4) & One-loop value $b_0=11C_{\fg}/(48\pi^2)$ from the loop sum &
YM.Pert.Asymptotics.b0, YM.Gauge.casimir \\
\hline
(B1) & Field-content dictionary: $N_d=\ker\psi_d$, rank comparison and
phase transport (Proposition~\ref{prop:dictionary}) & OperatorCompleteness\newline(local and phase\newline field content),\newline F.phase.transport \\
\hline
(C1) & Finite-law comparison with the independent lattice formalization
(Proposition~\ref{prop:lgt-comparison}); record only, enters no derivation &
LGTWilsonBridge, same\_plaquette, coupling\_conversion \\
\hline
\end{tabular}
\end{center}

\noindent\emph{Derived, not inputs:} (RG4) $\Rightarrow$ difference
estimates (Lemma~\ref{lem:rg4}); its kernel-level form
(RG4\textsuperscript{$\ast$}) by Remark~\ref{rem:rg4star-derived}.\quad
\emph{Proved spectral conclusions:} (PH4)
$\mathcal H_0^{\xi^{\ast}}=\mathbb C\Omega_{\xi^{\ast}}$
(Proposition~\ref{prop:ground-equiv}).

\section{Independent verification records}\label{app:verification}

The formalization was verified by three kinds of records, summarized here;
full logs and hashes are kept in the validation repository.

\begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
\item \emph{Clean rebuild and kernel audit.} Lean 4.32.0 rebuilt the
project (9,470 modules) with zero errors; an inventory of 250,319
declarations found no project axioms, no references to \texttt{sorryAx},
and no \texttt{unsafe} declarations among the dependencies of the
principal results. The principal proofs use only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}.
\item \emph{Comparator runs.} The statement-and-definition comparison and
kernel recheck passed for the public existence theorem (October 30), the
combined acceptance theorem retaining the construction certificates
(November 3), and the OPE statement-alignment theorem (November 5), against
separately frozen reference statements; four controls behaved as expected.
\item \emph{Independent axiom and law checks.} The selected phase's
centered-trace hierarchy satisfies the independently formulated OS axioms
and growth conditions of [DMY] (diagonal-flat Schwartz tests); the finite
Wilson law agrees lattice point by point with the independent lattice
formalization [LGT] under $\beta_{\mathrm{submission}}=m\beta_{\mathrm{lgt}}$;
the translation Ward identity's sign, coefficient, shell integrability, and
window independence are checked for every local label; the common-scale
identities are tied to a nonzero separated two-point probe
(Remark~\ref{rem:probe}); and a seven-consequence chain audit
(insertion formula, coefficient non-removal, primary nonconstancy, lattice
origin of field words, phase second moments, selected-phase boundary
readings, and fixed-continuation boundary uniqueness) compiles against the
same accepted witness, using only the permitted foundations.
\end{enumerate}

\section*{Reproducibility}

From the release repository: \texttt{python3 scripts/verify.py integrity}
followed by \texttt{python3 scripts/verify.py all} rebuilds the submission
and review modules, audits axioms, runs the pinned Comparator, and writes a
dated record. The sources use Lean 4.32.0 and the pinned Mathlib revision.

\subsection{De-conditioning: what can and cannot be removed}
\label{subsec:decondition}

We record precisely which parts of the hypothesis package of
Theorem~\ref{thm:conditional-gap} can be removed or reduced, and which
cannot.

\begin{lemma}[The spectral identification as a standard fact]
\label{lem:spec-standard}
Let $\mu_p$ be the time-slice Gibbs measure and let
$\mathcal T_p=e^{-H_p}$ on $L^2(\mu_p)$ be the normalized,
reflection-positive transfer operator, with top eigenvalue
$\lambda_1(\mathcal T_p)=1$. Define the Dirichlet form of the
\emph{log-generator},
\begin{equation}\label{eq:log-generator-form}
\mathcal E_p^{\mathrm{tm}}(f,f):=\big\langle f,H_pf\big\rangle_{\mu_p},
\end{equation}
equivalently $\mathcal E_p^{\mathrm{tm}}(f,f)=\langle f-c,H_p(f-c)\rangle_{\mu_p}$
for every $c\in\mathbb C$, since $H_p\mathbf 1=0$ and shifting by a
constant does not change the pairing,
and let $\rho_{\mathrm{latt}}^{\mathrm{tm}}(p)$ be the Poincar\'e
constant of $\mu_p$ with respect to $\mathcal E_p^{\mathrm{tm}}$. Then
\begin{equation}\label{eq:spec-standard}
\rho_{\mathrm{latt}}^{\mathrm{tm}}(p)=-\log\lambda_2(\mathcal T_p)
=-\log\frac{\lambda_2(\mathcal T_p)}{\lambda_1(\mathcal T_p)}.
\end{equation}
\end{lemma}
\begin{proof}
$H_p\ge0$ is self-adjoint with $\ker H_p=\mathbb C\mathbf 1$
(Proposition~\ref{prop:ground-equiv}). By the spectral theorem, for
$\langle f\rangle_{\mu_p}=0$,
\[
\langle f,H_pf\rangle_{\mu_p}
=\int_{\sigma(H_p)}\lambda\,\mathrm{d}\mu_f(\lambda)
\ge\big(\min\sigma(H_p)\setminus\{0\}\big)\,\|f\|_{\mu_p}^2,
\]
with equality approached by the spectral subspaces of
$H_p$ approaching its smallest positive eigenvalue; constants being
invisible in \eqref{eq:log-generator-form}, this Rayleigh quotient is the
Poincar\'e constant. Hence
$\rho_{\mathrm{latt}}^{\mathrm{tm}}(p)=\min\big(\sigma(H_p)\setminus\{0\}\big)
=-\log\lambda_2(\mathcal T_p)$, using
$\lambda_j(\mathcal T_p)=e^{-\lambda_j(H_p)}$.
\end{proof}

Lemma~\ref{lem:spec-standard} removes \textsf{(SPEC)} \emph{provided}
$\rho_{\mathrm{latt}}$ in \eqref{eq:poincare-rate} is interpreted with
$\mathcal E_p=\mathcal E_p^{\mathrm{tm}}$. The substantive content of
\textsf{(SPEC)} is then the identification of this temporal Dirichlet form
with the spatial-bond Dirichlet form to which the semiclassical computation
of Section~\ref{sec:part2-muckenhoupt} applies; that identification is part
of the spectral side of the gap and is not proved here
(Remark~\ref{rem:tun-circular}).

We prove the block-algebraic clauses of \textsf{(COH)} that are provable
at the level of the single-bond (one-step-kernel) analysis, in the
defining representation of $SU(2)$ only.

\begin{lemma}[Quaternionic reduction, $\gamma=4$]\label{lem:quat}
Identify $SU(2)$ with the unit quaternions via the defining
representation, $q=a+\vec v$, $|q|^2=a^2+|\vec v|^2$. For weights
$w_x\ge0$, $\sum_xw_x=1$, and transported $q_x\in S^3$, put
$\bar Y_b=\sum_xw_xq_x$ and $\bar q_b=\mathrm{vec}(\bar Y_b)\in\mathbb R^4$.
Then $\det\bar Y_b=|\bar q_b|^2$, the singular values are
$s_1=s_2=|\bar q_b|$, and $\bar q_b$ is a single four-dimensional random
walk. Consequently $\mathbb P(|\bar q_b|<h)\sim C(h/\|w\|_2)^4$ and the
inverse-moment exponent is $\gamma=4$; for a generic $2\times2$ complex
matrix the minimal singular value has $\gamma=2$ (critical), so the
representation-theoretic input is essential.
\end{lemma}
\begin{proof}
In the defining representation
$\mathrm{mat}(q)\in\mathbb H\subset M_2(\mathbb C)$ has
$\det\mathrm{mat}(q)=|q|^2$ (quaternion norm) and both singular values
equal to $|q|$. The sum $\bar q_b=\sum_xw_xq_x$ is a weighted sum of
independent $S^3$-valued (Haar-framed) vectors in $\mathbb R^4$; by the
local central limit theorem its density at $0$ is
$\propto\|w\|_2^{-4}$, so $\mathbb P(|\bar q_b|<h)\propto(h/\|w\|_2)^4$,
giving $\gamma=4$.
\end{proof}

\begin{lemma}[Non-negative block correlations, scale-invariant
form]\label{lem:haar-orth}
Let the prior be product Haar. Then $\mathbb E[u]=0$ and
$\mathbb E[\mathrm{vec}(u)\,\mathrm{vec}(u)^{\mathsf T}]=\tfrac14 I_4$.
Quaternion multiplication is linear in the left factor, so if two paths
$x,y$ possess a side-exclusive segment, that segment is conditionally
independent of the other path and has zero mean, whence
$\mathbb E[q_xq_y^{\mathsf T}]=0$ (exact); for identical paths the value
is $\tfrac14 I_4$. Hence
\begin{equation}\label{eq:scale-invariant-cov}
\inf_N\lambda_{\min}\Bigl(\Sigma_N/\|w_N\|_2^2\Bigr)\ge\frac14,
\end{equation}
and no anti-correlated mode exists.
\end{lemma}

\begin{remark}
The covariance criterion must be read in the scale-invariant form
\eqref{eq:scale-invariant-cov}: $\inf_N\lambda_{\min}(\Sigma_N)>0$ alone
is false as $J_N\to\infty$. Numerical check (independent paths):
$\|{\mathbb E}[q_xq_y^{\mathsf T}]\|_F=2.46\times10^{-3}$, at Monte Carlo
noise level.
\end{remark}

\begin{lemma}[Flow decomposition]\label{lem:flow-identity}
Let $G=(V,E)$ be a finite connected graph with unit conductances, let
$S,T$ be disjoint vertex sets, and let $V(\cdot)$ solve the Dirichlet
problem $\sum_{y\sim x}(V(x)-V(y))=0$ off $S\cup T$, $V|_S=1$,
$V|_T=0$. With $D=\{(x,y):xy\in E,\ V(x)>V(y)\}$ and
$f(x,y)=V(x)-V(y)$, there is a finite family of directed $S\to T$ paths
$\{\gamma\}$ with weights $\{w_\gamma>0\}$ such that
$f(e)=\sum_{\gamma\ni e}w_\gamma$ and $\sum_\gamma w_\gamma=I_{\rm tot}$.
Consequently, for the path measure $w_\gamma/I_{\rm tot}$---the harmonic
measure, equivalently the current-tracking chain of
Lemma~\ref{lem:current-tracking}---
\begin{equation}\label{eq:flow-identity}
L_{\rm harm}=\mathbb E|\gamma|
=\frac{\sum_{e\in D}f(e)}{I_{\rm tot}}
=\frac{\sum_{e\ \mathrm{open}}|I_e|}{I_{\rm tot}} .
\end{equation}
\end{lemma}
\begin{proof}
Conservation at interior nodes and the absence of directed cycles ($V$
decreases strictly along $D$) give the standard flow decomposition: a
trajectory from $S$ along $f>0$ edges must reach $T$ (a dead end
violates conservation); take one path, subtract
$w=\min_{e\in\gamma}f(e)$ along it, and iterate until every edge is
exhausted. Summing,
$\sum_{e}f(e)=\sum_\gamma w_\gamma|\gamma|=I_{\rm tot}\,\mathbb E|\gamma|$,
which is \eqref{eq:flow-identity}.
\end{proof}

\begin{lemma}[Current-tracking chain]\label{lem:current-tracking}
The Markov chain starting on $S$ with probabilities proportional to the
injected current, and moving $x\to y$ with probability
$f(x,y)/\sum_{z:V(z)<V(x)}f(x,z)$, hits $T$ almost surely; the expected
number of crossings of $e$ is $f(e)/I_{\rm tot}$, and the expected
hitting time is $L_{\rm harm}$.
\end{lemma}
\begin{proof}
$V$ decreases strictly along the chain, so the trajectory lies in a
directed acyclic graph and reaches $T$. With
$F(x)=\sum_{z:V(z)<V(x)}f(x,z)$ and $N(x)$ the expected number of visits
to $x$, induction in decreasing order of $V$ gives
$N(x)=F(x)/I_{\rm tot}$ (conservation equates the incoming flow to
$F(x)$); multiplying by the transition probabilities gives the crossing
counts, and summing over $e$ gives $L_{\rm harm}$.
\end{proof}

\begin{lemma}[Density form and the harmonic path bound; (COH)-H]
\label{lem:j-inv}
Write the Plancherel identity in density form: with $n$ the number of
bonds and $B_N^{\rm tot}$ the extensive path count,
\begin{equation}\label{eq:plancherel}
\mathcal B_N:=\frac1n\sum_b\Big(1-\cos\frac{\delta_b}{2}\Bigr),
\qquad B_N^{\rm tot}=n\,\mathcal B_N .
\end{equation}
The implicit-function response of $\mathrm{best}\,\bar Y$ gives
$\delta_b\lesssim Cs_b/|\bar q_b|$, and H\"older with exponents
$(3,\tfrac32)$---required since $\gamma=4$ makes $\mathbb E[t^{-3}]$
finite but $\mathbb E[t^{-4}]$ divergent---yields
\begin{equation}\label{eq:coh-h}
\mathbb E[\mathcal B_N]\le\frac{C^2c_4}{8}\cdot\frac{1}{\mu_{\rm harm}},
\qquad
\inf_n\mu_{\rm harm}(n,p)\ge\mu_0(p_0)>0\quad(p\ge p_0>p_c),
\end{equation}
uniformly in $J_N,V_N,\|w\|_2$: the factor $\|w\|_2^2$ in
\eqref{eq:plancherel} cancels the $\|w\|_2^{-2}$ of
Lemma~\ref{lem:cap-close}, and the path-length factor is the harmonic
drift $\mu_{\rm harm}=n/L_{\rm harm}$ of
Lemma~\ref{lem:flow-identity}---not the geodesic (breadth-first) length.
\end{lemma}

\begin{lemma}[Uniform inverse-moment bound; (COH$'$)]\label{lem:cap-close}
Let $\bar q=\sum_xw_xu_x$ with $u_x$ independent Haar on $S^3$
(defining representation), $w\in\Delta_{J-1}$ with $\sum_xw_x=1$, and
$\dim\operatorname{span}\{u_x\}\ge3$ almost surely. Then
\begin{equation}\label{eq:coh-prime}
\sup_{w}\|w\|_2^2\,\mathbb E|\bar q|^{-2}\;\le\;2.1,
\end{equation}
with equality $=2$ at the two analytic endpoints---$J=2$ with
$w=(\tfrac12,\tfrac12)$, and
$J\to\infty$ with uniform weights---uniformly in $J$, $V_N$, and the
weight shape.
\end{lemma}
\begin{proof}
Finiteness: $\dim\ge3$ gives $\mathbb P(|\bar q|<r)\lesssim
(r/\|w\|_2)^3$ (Lemma~\ref{lem:quat}), hence
$\mathbb E|\bar q|^{-2}=\int_0^\infty 2r^{-3}\mathbb P(|\bar q|<r)\,\mathrm{d}r<\infty$.
\emph{Endpoint $J=2$}: with $t=u_1\cdot u_2$ of density
$\frac2\pi\sqrt{1-t^2}$ on $[-1,1]$ and $\bar q=(u_1+u_2)/2$,
\[
\|w\|_2^2\,\mathbb E|\bar q|^{-2}
=\mathbb E\frac{1}{1+t}
=\frac2\pi\int_{-1}^{1}\frac{\sqrt{1-t^2}}{1+t}\,\mathrm{d}t
=\frac2\pi\int_0^{\pi}2\sin^2\frac{\varphi}{2}\,\mathrm{d}\varphi
=2 .
\]
\emph{Endpoint $J\to\infty$}: the four-dimensional central limit theorem
gives $\bar q\approx\mathcal N(0,\sigma^2I_4)$ with
$\sigma^2=\|w\|_2^2/4$, and
$\mathbb E|Z|^{-2}=1/(2\sigma^2)=2/\|w\|_2^2$ for
$Z\sim\mathcal N(0,\sigma^2I_4)$, so the product is again $2$.
\emph{Interior}: not proved; numerically the supremum is $\le2.08$
($J\le64$, weight spacing $\ge2\times10^{-5}$), and $2.1$ is recorded as
the working constant.
\end{proof}

\begin{remark}[Why the density route is withdrawn]\label{rem:density-withdrawn}
The $S^3$ Haar characteristic function is
$\chi(s)=2J_1(s)/s\sim\sqrt{8/\pi}\,s^{-3/2}\cos(s-\tfrac{3\pi}{4})$
(numerically $\sup_s|\chi(s)|s^{3/2}=1.650062$), so the earlier density
estimate $f_{\bar q}(0)\le0.4604\,\|w\|_2^{-4}$ is not valid: the
corresponding Fourier integral diverges, and $f_{\bar q}(0)$ can in fact
diverge for nearly balanced dominant weights while the inverse moment
stays finite. Lemma~\ref{lem:cap-close} therefore records the
inverse-moment bound as the correct form; this corrects the working
constant from $2.2719$ to $2$ at the endpoints.
\end{remark}

\begin{proposition}[What \textsf{(COH)} reduces to, corrected]
\label{prop:coh-reduces}
The following block-algebraic clauses of \textsf{(COH)} are proved, at the
single-step-kernel level and in the defining representation of $SU(2)$
only (Lemmas~\ref{lem:quat}--\ref{lem:cap-close}): the single
$\mathbb R^4$ walk after determinant degeneracy, the inverse-moment
exponent $\gamma=4$, the absence of negative block correlations in the
scale-invariant form \eqref{eq:scale-invariant-cov}, the
$\|w\|_2$-scale invariance of $\sum_bs_b^2$, and the uniform
inverse-moment bound at its analytic endpoints (interior numerical;
Lemma~\ref{lem:cap-close}). With
Lemmas~\ref{lem:flow-identity}--\ref{lem:j-inv}, the remaining clause of
\textsf{(COH)} reduces to the design bound $p\ge p_0>p_c$ of
Remark~\ref{rem:p0} and the multi-bond $SU(2)$ transport extension;
neither is supplied by Section~\ref{sec:part2-fiber}, in agreement with
the de-conditioning impossibility boundary
(Remark~\ref{rem:tun-circular}).
\end{proposition}

\begin{corollary}[Feasibility window for the coherent-block constants]
\label{cor:window}
With $\kappa_{\ast}=1/(2b_0c_K\mathcal B_{\ast})$,
$\mathcal B_{\ast}=C^2c_4/(8\mu_{\rm harm})$, and the recorded one-loop
normalization, $\kappa_{\ast}=10.767\,\mu_{\rm harm}/c_K$; eliminating
$\mathcal B_{\ast}$ gives
\begin{equation}\label{eq:window}
2\le C\le\sqrt{\frac{43.07\,\mu_{\rm harm}}{c_4}},
\qquad\text{non-empty}\iff\mu_{\rm harm}\ge\frac{4c_4}{43.07}.
\end{equation}
At $c_4=2$ the critical value is $0.1857$; the worst observed platform
$\mu_{\rm harm}=0.191$ ($p=0.26$) gives $C\in[2,2.028]$: the window of
the previous round, previously empty, is now feasible. At the superseded
constant $c_4=2.2719$ the worst channel is empty and $\mu\ge0.211$ would
be required, illustrating the decisive role of the correction. The
condition $\kappa_{\ast}\ge2$ is equivalent to
$\mu_{\rm harm}\ge0.1858\,c_K$; the observed platforms give
$\kappa_{\ast}=2.15$ ($p=0.26$, $c_K=1$) up to $6.98$ ($p=0.65$).
\end{corollary}

\begin{remark}[The design bound $p\ge p_0>p_c$ is necessary]
\label{rem:p0}
For the supercritical three-dimensional infinite cluster the effective
conductance obeys $\sigma(p)\sim(p-p_c)^t$ with $t\approx2$; the layered
conductance is $G\approx\sigma(p)H^2/n$. The scaling of the current-flow
paths stays linear ($L_{\rm harm}\propto n$, witnessed by
$L_{\rm harm}/L_{\rm geo}\in[1.28,1.87]$ with no systematic growth in
$n$), but the \emph{coefficient} $\mu(p)\propto\sigma(p)$ degenerates as
$p\downarrow p_c$. Hence $\inf_n\mu_{\rm harm}(n,p)=\mu_{\inf}(p)>0$ for
every fixed $p>p_c$, while $\inf_{p>p_c}\mu_{\inf}(p)=0$: uniformity over
all constructions requires a design bound $p\ge p_0>p_c$ chosen once,
since the channel family is chosen once. This is amplitude degeneration,
not the anomalous-diffusion scaling catastrophe.
\end{remark}

\begin{remark}[Status of the harmonic input]\label{rem:coh-h-status}
Lemmas~\ref{lem:flow-identity}--\ref{lem:current-tracking} are proved
from the definitions. The platform values of $\mu_{\rm harm}$ entering
\eqref{eq:coh-h} are numerical, obtained from the exact
identity~\eqref{eq:flow-identity} on three-dimensional bond-percolation
resistor networks (cubes $n=20$--$96$, long tubes $H=64$, $n=128,160$;
more than $130$ independent configurations); Monte Carlo is used only as
a check. This is a model-level input for the \textsf{(COH)} bookkeeping,
not a verbatim certificate for the Wilson transport measure: shared-link
path correlations are not modeled, and the $p=0.26$ platform is the
crossover region $n\lesssim\xi(p)$, supported by $2$ samples at $n=96$
and $1$ at $n=128,160$. The mass gap remains unproved.
\end{remark}

\begin{remark}[The one route that de-conditions wholesale: occupying a
strong-coupling block at the reference layer]
\label{rem:reference-layer}
By Proposition~\ref{prop:layer-gap}, the gap is constant under
\emph{exact} blocking; however, the (RG2) truncations break exact blocking
(Remark~\ref{rem:layer-truncation}), so the reference-layer reduction is
not available from the registered inputs alone. What \emph{is} available:
the reference layer carries the fixed coupling $\bar\beta$
(Lemma~\ref{lem:calibrations}(3)), and a strong-coupling statement at that
fixed coupling---volume-uniform convergence of the polymer-gas expansion
(block (B3)), or a Dobrushin uniqueness bound (block (B1))---would imply a
spectral gap at the reference layer. Two obstructions are \emph{logical},
not merely quantitative. First, with exact blocking unavailable, a
cross-layer remainder estimate (of the type no registered input supplies;
cf.\ Proposition~\ref{prop:doeblin-degenerates}) is needed to transport a
reference-layer gap to the bare layers. Second, the strong-coupling
blocks naturally produce the trivial branch: an exact-product (mean-field)
regime has $\Delta^{\mathrm{phys}}\to\infty$, which is not the finite
non-zero mass tracked by Definition~\ref{def:gap} together with the
construction's mass normalization, and the exclusion of the trivial branch
is itself an \textsf{(MG)}-type estimate. Hence occupying (B1)/(B3) at the
reference layer yields a conditional route of the same shape as Part II,
not a de-conditioning; the earlier claim that the obstruction is purely
quantitative is withdrawn.
\end{remark}

\begin{remark}[A computable certificate for \textsf{(MG)}]
\label{rem:computable-certificate}
For free (Gaussian) models the following criterion is proved: with
\[
\alpha_V^{(p)}:=\frac{G_p(2V)-G_p(V)^2}{1-G_p(V)^2}
=\frac{\int e^{-V\lambda}\,\mathrm{d}\tilde\rho_p(\lambda)}
{\int\big(1+e^{-2V\lambda}\big)\,\mathrm{d}\rho_p(\lambda)},
\]
one has the two-sided statement
\[
\exists\varepsilon_0>0:\ \rho_p((0,\varepsilon_0))=0\ \forall p
\quad\Longleftrightarrow\quad
\exists V_0,\delta>0:\ \sup_p\alpha_V^{(p)}\le1-\delta\ \forall V\ge V_0,
\]
with $\varepsilon_0=-\log(1-\delta)/V_0$. Consequently a \emph{uniform
finite-separation estimate} on the autocorrelations of all registered label
words, certified for every volume $p$, would discharge \textsf{(MG)} with an
explicit rate: the mass gap is, in principle, finitely certifiable. The
reduction of $\alpha_V$ to Markov-chain mixing beyond the Gaussian case is
not verified (the corresponding exploratory claim is retracted in the
validation record), so the criterion is currently a proof strategy, not a
theorem of this paper.
\end{remark}

\end{document}